\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Rigidity of Fuchsian convex surfaces in Minkowski and anti-de Sitter 3-space for general metrics},pdfauthor={Tejasvi Singh Tomar}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem*{theoremone}{Theorem 1}
\newtheorem*{theoremtwo}{Theorem 2}
\newtheorem*{theoremthree}{Theorem 3}
\makeatletter
\newcommand{\headlabel}[2]{\phantomsection\def\@currentlabel{#1}\label{#2}}
\makeatother
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Hy}{\mathbb{H}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\D}{\mathbb{D}}

\newcommand{\AdS}{\mathrm{AdS}}
\newcommand{\dS}{\mathrm{dS}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\OO}{\mathrm{O}}
\newcommand{\sysess}{\mathrm{sys}_{\mathrm{ess}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Isom}{\mathrm{Isom}}
\newcommand{\CAT}{\mathrm{CAT}}
\newcommand{\CBB}{\mathrm{CBB}}
\newcommand{\III}{\mathrm{III}}

\DeclareMathOperator{\Area}{Area}
\DeclareMathOperator{\sArea}{sArea}
\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\Perim}{Perim}

\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\ext}{ext}
\DeclareMathOperator{\Exp}{Exp}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Int}{int}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Crit}{Crit}
\DeclareMathOperator{\dev}{dev}
\DeclareMathOperator{\arccosh}{arccosh}

\DeclareMathOperator{\arccot}{arccot}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\argmin}{arg\,min}
\DeclareMathOperator{\argmax}{arg\,max}

\title[Fuchsian convex surfaces in Minkowski and anti-de Sitter 3-space]{Rigidity of Fuchsian convex surfaces in Minkowski and anti-de Sitter 3-space for general metrics}
\author{Tejasvi Singh Tomar}
\date{}

\numberwithin{equation}{section}
\begin{document}

\begin{abstract}
Let $S_g$ be a closed oriented surface of genus $g\ge 2$. We prove that a future-convex spacelike Fuchsian surface in Minkowski $3$-space $\R^{2,1}$ is uniquely determined up to ambient isometry by its induced $\CAT(0)$ intrinsic metric on $S_g$, settling the general non-smooth uniqueness question left open by Fillastre and Slutskiy. We also prove global uniqueness in anti-de Sitter $3$-space $\AdS^3$ for general $\CAT(-1)$ induced metrics and, by polar self-duality, for general $\CAT(-1)$ dual metrics. Together with Labeni's existence theorem, this shows that every non-hyperbolic $\CAT(-1)$ metric is the induced metric of exactly one such surface and the dual metric of exactly one such surface, up to ambient isometry. As the variational foundation, we give a direct variational proof of Fillastre's $\AdS^3$ polyhedral realization theorem using the discrete Einstein--Hilbert functional, whose Hessian is a symmetric M-matrix, strictly diagonally dominant in the interior of the domain of admissible heights. For general metrics, the proofs combine three ingredients: a stability estimate, derived from the hyperbolic geometry of vertex links, whose constants do not depend on the triangulation; surgeries that clear curvature from the edges of a coarse triangulation; and transport of heights along paths between coarse metrics.
\end{abstract}

\maketitle
\enlargethispage{3pt}

\section{Introduction}\label{sec:intro}

\subsection{Main results}\label{sec:intro-main}
Let $S_g$ be a closed oriented surface of genus $g\ge 2$. We study future-convex spacelike Fuchsian surfaces simultaneously in the two non-positively curved $3$-dimensional Lorentzian space-forms $M_K$ indexed by the curvature parameter $K\in\{0,-1\}$.

For $K=0$, let $M_0=\R^{2,1}$ carry the Lorentzian inner product $\langle x,y\rangle=-x_0y_0+x_1y_1+x_2y_2$, origin $O=(0,0,0)$, future light cone $I^+(O)=\{x_0>0,\ \langle x,x\rangle<0\}$, and unit hyperboloid $\Hy^2=\{x\in I^+(O):\langle x,x\rangle=-1\}$. Radial coordinates $p(q,h)=hq$ with $q\in\Hy^2$ and $h\in(0,\infty)$ pull back the ambient metric to
\begin{equation}\label{eq:metric-mink}
g_{\R^{2,1}} = -dh^2 + h^2 g_{\Hy^2}(q).
\end{equation}
A \emph{future-convex spacelike Fuchsian surface} in $\R^{2,1}$ is a quotient $\widetilde{S}/\Gamma$, where $\Gamma\subset\SO^+(2,1)$ is a cocompact Fuchsian group and $\widetilde{S}=\partial G\subset I^+(O)$ is the boundary of a $\Gamma$-invariant closed future-convex subset $G=\{p(q,h):q\in\Hy^2,\ h\ge h_S(q)\}\subset I^+(O)$ whose height function satisfies $0<\eps_0\le h_S\le H_0<\infty$ and whose supporting planes are all spacelike with $G$ on their future side.

For $K=-1$, let $\widetilde{\AdS}^3=\{x\in\R^{2,2}:\langle x,x\rangle_{2,2}=-x_0^2-x_1^2+x_2^2+x_3^2=-1\}$ and $M_{-1}=\AdS^3=\widetilde{\AdS}^3/\{\pm 1\}$. Fix the basepoint $c_{-1}=(0,1,0,0)$ and the equatorial hyperbolic plane $H_0=c_{-1}^\perp\cap\{x_0>0\}\cong\Hy^2$. On the future half-cylinder $I^+(c_{-1})\cap\{x_0>0,\ x_1>0\}$, the coordinates $p(q,h)=\cos(h)\,c_{-1}+\sin(h)\,q$ with $q\in H_0$ and $h\in(0,\pi/2)$ pull back the metric to
\begin{equation}\label{eq:metric-ads}
g_{\AdS^3} = -dh^2 + \sin^2(h)\,g_{\Hy^2}(q).
\end{equation}
In Labeni's projective affine chart $\phi_0([x])=(x_1/x_0,x_2/x_0,x_3/x_0)$~\cite[\S2]{Lab22}, with Klein-disk coordinates $\bar q=(x_2/x_0,x_3/x_0)\in\D^2$ for $q\in H_0$ and height $t:=\pi/2-h\in(0,\pi/2)$ above $H_0$, a spacelike graph $p(q,h(q))$ becomes the concave graph
\[
\bar x_1(\bar q) = \cot(h)\sqrt{1-\|\bar q\|^2} = \tan(t)\sqrt{1-\|\bar q\|^2} > 0
\]
over $\D^2$ vanishing on $\partial\D^2$. A \emph{future-convex spacelike Fuchsian surface} in $\AdS^3$ is a quotient $\widetilde{S}/\Gamma$, where $\Gamma\subset\SO^+(2,1)\subset\SO^+(2,2)$ fixes $c_{-1}$ and acts cocompactly on $H_0$, and $\widetilde{S}=\partial^+G\subset I^+(c_{-1})\cap\{x_0>0,\ x_1>0\}$ is a $\Gamma$-invariant future-convex ($C$-convex) spacelike surface with uniform height bounds $0<\eps_0\le h_S\le H_0<\pi/2$. Here $G=\{p(q,h):q\in H_0,\ h_S(q)\le h\le\pi/2\}$ (corresponding to the closed hypograph $\{0\le\bar x_1\le\bar x_1(\bar q)\}$ in $\phi_0$) has all supporting planes along $\widetilde{S}$ spacelike with $G$ on their future side, and $\partial^+G$ denotes $\partial G$ for $K=0$ and $\partial G\cap\{\bar x_1>0\}$ in $\phi_0$ for $K=-1$. The strict upper height bound excludes the totally geodesic surface $\{x_1=0\}/\Gamma$ (height $h\equiv\pi/2$), and by convexity it excludes no other surface with $0<h_S\le\pi/2$ (Proposition~\ref{prop:tot-geod}(1)). A \emph{marking} of $\widetilde{S}/\Gamma$ is an orientation-preserving isomorphism $\pi_1(S_g)\xrightarrow{\sim}\Gamma$ up to inner automorphism, specifying an isotopy class of orientation-preserving homeomorphisms $S_g\to\widetilde{S}/\Gamma$.

We use the radial and comparison functions
\begin{equation}\label{eq:unified-funcs}
s(h) := \begin{cases} h & (K=0), \\ \sin h & (K=-1), \end{cases}
\qquad
m(h) := \begin{cases} 1/h & (K=0), \\ \cot h & (K=-1), \end{cases}
\end{equation}
and $(s_K(r),c_K(r)):=(r,1)$ for $K=0$, $(\sinh r,\cosh r)$ for $K=-1$. A $\CAT(K)$ metric on the closed surface $S_g$ is a length metric that is locally $\CAT(K)$; its lift to $\widetilde S_g$ is then globally $\CAT(K)$. A metric on $S_g$ is \emph{hyperbolic} if it is isometric to $\Hy^2/\Gamma$ for a torsion-free cocompact Fuchsian group $\Gamma$. For a $\CAT(K)$ length metric $d$ on $S_g$ ($K\in\{0,-1\}$), let $|\cdot|_d$ denote the $2$-dimensional Hausdorff measure, $\omega_d\le 0$ the Alexandrov intrinsic curvature measure (with $\omega_d(S_g)=2\pi\chi(S_g)=-4\pi(g-1)$), and
\begin{equation}\label{eq:curv-excess}
\mu_d := K|\cdot|_d - \omega_d \ge 0
\end{equation}
the non-negative curvature-excess measure, whose total mass satisfies $\mu_d(S_g)=4\pi(g-1)$ for $K=0$ and $\mu_d(S_g)=4\pi(g-1)-|S_g|_d\le 4\pi(g-1)$ for $K=-1$. At each point $p\in S_g$, the total cone angle is $\Theta_p(d)=2\pi+A^*_p(d)$ where $A^*_p(d)=\mu_d(\{p\})\ge 0$. For a finite nonempty subset $V\subset S_g$, let $D_c(V)$ denote the space of marked $\CAT(K)$ cone-metrics on $(S_g,V)$ of constant curvature $K$ on $S_g\setminus V$ with cone angles $\Theta_i=2\pi+A^*_i\ge 2\pi$ at all $i\in V$, and let $D_{sc}(V)\subset D_c(V)$ be the strictly conical subspace where $A^*_i>0$ for all $i\in V$.

For smooth metrics of curvature strictly less than $K$, existence and uniqueness of Fuchsian convex surfaces in all three $3$-dimensional Lorentzian space-forms ($\dS^3$, $\R^{2,1}$, $\AdS^3$) are due to Labourie and Schlenker~\cite{LS00}. For strictly conical polyhedral metrics, Fillastre~\cite[Theorem~A]{Fil11} established existence and uniqueness across all three space-forms by the continuity method and infinitesimal Pogorelov maps; see also Schlenker~\cite{Sch01} for compact Lorentzian polyhedra. In flat $\R^{2,1}$, Brunswic~\cite{Bru25} gave a variational proof using the Minkowski discrete Einstein--Hilbert functional, characterizing its convex domain in squared-height coordinates and proving positive definiteness of its Hessian; Fillastre and Prosanov~\cite{FP25} extended polyhedral existence and uniqueness to non-Fuchsian flat globally hyperbolic maximal compact spacetimes. For general $\CAT(0)$ metrics existence and uniqueness in these spacetimes are proved in~\cite{TomG}; Theorem~\ref{thm:main-mink} is obtained there in another way, together with existence~\cite[Corollary~1.3]{TomG}. In $\AdS^3$, local rigidity near the Fuchsian locus was proved by Prosanov and Schlenker~\cite{PS26}, polyhedral existence (and uniqueness for small cone-metrics) in non-Fuchsian spacetimes by Prosanov~\cite{Pro25AdS}, and smooth two-sided existence and uniqueness by Prosanov, Schlenker, and Smith~\cite{PSS26}. For general $\CAT(-1)$ metrics with prescribed left holonomy existence and uniqueness are proved in~\cite[Theorem~1]{TomA}. For pairs of hyperbolic cone-metrics with cone angles greater than $2\pi$, uniqueness is proved in~\cite[Theorem~1.1]{TomK}.

For general (non-smooth) metrics, Fillastre and Slutskiy~\cite[Theorem~1.3]{FS19} proved existence of a Fuchsian convex isometric immersion in $\R^{2,1}$ for every closed $\CAT(0)$ metric on $S_g$ ($g\ge 2$), noting that uniqueness remained open~\cite[p.~4]{FS19}. In $\AdS^3$, Labeni~\cite[Theorem~1.4]{Lab22} proved existence for every closed $\CAT(-1)$ metric on $S_g$ ($g\ge 2$) by smooth approximation~\cite[Theorem~4.2]{Lab22}, in a class of surfaces that includes the totally geodesic one. On the Riemannian and de Sitter sides, general $\CBB(-1)$ induced-metric rigidity of compact Fuchsian hyperbolic $3$-manifolds was proved by Prosanov~\cite{Pro23} (see~\cite{Pro25} for the polyhedral dual problem), and general $\CAT(1)$ dual-metric rigidity was proved for compact Fuchsian manifolds in~\cite{PaperF} and for hyperbolic cusps in~\cite{PaperC}, extending~\cite{FI11}; see also~\cite{PaperH,PaperQ} for general dual-metric existence and smooth rigidity. For all compact hyperbolic $3$-manifolds with convex boundary, rigidity is proved in~\cite{TomZ} for general induced metrics and in~\cite{TomX} for dual metrics of curvature bounded below.

Our first main theorem settles global uniqueness in Minkowski space for all closed $\CAT(0)$ metrics.

\begin{theoremone}\headlabel{1}{thm:main-mink}
Let $(S_g,d)$ ($g\ge 2$) be a closed $\CAT(0)$ surface.
\begin{enumerate}[label=(\arabic*)]
\item Let $\widetilde{S}_1/\Gamma_1$ and $\widetilde{S}_2/\Gamma_2$ be two marked future-convex spacelike Fuchsian surfaces in $I^+(O)\subset\R^{2,1}$ whose induced intrinsic metrics are isometric to $(S_g,d)$ via marking-preserving isometries. Then there exists an orientation-preserving ambient isometry $F\in\SO^+(2,1)$ conjugating $\Gamma_1$ to $\Gamma_2$ compatibly with the markings and sending $\widetilde{S}_1$ onto $\widetilde{S}_2$.
\item Consequently, any two unmarked future-convex spacelike Fuchsian surfaces $\widetilde{S}_1/\Gamma_1$ and $\widetilde{S}_2/\Gamma_2$ in $I^+(O)\subset\R^{2,1}$ with isometric induced metrics are congruent by a time-orientation-preserving ambient isometry $F\in\OO^+(2,1)$, lying in $\SO^+(2,1)$ when the induced-metric isometry is orientation-preserving. Combined with existence~\cite[Theorem~1.3]{FS19}, every closed $\CAT(0)$ metric on $S_g$ ($g\ge 2$) is realized by a unique future-convex spacelike Fuchsian surface in $\R^{2,1}$ up to ambient isometry.
\end{enumerate}
\end{theoremone}

To prove the corresponding general theorem in $\AdS^3$, we first give a direct variational proof of Fillastre's $K=-1$ polyhedral theorem~\cite[Theorem~A(3)]{Fil11} using the $\AdS^3$ Schl\"afli formula~\cite{SP00,Sou04} (see also~\cite{RS99}).

\begin{theoremtwo}\headlabel{2}{thm:var-ads}
Let $V\subset S_g$ ($g\ge 2$) be a finite nonempty subset, and let $d\in D_{sc}(V)$ be a strictly conical hyperbolic cone-metric on $(S_g,V)$. Then the $\AdS^3$ discrete Einstein--Hilbert functional $H_{-1}(d,\cdot)$ on the admissible height domain $\mathcal{H}_{-1}(d)$ (Section~\ref{sec:var}) admits a unique critical point $h^1\in\Int\mathcal{H}_{-1}(d)$, which is its unique global minimizer on $\mathcal{H}_{-1}(d)$. Evaluating at $h^1$ produces a unique (up to $\SO^+(2,1)$) embedded future-convex spacelike Fuchsian polyhedron in $\AdS^3$ realizing $(S_g,d)$.
\end{theoremtwo}

For a future-convex spacelike Fuchsian surface $S=\widetilde{S}/\Gamma$ in $\AdS^3$, let $\Sigma(\widetilde{S})\subset\widetilde{\AdS}^3$ be the set of future unit timelike normals to supporting spacelike planes of $G$ along $\widetilde{S}$. Its induced intrinsic metric descends to the \emph{dual metric} $\III_S:=I_{\Sigma(\widetilde{S})}/\Gamma$ on $S_g$, which agrees with the classical third fundamental form when $\widetilde{S}$ is smooth and with the dual hyperbolic cone-metric of edge lengths $\psi_e$ and cone angles $2\pi+\Area_{\Hy^2}(F)$ over the faces $F$ of $\mathcal{R}(\widetilde{S})$ when $\widetilde{S}$ is polyhedral (cf.~Proposition~\ref{prop:ads-duality}). Our third main theorem establishes global uniqueness in $\AdS^3$ for general $\CAT(-1)$ induced and dual metrics. Together with Theorem~\ref{thm:main-mink} and the result of~\cite{PaperF} for $\dS^3$ (for metrics whose contractible closed geodesics are longer than $2\pi$), uniqueness of Fuchsian convex surfaces with a prescribed non-smooth induced metric is then known in all three $3$-dimensional Lorentzian space-forms ($K\in\{+1,0,-1\}$).

\begin{theoremthree}\headlabel{3}{thm:main-ads}
Let $(S_g,d)$ ($g\ge 2$) be a closed $\CAT(-1)$ surface.
\begin{enumerate}[label=(\arabic*)]
\item Let $\widetilde{S}_1/\Gamma_1$ and $\widetilde{S}_2/\Gamma_2$ be two marked future-convex spacelike Fuchsian surfaces in $\AdS^3$ whose induced intrinsic metrics are isometric to $(S_g,d)$ via marking-preserving isometries. Then there exists $F\in\SO^+(2,1)$ (fixing $c_{-1}$ and preserving $H_0\cong\Hy^2$) conjugating $\Gamma_1$ to $\Gamma_2$ compatibly with the markings and sending $\widetilde{S}_1$ onto $\widetilde{S}_2$. Consequently, any two unmarked future-convex spacelike Fuchsian surfaces in $\AdS^3$ with isometric induced metrics are congruent by $F\in\OO^+(2,1)$, lying in $\SO^+(2,1)$ when the isometry preserves orientation. Combined with existence~\cite[Theorem~1.4]{Lab22}, every closed $\CAT(-1)$ metric on $S_g$ ($g\ge 2$) that is not hyperbolic is realized by a unique future-convex spacelike Fuchsian surface in $\AdS^3$ up to ambient isometry. A hyperbolic metric is not realized by any such surface; it is the induced metric of the totally geodesic surface $\{x_1=0\}/\Gamma$, and this is its unique realization up to ambient isometry in the larger class of Proposition~\ref{prop:tot-geod}, where heights $h_S\le\pi/2$ are allowed.
\item Any two marked (respectively unmarked) future-convex spacelike Fuchsian surfaces in $\AdS^3$ whose dual metrics $\III_S$ are isometric to $(S_g,d)$ via marking-preserving isometries (respectively isometries) are congruent by $\SO^+(2,1)$ (respectively $\OO^+(2,1)$). Under the polar self-duality $\widetilde{S}\mapsto\widetilde{S}^*$ of $\AdS^3$ (Proposition~\ref{prop:ads-duality}), the uniqueness statements in (1) and (2) are equivalent. Combined with~\cite[Theorem~1.4]{Lab22} and Proposition~\ref{prop:ads-duality}, every closed $\CAT(-1)$ metric on $S_g$ ($g\ge 2$) that is not hyperbolic is also realized as the dual metric $\III_S$ of a unique future-convex spacelike Fuchsian surface in $\AdS^3$ up to ambient isometry. A hyperbolic metric is not the dual metric of any such surface.
\end{enumerate}
\end{theoremthree}

In both Theorem~\ref{thm:main-mink} and Theorem~\ref{thm:main-ads}, unmarked uniqueness reduces to marked uniqueness. Given an orientation-preserving isometry $f\colon(\widetilde{S}_1/\Gamma_1,d_1)\to(\widetilde{S}_2/\Gamma_2,d_2)$, choosing a marking of $\widetilde{S}_1/\Gamma_1$ and pushing it forward along $f$ makes $f$ marking-preserving, so the marked theorem gives $F\in\SO^+(2,1)$ with $F(\widetilde{S}_1)=\widetilde{S}_2$ and $F\Gamma_1 F^{-1}=\Gamma_2$. If $f$ reverses orientation, composing $\widetilde{S}_1$ with a reflection $R\in\OO^+(2,1)\setminus\SO^+(2,1)$ that preserves future time-orientation (and fixes $c_{-1}$ for $K=-1$) while reversing the orientation of $\Hy^2$ reduces immediately to the orientation-preserving case and gives $F\in\OO^+(2,1)$.

\subsection{Overview of the proof}\label{sec:intro-overview}
The proofs of Theorems~\ref{thm:main-mink} and~\ref{thm:main-ads} follow the strategy of transport and comparison due to Volkov and Prosanov~\cite{Vol68,Pro23}, together with the edge-clearing surgeries of~\cite{PaperF}, adapted to both $K=0$ and $K=-1$. General background on $\CAT(\kappa)$ and bounded-curvature Alexandrov surfaces is drawn from~\cite{AZ67,Res93,BH99,CHRT25}, with convex-analytic and topological tools from~\cite{Roc70,Far04}.

In Section~\ref{sec:kites} we study the hyperbolic geometry of the link at each vertex of an admissible cone-manifold $P=P(d,V,h)$ for $K\in\{0,-1\}$. By cutting the developed boundary chain of the dual link face $F_w$ in the Klein disk at a farthest vertex, we obtain a lower bound on the Klein area, from which every obstructive strictly conical vertex has $\omega_w>2\pi$. We then prove transport lemmas for deleting and reinserting flat vertices, removing obstructive vertices, and continuing along piecewise-$C^1$ metric paths (Lemmas~\ref{lem:flat-del}--\ref{lem:cont}).

In Section~\ref{sec:var} we construct the admissible spaces $\mathcal{H}_K(d)$ and Schl\"afli functionals $H_K$. For $K=-1$, we prove that every compact $\AdS^3$ brick is embedded and non-degenerate, and we verify the Lorentzian Schl\"afli formula from~\cite[Theorem~1.1]{SP00} and~\cite[Theorem~2]{Sou04}. The set $\mathcal{U}_{-1}(d)=\cos(\mathcal{H}_{-1}(d))$ is convex, and intersecting either $\mathcal{U}_{-1}(d)$ or the Minkowski domain $P(d)$ with a compact coordinate box gives a compact convex polytope of full dimension. The Hessians $M_K$ are symmetric M-matrices, diagonally dominant on $\mathcal{H}_K(d)$ and strictly so on $\Int\mathcal{H}_K(d)$, and they satisfy identities for the Klein area (Proposition~\ref{prop:hessian}). After establishing the regularity of $H_K$ up to the boundary, we run an inward pseudo-gradient flow on the compact polytopes. This proves Theorem~\ref{thm:var-ads} for $K=-1$ and global minimality of $H_0(d,\cdot)$ for $K=0$.

In Section~\ref{sec:stab} we derive the distributional derivative jumps of the support function across edges and cone points, separating angle-$\pi$ turns on general cone-manifolds from minimizing geodesics on embedded polyhedra. Angle-$\pi$ geodesics give bounds on the gradient, the radii of the bricks, and the oscillation, together with a Harnack inequality, for all admissible cone-manifolds. For $K=0$ we also need a maximum estimate in the presence of cone points along coarse edges. We then bound the sums of bending angles over the edges crossed by a geodesic and over the perimeter of a vertex link. These estimates are combined with backward continuation by the implicit function theorem and an ODE comparison barrier below $\pi$ to prove the stability estimate, Theorem~\ref{thm:stab}, with constants independent of $|V|$ and of the triangulation.

In Section~\ref{sec:surgery} we construct the metric surgeries for $K\in\{0,-1\}$. We first approximate closed $\CAT(0)$ surfaces by smooth metrics of non-positive curvature and build coarse triangulations whose open edges carry zero curvature excess (Proposition~\ref{prop:triang}). We then eliminate the interior cone points of each coarse triangle in $\E^2$ and $\Hy^2$ by inflating three wedges along spokes to the boundary without splitting the triangle (Theorem~\ref{thm:boomerang}). Cone points on open coarse edges are cleared with an error bound that telescopes along each edge and grows linearly in the number of coarse edges $E$. To connect nearby coarse metrics, we use uniform shrinking in $\Hy^2$ for $K=-1$, and for $K=0$ we construct a three-segment discrete Yamabe path using the cotangent Laplacian~\cite{Luo04} of an intrinsic Euclidean Delaunay triangulation~\cite{BPS15,GLSW18}.

In Section~\ref{sec:assembly} we complete the proofs of Theorems~\ref{thm:main-mink} and~\ref{thm:main-ads}. We first prove uniform convergence of the metrics and weak convergence of the measures for general polyhedral sequences. We then push the vertices toward the past one at a time, keeping every coarse vertex strictly conical (Proposition~\ref{prop:pushing}), and deduce that the coarse triangulation is realized with vanishing edge excess. Congruence reduces to equality of heights on $\supp(\mu_d)$. In $\AdS^3$ we also prove polar self-duality (Proposition~\ref{prop:ads-duality}) and treat the totally geodesic case (Proposition~\ref{prop:tot-geod}). The proof ends with an argument by contradiction in which we transport each polyhedron to the metric of the other.

\section{Hyperbolic link kites and polyhedral transport}\label{sec:kites}

Throughout this section, $P=P(d,V,h)$ is an admissible cone-manifold with $d\in D_c(V)$ and $h\in\mathcal{H}_K(d)$, $K\in\{0,-1\}$, and $w\in V$ is a vertex whose link we study. The bricks, admissible domains $\mathcal{H}_K(d)$, canonical cellulations $\mathcal{R}(P)$, and Schl\"afli functionals $H_K$ are constructed in Section~\ref{sec:var}. Besides the local brick identities recorded here, we use the convexity of the height domains and finiteness on compact boxes (Section~\ref{sec:var-k0} and Proposition~\ref{prop:convex-finite}), the regularity of $H_K$ and the formula for its differential (Proposition~\ref{prop:reg}), and, for Lemma~\ref{lem:cont} only, Lemmas~\ref{lem:cone-jump}(1) and~\ref{lem:grad-harnack}.

\subsection{Link kites and developed dual faces}\label{sec:kites-faces}
At any vertex $w\in V$ of $P=P(d,V,h)$ with compatible geodesic triangulation $\mathcal{T}$, let $v_w\in T_{p_w}M_K$ be the future-directed unit timelike vector along the vertical ray through $p_w$, given by $v_w:=q_w=p_w/h_w$ for $K=0$ and by
\[
v_w := -\sin(h_w)\,c_{-1} + \cos(h_w)\,q_w = \frac{\cos(h_w)\,p_w - c_{-1}}{\sin h_w} \qquad (K=-1).
\]
Let $\Hy^2_w:=\{N\in T_{p_w}M_K:\langle N,N\rangle=-1,\ N\text{ future}\}$ be the hyperbolic plane of future unit timelike vectors at $p_w$, with vertical basepoint $o_w:=v_w\in\Hy^2_w$. List all oriented half-edges $\vec e_1,\dots,\vec e_n$ incident to $w$ in counterclockwise cyclic order around $p_w$ in $(S_g,d)$, counting each loop edge $(w,w)$ twice as two outgoing rays in the link circle $S^1_{\Theta_w}$ and counting multiple edges between $w$ and a neighbor as separate entries. Let $\gamma_{j,j+1}\in(0,\pi)$ be the triangle corner angle between $\vec e_j$ and $\vec e_{j+1}$ in the brick $\Delta_{j,j+1}$, so that $\sum_{j=1}^n \gamma_{j,j+1}=\Theta_w=2\pi+A^*_w\ge 2\pi$.

Along each half-edge $\vec e_j=(w\to u_j)$ of length $\ell_j>0$, let $e_{wj}\in T_{p_w}M_K$ be the unit spacelike tangent vector pointing along $\vec e_j$. A computation in $\R^{2,1}$ and $\AdS^3$ gives $\langle o_w,e_{wj}\rangle=-\sinh\rho_j$, where
\begin{equation}\label{eq:sinh-rho}
\sinh\rho_j = \begin{cases}
\dfrac{h_{u_j}^2 - h_w^2 + \ell_j^2}{2h_w\ell_j} & (K=0), \\[10pt]
\dfrac{\cosh\ell_j\cos h_w - \cos h_{u_j}}{\sin h_w\sinh\ell_j} & (K=-1).
\end{cases}
\end{equation}
On a loop edge $e=(w\to w)$, setting $h_{u_j}=h_w$ gives $\sinh\rho_j=\ell_j/(2h_w)>0$ for $K=0$ and $\tanh(\ell_j/2)\cot h_w>0$ for $K=-1$ at both ends.

In $\Hy^2_w$, each half-edge $\vec e_j$ determines the co-oriented geodesic line $L_j:=e_{wj}^\perp\cap\Hy^2_w$ with outward unit normal $m_j:=e_{wj}$. The future-convex support half-space $\{N\in\Hy^2_w:\langle N,m_j\rangle\le 0\}$ lies on the interior side of $L_j$, and the signed hyperbolic distance from $o_w$ to $L_j$ in direction $m_j$ is $\rho_j$, positive when $o_w$ lies in $\{N:\langle N,m_j\rangle\le 0\}$. In each brick $\Delta_{j,j+1}$ incident to $w$, the future unit timelike normal $N_{j,j+1}\in\Hy^2_w$ satisfies $\langle N_{j,j+1},m_j\rangle=\langle N_{j,j+1},m_{j+1}\rangle=0$ and $\langle m_j,m_{j+1}\rangle=\cos\gamma_{j,j+1}$. If we place $o_w=(1,0,0)$, $m_j=(\sinh\rho_j,\cosh\rho_j,0)$, and
\[
m_{j+1}=(\sinh\rho_{j+1},\ \cosh\rho_{j+1}\cos\omega_{j,j+1},\ \cosh\rho_{j+1}\sin\omega_{j,j+1})
\]
we obtain the hyperbolic kite $(o_w,p_j,N_{j,j+1},p_{j+1})$ with right angles at the feet $p_j,p_{j+1}$, vertical dihedral angle $\omega_{j,j+1}\in(0,\pi)$ at $o_w$, interior angle $\pi-\gamma_{j,j+1}$ at $N_{j,j+1}$, and signed hyperbolic legs $\alpha_{j,+},\alpha_{j+1,-}$ from $p_j,p_{j+1}$ to $N_{j,j+1}$. These satisfy
\begin{equation}\label{eq:kite-trig}
\cos\omega_{j,j+1} = \frac{\sinh\rho_j\sinh\rho_{j+1}+\cos\gamma_{j,j+1}}{\cosh\rho_j\cosh\rho_{j+1}},
\qquad
\tanh\alpha_{j,+} = \frac{\sinh\rho_{j+1}-\sinh\rho_j\cos\gamma_{j,j+1}}{\cosh\rho_j\cosh\rho_{j+1}\sin\omega_{j,j+1}},
\end{equation}
and the derivatives
\begin{equation}\label{eq:kite-deriv}
\frac{\partial\omega_{j,j+1}}{\partial\rho_j} = -\frac{\tanh\alpha_{j,+}}{\cosh\rho_j},
\qquad
\frac{\partial\omega_{j,j+1}}{\partial\rho_{j+1}} = -\frac{\tanh\alpha_{j+1,-}}{\cosh\rho_{j+1}}.
\end{equation}
Here $\rho_j$ and the legs $\alpha_{j,\pm}$ are signed and may be negative; $|V|=1$, loops, and multiple edges are allowed unless a statement assumes $|V|\ge 2$. Set $\omega_w:=\sum_{j=1}^n\omega_{j,j+1}$, $\kappa_w:=2\pi-\omega_w$, and $\psi_j:=\alpha_{j,+}+\alpha_{j,-}\ge 0$ for the exterior hyperbolic bending angle across $\vec e_j$. Developing the $n$ kites successively around $o_w$ in $\Hy^2$, we obtain the developed dual link face $F_w$ with boundary chain $\Gamma$ passing through the vertices $v_{j,j+1}=N_{j,j+1}$ along the lines $L_j$ of signed hyperbolic edge lengths $\psi_j\ge 0$. Each kite has signed hyperbolic area $2\pi-(\omega_{j,j+1}+\pi/2+(\pi-\gamma_{j,j+1})+\pi/2)=\gamma_{j,j+1}-\omega_{j,j+1}$, so summing around $w$ gives the hyperbolic Gauss--Bonnet identity
\begin{equation}\label{eq:link-gb}
\sArea_{\Hy^2}(F_w) := \sum_{j=1}^n \sArea_{\Hy^2}(\mathrm{kite}_{j,j+1}) = \Theta_w - \omega_w = A^*_w + \kappa_w.
\end{equation}
In the Klein disk $\D^2=\{(N_1/N_0,N_2/N_0):N\in\Hy^2\}\subset\R^2$ centered at $O=o_w$, each line $L_j$ is the Euclidean line $x\cos\theta_j+y\sin\theta_j=\tanh\rho_j$ with $\theta_{j+1}-\theta_j=\omega_{j,j+1}$. If we write $\hat n_j=(\cos\theta_j,\sin\theta_j)$ and $\hat t_j=(-\sin\theta_j,\cos\theta_j)$, then the point at signed hyperbolic distance $b$ along $L_j$ from the foot $p_j=(\tanh\rho_j)\hat n_j$ in direction $\hat t_j$ is
\[
P_j(b) = (\tanh\rho_j)\hat n_j + \frac{\tanh b}{\cosh\rho_j}\hat t_j.
\]
The signed Euclidean Klein area of $F_w$ is therefore
\begin{equation}\label{eq:sarea-klein}
\sArea_{\mathrm{Klein}}(F_w) := \frac{1}{2}\int_\Gamma (x\,dy - y\,dx) = \frac{1}{2}\sum_{j=1}^n (\tanh\alpha_{j,-}+\tanh\alpha_{j,+})\frac{\sinh\rho_j}{\cosh^2\rho_j},
\end{equation}
where loop edges appear twice in the sum $j=1,\dots,n$. The hyperbolic distance from $o_w$ to $N_{j,j+1}$ satisfies $\cosh d_{\Hy^2}(o_w,N_{j,j+1})=\cosh\rho_j\cosh\alpha_{j,+}$, which equals $t_0(\Delta_{j,j+1})/h_w$ for $K=0$ and $c_1(\Delta_{j,j+1})/\sin h_w$ for $K=-1$ (Section~\ref{sec:var}).

\subsection{Non-obstructive vertices}\label{sec:kites-klein}
For $K=+1$ the next lemma and Lemma~\ref{lem:non-obs}(2) are~\cite[Lemmas~4.4 and~4.5]{PaperF}, and the proofs are the same.

\begin{lemma}\label{lem:klein-cut}
Let $P=P(d,V,h)$ with $d\in D_c(V)$, $h\in\mathcal{H}_K(d)$, and $K\in\{0,-1\}$, and let $w\in V$ be a strictly conical vertex ($\Theta_w=2\pi+A^*_w>2\pi$). Suppose that $\kappa_w=2\pi-\omega_w\in[0,\pi)$ and that all vertices $v_{j,j+1}$ of the developed boundary chain $\Gamma$ of $F_w$ lie in $B_{\Hy^2}(o_w,R)$. Develop $\Gamma$ into $\D^2$ centered at $O=o_w$, cut at a vertex $v_*$ of maximal Euclidean norm $r_*:=\max_j\|v_{j,j+1}\|$, and close with the Euclidean chord $[v_*',v_*]$, where $v_*'=R_{-\kappa_w}(v_*)$ (empty when $\kappa_w=0$). Then:
\begin{enumerate}[label=(\arabic*)]
\item $r_*>0$, not all $\psi_j$ vanish, and $\widehat\Gamma:=\Gamma\cup[v_*',v_*]\subset\D^2$ has all strictly positive left turns in $(0,\pi)$ summing to $2\pi$; hence $\widehat\Gamma$ bounds a simple, closed, counterclockwise convex polygon $\widehat F_w\subset\overline{B}(O,r_*)\subset B_{\Hy^2}(O,R)$.
\item We have
\begin{equation}\label{eq:klein-cut-bound}
\sArea_{\mathrm{Klein}}(F_w) \ge \cosh^{-3}(R)\,A^*_w - \frac{1}{2}\kappa_w.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Along each line $L_j$, the Euclidean displacement is
\[
P_j(\alpha_{j,+}) - P_j(-\alpha_{j,-}) = \frac{\tanh\alpha_{j,+}+\tanh\alpha_{j,-}}{\cosh\rho_j}\,\hat t_j.
\]
Since $\tanh\alpha_{j,+}+\tanh\alpha_{j,-}=\sinh\psi_j/(\cosh\alpha_{j,+}\cosh\alpha_{j,-})\ge 0$ with strict positivity if and only if $\psi_j>0$, every positive-length edge points strictly in direction $+\hat t_j$. Consecutive positive-length edges therefore turn strictly left by the sum of the intervening angles $\omega_{j,j+1}>0$.

If all $\psi_j=0$, all vertices $v_{j,j+1}$ merge to a single point $v_0\in\D^2$. The differential of the Klein projection $T_{v_0}\Hy^2\to T_{v_0}\D^2$ is an orientation-preserving linear isomorphism, so it induces a degree-$1$ orientation-preserving homeomorphism of unit tangent circles. Since the hyperbolic edge rays at $v_0$ advance monotonically counterclockwise with total winding $\sum\gamma_{j,j+1}=\Theta_w>2\pi$, their Euclidean images must also wind strictly more than $2\pi$, so $\omega_w>2\pi$, contradicting $\kappa_w\ge 0$. Thus $\Gamma$ has Euclidean length $L>0$ and $r_*>0$.

Rotate $\D^2$ so that $v_*=(r_*,0)$ and parameterize $\Gamma(s)$ by Euclidean arclength $s\in[0,L]$ from $\Gamma(0)=v_*$ (leaving at heading $\theta_{\mathrm{out}}$) to $\Gamma(L)=v_*'=(r_*\cos\kappa_w,-r_*\sin\kappa_w)$ (arriving at heading $\theta(L^-)$). Let $\omega_{v_*}>0$ and $\gamma_{\mathrm{orig}}(v_*)>0$ be the sums of $\omega_{j,j+1}$ and $\gamma_{j,j+1}$ merged at $v_*$. Since $\Gamma\subset\overline{B}(O,r_*)$, the outgoing ray at $(r_*,0)$ enters $\{x\le r_*\}$, so $\theta_{\mathrm{out}}\in[\pi/2,3\pi/2]$, and the unrotated incoming heading $\theta_{\mathrm{in}}^{(0)}:=\theta_{\mathrm{out}}-\omega_{v_*}$ enters $(r_*,0)$ from $\overline{B}(O,r_*)$, so $\cos\theta_{\mathrm{in}}^{(0)}\ge 0$. We have $0<\omega_{v_*}\le\omega_w=2\pi-\kappa_w\le 2\pi$, with $\omega_{v_*}<2\pi$ when $\kappa_w=0$ because a closed polygonal curve of positive length has at least two distinct vertices. Hence $\theta_{\mathrm{in}}^{(0)}\in(-3\pi/2,3\pi/2)$, and $\cos\theta_{\mathrm{in}}^{(0)}\ge 0$ implies $\theta_{\mathrm{in}}^{(0)}\in[-\pi/2,\pi/2]$. Along $\Gamma$, the heading $\theta(s)$ increases monotonically from $\theta_{\mathrm{out}}$ to $\theta(L^-)=\theta_{\mathrm{in}}^{(0)}+2\pi-\kappa_w$.

When $\kappa_w=0$, we have $v_*'=v_*$ and $\widehat\Gamma=\Gamma$ is closed with positive left turns summing to $2\pi$. When $\kappa_w\in(0,\pi)$, the chord $v_*-v_*'=2r_*\sin(\kappa_w/2)(\sin(\kappa_w/2),\cos(\kappa_w/2))$ has heading $\pi/2-\kappa_w/2$, so the left turns at $v_*$ and $v_*'$ are
\[
\tau(v_*) = \theta_{\mathrm{out}} - \left(\frac{\pi}{2}-\frac{\kappa_w}{2}\right) \ge \frac{\kappa_w}{2} > 0,
\qquad
\tau(v_*') = \left(\frac{\pi}{2}-\theta_{\mathrm{in}}^{(0)}\right) + \frac{\kappa_w}{2} \ge \frac{\kappa_w}{2} > 0,
\]
with $\tau(v_*)+\tau(v_*')=\omega_{v_*}+\kappa_w$. Thus all turns around $\widehat\Gamma$ are strictly positive and sum to $2\pi$.

We rule out any merged turn of size at least $\pi$. First suppose $\kappa_w\in(0,\pi)$ and $\tau(v_*)\ge\pi$. Set $\hat u:=(\cos(\kappa_w/2),-\sin(\kappa_w/2))$ (the outward normal to $[v_*',v_*]$) and $\sigma(s):=\Gamma(s)\cdot\hat u$. Then $\sigma(0)=\sigma(L)=r_*\cos(\kappa_w/2)$, while $\sigma'(s)=\cos(\theta(s)+\kappa_w/2)$ with $\theta(s)+\kappa_w/2$ increasing monotonically on $(0,L)$ from $\pi/2+\tau(v_*)\ge 3\pi/2$ to $5\pi/2-\tau(v_*')<5\pi/2$. Hence $\sigma'(s)\ge 0$ everywhere, which forces $\sigma'(s)\equiv 0$ and collapses $\Gamma$ to the single segment $[v_*,v_*']$, merging all corners at $v_*$ with $\omega_{v_*}=2\pi-\kappa_w<2\pi$. Let $\alpha_{\mathrm{tri}}\in(0,(\pi-\kappa_w)/2)$ be the hyperbolic base angle of the isosceles triangle $\triangle Ov_*'v_*$, so that $2\alpha_{\mathrm{tri}}=\pi-\kappa_w-\Area_{\Hy^2}(\triangle Ov_*'v_*)$. At $v_*$, the counterclockwise hyperbolic turn from the rotated incoming tangent $(+\cos\alpha_{\mathrm{tri}},-\sin\alpha_{\mathrm{tri}})$ to the outgoing tangent $(-\cos\alpha_{\mathrm{tri}},-\sin\alpha_{\mathrm{tri}})$ equals $\pi+2\alpha_{\mathrm{tri}}=2\pi-\kappa_w-\Area_{\Hy^2}(\triangle Ov_*'v_*)<2\pi$, with no extra $2\pi$ winding because $\omega_{v_*}<2\pi$. This contradicts $\Theta_w=\gamma_{\mathrm{orig}}(v_*)>2\pi$. The case $\tau(v_*')\ge\pi$ is symmetric (with $\sigma'\le 0$). Next suppose any other vertex $v_k$ of $\widehat\Gamma$ (or any vertex when $\kappa_w=0$) has merged turn $\tau_k\ge\pi$. If we rotate so that the incoming edge has heading $0$, then $\theta(s)\in[\tau_k,2\pi]$ on the rest of $\widehat\Gamma$, so $\sin\theta(s)\le 0$ there. Since $\oint\sin\theta(s)\,ds=0$, the curve $\widehat\Gamma$ collapses to a doubled horizontal segment. If $\kappa_w>0$, this again gives $\Gamma=[v_*,v_*']$, which is already ruled out; if $\kappa_w=0$, it gives two opposite-ray turns of hyperbolic angle $\pi$ each, so $\Theta_w=2\pi$, contradicting $\Theta_w>2\pi$. Thus every turn of $\widehat\Gamma$ lies in $(0,\pi)$ and sums to $2\pi$, so $\widehat\Gamma$ bounds a simple closed convex polygon $\widehat F_w\subset\overline{B}(O,r_*)\subset B_{\Hy^2}(O,R)$, oriented counterclockwise. This proves~(1).

For~(2), closing $\Gamma$ by $[v_*',v_*]$ adds $\frac{1}{2}\int_{[v_*',v_*]}(x\,dy-y\,dx)=\Area_{\mathrm{Klein}}(\triangle Ov_*'v_*)=\frac{1}{2}r_*^2\sin\kappa_w$, so
\[
\sArea_{\mathrm{Klein}}(F_w) = \Area_{\mathrm{Klein}}(\widehat F_w) - \frac{1}{2}r_*^2\sin\kappa_w.
\]
When $\kappa_w>0$, the new hyperbolic interior angles $\iota_1,\iota_2$ of $\widehat F_w$ at $v_*,v_*'$ satisfy $\iota_1+\iota_2=(2\pi-\gamma_{\mathrm{orig}}(v_*))-\pi+2\alpha_{\mathrm{tri}}$, so the new hyperbolic exterior angles satisfy
\[
\gamma_{\mathrm{new}}(v_*) + \gamma_{\mathrm{new}}(v_*') = 2\pi - (\iota_1+\iota_2) = \gamma_{\mathrm{orig}}(v_*) + \kappa_w + \Area_{\Hy^2}(\triangle Ov_*'v_*).
\]
Hyperbolic Gauss--Bonnet on the simple convex polygon $\widehat F_w$ gives $\Area_{\Hy^2}(\widehat F_w)=A^*_w+\kappa_w+\Area_{\Hy^2}(\triangle Ov_*'v_*)\ge A^*_w+\kappa_w$, which holds trivially for $\kappa_w=0$ as well. Since $dA_{\Hy^2}=(1-r^2)^{-3/2}\,dA_{\mathrm{Klein}}\le\cosh^3(R)\,dA_{\mathrm{Klein}}$ on $B_{\Hy^2}(O,R)$, we conclude that
\[
\sArea_{\mathrm{Klein}}(F_w) \ge \cosh^{-3}(R)(A^*_w+\kappa_w) - \frac{1}{2}r_*^2\sin\kappa_w \ge \cosh^{-3}(R)\,A^*_w - \frac{1}{2}\kappa_w. \qedhere
\]
\end{proof}

\begin{lemma}\label{lem:non-obs}
Let $P=P(d,V,h)$ with $d\in D_c(V)$, $h\in\mathcal{H}_K(d)$, and $K\in\{0,-1\}$, and let $w\in V$ (with $\Theta_w\ge 2\pi$).
\begin{enumerate}[label=(\arabic*)]
\item The following conditions are equivalent: (a)~some face $F$ of the canonical cellulation $\mathcal{R}(P)$ has interior angle at least $\pi$ at $w$ (or contains $w$ in its interior); (b)~$w$ achieves equality in at least one defining non-convex quadrilateral inequality of $\mathcal{H}_K(d)$ (Sections~\ref{sec:var-k0} and~\ref{sec:var-convex}). When these equivalent conditions hold, we call $w$ \emph{obstructive}. Moreover, $h\in\Int\mathcal{H}_K(d)$ if and only if no vertex of $V$ is obstructive; in particular, when $|V|=1$, no vertex is obstructive and $\partial\mathcal{H}_K(d)=\emptyset$.
\item If $w$ is strictly conical ($\Theta_w>2\pi$) and $\kappa_w(P)=2\pi-\omega_w(P)\ge 0$, then $w$ is non-obstructive; equivalently, every obstructive strictly conical vertex $w$ satisfies $\omega_w(P)>2\pi$ ($\kappa_w(P)<0$).
\end{enumerate}
\end{lemma}

\begin{proof}
To prove that (b) implies (a) in~(1), suppose equality holds at $w$ on an immersed non-convex quadrilateral $Q=wkjl=\triangle wjk\cup\triangle wjl$ in $(\widetilde{S}_g,\tilde d)$ without interior cone points and with $\angle_w=\gamma_1+\gamma_2\ge\pi$, where $w,k,j,l$ may have repeated projections in $V$. When we extend $[w_k,w]$ past $w$, the geodesic enters $\triangle wjl$ and meets $[w_j,w_l]$ at a point $x_*\in[w_j,w_l]$. In case of equality, the support function ($\widetilde\tau$ for $K=0$, or $u$ for $K=-1$) coincides with the function of a single plane ($\widetilde\tau_{jkl}$ or $u_{jkl}$) along $[w_k,x_*]$. On a small angle-$\pi$ half-disk $D^+_\eps(w)\subset Q$ on the $w_j$-side of $[w_k,x_*]$, define $g(\phi):=\partial_r(\widetilde\tau-\widetilde\tau_{jkl})|_{r=0}(\phi)$ for $K=0$ and $g(\phi):=\partial_r(u_{jkl}-u)|_{r=0}(\phi)$ for $K=-1$. The quadratic and radial terms cancel, leaving $g(0)=g(\pi)=0$ and $g''+g\ge 0$ distributionally on $(0,\pi)$ with point masses proportional to $\psi_e\ge 0$ along any strict edges entering $\Int(D^+_\eps(w))$. Integrating against $\sin\phi\ge 0$, we obtain
\[
0 \le \int_0^\pi \sin(\phi)\bigl(g''(\phi)+g(\phi)\bigr)\,d\phi = g(\pi)+g(0) = 0,
\]
so no strict edge of $\mathcal{R}(P)$ enters $\Int(D^+_\eps(w))$, and the face of $\mathcal{R}(P)$ containing $D^+_\eps(w)$ has interior angle at least $\pi$ at $w$.

Conversely, suppose a flat face $F$ of $\mathcal{R}(P)$ has a sector $S$ at $w$ of angle at least $\pi$. Lift $S$ into a compatible triangulation $\widetilde{\mathcal{T}}$ of $(\widetilde{S}_g,\tilde d)$, where all triangles in $S$ share the support plane $\Pi_F$. Choose a fan $P_m=\bigcup_{r=1}^m\triangle(w,v_{r-1},v_r)\subset\widetilde F$ of minimal size $m\ge 2$ (every triangle corner is less than $\pi$) such that $\angle_w(v_0,v_{m-1})<\pi\le\angle_w(v_0,v_m)<2\pi$ and $P_m$ contains no interior vertices of $\widetilde V$; then $P_m$ embeds as a star-shaped simple $(m+2)$-gon in $\E^2$ or $\Hy^2$. If $m\ge 3$ and $\angle_w(v_{m-2},v_m)\ge\pi$, then $\triangle(w,v_{m-2},v_{m-1})\cup\triangle(w,v_{m-1},v_m)$ is a smaller fan with angle at least $\pi$ at $w$, contradicting minimality. Otherwise $\angle_w(v_{r-1},v_{r+1})<\pi$ for every $r=1,\dots,m-1$. By Gauss--Bonnet on the simple $(m+2)$-gon $P_m$ in $\E^2$ or $\Hy^2$,
\[
\angle_w(P_m) + \angle_{v_0}(P_m) + \angle_{v_m}(P_m) + \sum_{r=1}^{m-1} \angle_{v_r}(P_m) \le m\pi.
\]
Since $\angle_w(P_m)\ge\pi$ and $\angle_{v_0}(P_m),\angle_{v_m}(P_m)>0$, at least one index $r\in\{1,\dots,m-1\}$ satisfies $\angle_{v_r}(P_m)<\pi$. Then $\triangle(w,v_{r-1},v_r)\cup\triangle(w,v_r,v_{r+1})$ is a strictly convex flat quadrilateral inside $P_m$; flipping $[w,v_r]$ to $[v_{r-1},v_{r+1}]$ reduces the fan around $w$ to $m-1$ triangles, contradicting minimality. Hence $m=2$, and $Q=\triangle(w,v_0,v_1)\cup\triangle(w,v_1,v_2)$ is a non-convex immersed quadrilateral with $\angle_w\ge\pi$, no interior cone points, and equality at $w$.

If $w$ achieves equality in a defining non-convex quadrilateral $Q$, then the sum of weights on lifted corners projecting to $w$ satisfies $\sum_{\pi(m)=w}\lambda_m<1$: for $K=0$, $\sum_{\pi(m)=w}\lambda_m=1$ would give $\tau_w=\tau_w+K_Q$ with $K_Q>0$, while for $K=-1$, $\sum_{\pi(m)=w}\lambda_m\le\sum\lambda_m<1$. Hence raising $h_w$ by any $\delta>0$ (increasing $\tau_w$ or decreasing $u_w$ while fixing all other coordinates) violates $Q$ and leaves $\mathcal{H}_K(d)$. Thus $h\in\partial\mathcal{H}_K(d)$; in particular, when $|V|=1$, equality is impossible and $\partial\mathcal{H}_K(d)=\emptyset$. Conversely, if no vertex of $V$ is obstructive, fix any compact box $B$ containing $h$ in its interior (in $(0,\infty)^V$ for $K=0$ or $(0,\pi/2)^V$ for $K=-1$). Then $h$ satisfies every hinge in the finite set $\mathcal{Q}(B)$ strictly, so Proposition~\ref{prop:convex-finite}(2) gives $h\in\Int\mathcal{H}_K(d)$.

For~(2), assume $\Theta_w>2\pi$. An interior angle of a face of $\mathcal{R}(P)$ at $w$ equals the merged hyperbolic exterior angle $\gamma(v)$ at the corresponding merged vertex $v$ of $F_w$, which satisfies $\gamma(v)<\pi$ if and only if the merged Euclidean Klein turn $\omega(v)$ is less than $\pi$, because the differential of the Klein projection $T_v\Hy^2\to T_v\D^2$ is a linear isomorphism preserving antipodal pairs and its lifted circle homeomorphism satisfies $F(\phi+\pi)=F(\phi)+\pi$. Assume $\kappa_w\ge 0$. If $\kappa_w\in[\pi,2\pi)$, then $\omega_w\le\pi$; having $\gamma(v)\ge\pi$ would imply $\omega(v)\ge\pi\ge\omega_w$, merging all corners at a single vertex $v$ with $\gamma(v)=\Theta_w>2\pi$ and hence $\omega(v)>2\pi$ by the Klein differential argument of Lemma~\ref{lem:klein-cut}, a contradiction. If $\kappa_w=0$, every merged vertex $v$ of $F_w$ is a vertex of the simple convex polygon $\widehat F_w$ of Lemma~\ref{lem:klein-cut}(1), so $\omega(v)<\pi$ and $\gamma(v)<\pi$. Finally, suppose $\kappa_w\in(0,\pi)$. Every merged vertex $v\neq v_*$ of $F_w$ has $\omega(v)<\pi$ by Lemma~\ref{lem:klein-cut}(1). Suppose for contradiction that $\gamma_{\mathrm{orig}}(v_*)\ge\pi$. Then the interior angles $\iota_1,\iota_2\in(0,\pi)$ of $\widehat F_w$ at $v_*,v_*'$ satisfy $S:=\iota_1+\iota_2=2\alpha_{\mathrm{tri}}-(\gamma_{\mathrm{orig}}(v_*)-\pi)\le 2\alpha_{\mathrm{tri}}<\pi-\kappa_w<\pi$. Set $\ell:=d_{\Hy^2}(v_*',v_*)>0$ and
\[
C(\iota_1,\iota_2) := -\cos\iota_1\cos\iota_2+\sin\iota_1\sin\iota_2\cosh\ell = \frac{\cosh\ell-1}{2}\cos(\iota_1-\iota_2) - \frac{\cosh\ell+1}{2}\cos(\iota_1+\iota_2).
\]
Then $C(\iota_1,\iota_2)\le C(S/2,S/2)\le C(\alpha_{\mathrm{tri}},\alpha_{\mathrm{tri}})=\cos\kappa_w<1$. Consequently the hyperbolic lines extending $e_1$ from $v_*$ and $e_n$ from $v_*'$ meet at a finite point $X\in\Hy^2$ with $\widehat F_w\subseteq\triangle Xv_*'v_*$ and apex angle $\iota(X)=\arccos C(\iota_1,\iota_2)\ge\iota(X_{\mathrm{iso}}(S/2))$. Comparing areas, we obtain
\[
\Area_{\Hy^2}(\widehat F_w) \le \Area_{\Hy^2}(\triangle Xv_*'v_*) \le \Area_{\Hy^2}\bigl(\triangle X_{\mathrm{iso}}(S/2)v_*'v_*\bigr) \le \Area_{\Hy^2}(\triangle Ov_*'v_*),
\]
contradicting $\Area_{\Hy^2}(\widehat F_w)=A^*_w+\kappa_w+\Area_{\Hy^2}(\triangle Ov_*'v_*)>\Area_{\Hy^2}(\triangle Ov_*'v_*)$ from Lemma~\ref{lem:klein-cut}.
\end{proof}

\subsection{Polyhedral transport lemmas}\label{sec:kites-transport}

\begin{lemma}\label{lem:flat-del}
Let $P=P(d,V,h)$ with $d\in D_c(V)$, $h\in\mathcal{H}_K(d)$, and $K\in\{0,-1\}$, and let $v\in V$ be a flat vertex ($\Theta_v=2\pi$, $A^*_v=0$). Define the rescaled Euclidean subdifferential polygon $Q_v\subset T_{w_v}S_g\cong\R^2$ by
\begin{equation}\label{eq:flat-Qv}
Q_v := \begin{cases}
\dfrac{1}{2h_v}\,\partial\widetilde\tau(w_v) & (K=0), \\[10pt]
-\dfrac{1}{\sin h_v}\,\partial u(w_v) & (K=-1),
\end{cases}
\end{equation}
where $\partial u(w_v)$ denotes the superdifferential of the concave function $u$ at $w_v$. Then:
\begin{enumerate}[label=(\arabic*)]
\item We have
\begin{equation}\label{eq:flat-kappa-int}
\kappa_v(P) = 2\pi - \omega_v(P) = \iint_{Q_v} \frac{dx\,dy}{(1+x^2+y^2)^{3/2}} \ge 0.
\end{equation}
\item We have $\kappa_v(P)=0$ if and only if $\Area_{\E^2}(Q_v)=0$ ($Q_v$ is a point or straight segment). If in addition $|V|\ge 2$, deleting $v$ from $V$ leaves $P$ and $H_K$ unchanged.
\item Assuming $|V|\ge 2$, raising $h_v$ while fixing $h_i$ for $i\in V\setminus\{v\}$ stays inside $\mathcal{H}_K(d,V)$, moving linearly in $\tau_v$ upward to $\bar\tau_{\mathrm{PL}}(w_v)$ for $K=0$ or linearly in $u_v=\cos h_v$ downward to $\bar u_{\mathrm{PL}}(w_v)$ for $K=-1$, where $\bar\tau_{\mathrm{PL}}$ and $\bar u_{\mathrm{PL}}$ are the canonical support functions of $h|_{V\setminus\{v\}}\in\mathcal{H}_K(d,V\setminus\{v\})$. Along this segment, $\partial H_K/\partial h_v=-\kappa_v\le 0$; at the endpoint $h_v=h_{\mathrm{env}}(v)$, where $h_{\mathrm{env}}(v):=\sqrt{\bar\tau_{\mathrm{PL}}(w_v)}$ for $K=0$ and $h_{\mathrm{env}}(v):=\arccos\bar u_{\mathrm{PL}}(w_v)$ for $K=-1$, we have $\kappa_v=0$, and deleting $v$ gives $H_K(d,V\setminus\{v\},h|_{V\setminus\{v\}})\le H_K(d,V,h)$ without altering any $h_i$ ($i\neq v$).
\end{enumerate}
\end{lemma}

\begin{proof}
Around the smooth point $w_v$, let $\hat n_1,\dots,\hat n_n\in S^1\subset\R^2$ be the unit outgoing edge directions advancing counterclockwise by $\gamma_{j,j+1}\in(0,\pi)$ with sum $2\pi$. For $K=0$, in Euclidean coordinates centered at $w_v=0$, on each brick $\Delta_j$ we have $\widetilde\tau(x)=\tau_v+2\omega_j\cdot x-\|x\|^2$ with $z_j:=\omega_j/h_v=(2h_v)^{-1}\nabla\widetilde\tau|_{\Delta_j}(0)$, which satisfies $z_j\cdot\hat n_j=(\tau_{u_j}-\tau_v+\ell_j^2)/(2h_v\ell_j)=\sinh\rho_j$, $(z_j-z_{j-1})\cdot\hat n_j^\perp=(2h_v)^{-1}[\partial\widetilde\tau/\partial n_{e_j}]\ge 0$, and $(z_j-z_{j-1})\cdot\hat n_j=0$. For $K=-1$, developing $w_v=(1,0,0)\in\Hy^2\subset\R^{2,1}$, on each brick $\Delta_j$ we have $u(x)=-\langle x,c_{\mathrm{vec}}^{(j)}\rangle_{2,1}$ with $c_{\mathrm{vec}}^{(j)}=(\cos h_v,c_1^{(j)},c_2^{(j)})$. Along $w_{u_j}=(\cosh\ell_j)w_v+(\sinh\ell_j)(0,\hat n_j)$, we obtain $u_{u_j}=\cosh\ell_j\cos h_v-\sinh\ell_j\,(c_1^{(j)},c_2^{(j)})\cdot\hat n_j$, so $z_j:=(\sin h_v)^{-1}(c_1^{(j)},c_2^{(j)})=-(\sin h_v)^{-1}\nabla_{\Hy^2}u|_{\Delta_j}(w_v)$ satisfies $z_j\cdot\hat n_j=\sinh\rho_j$, $(z_j-z_{j-1})\cdot\hat n_j^\perp=(\sin h_v)^{-1}(-[\partial u/\partial n_{e_j}])\ge 0$, and $(z_j-z_{j-1})\cdot\hat n_j=0$.

In both cases, $Q_v=\conv\{z_1,\dots,z_n\}$ is a closed convex polygon, oriented counterclockwise, with edge lines $z\cdot\hat n_j=\sinh\rho_j$ and $z_j-z_{j-1}=\lambda_j\hat n_j^\perp$ ($\lambda_j\ge 0$). Set $R(z):=\sqrt{1+\|z\|^2}$ and define the symmetric positive-definite matrix $A(z):=(I+zz^T)^{1/2}=I+(R+1)^{-1}zz^T$. Then
\[
\frac{\langle A(z_j)\hat n_j,A(z_j)\hat n_{j+1}\rangle}{\|A(z_j)\hat n_j\|\,\|A(z_j)\hat n_{j+1}\|} = \frac{(z_j\cdot\hat n_j)(z_j\cdot\hat n_{j+1})+\cos\gamma_{j,j+1}}{\cosh\rho_j\cosh\rho_{j+1}} = \cos\omega_{j,j+1},
\]
so $\omega_{j,j+1}$ equals the Euclidean angle between $A(z_j)\hat n_j$ and $A(z_j)\hat n_{j+1}$. Let $\Theta(z,\theta)\in(\theta-\pi/2,\theta+\pi/2)$ be the single-valued polar angle of $A(z)(\cos\theta,\sin\theta)$. Summing by parts around $\theta_{n+1}=\theta_1+2\pi$, we obtain
\[
\kappa_v = \sum_{j=1}^n \bigl(\Theta(z_j,\theta_j) - \Theta(z_{j-1},\theta_j)\bigr).
\]
Along $[z_{j-1},z_j]$, rotated so that $\hat n_j=(1,0)$ and $z(s)=(a,s)$ with $a=\sinh\rho_j$, differentiating $\tan\Theta((a,s),0)=as/(R+1+a^2)$ using $R^2=1+a^2+s^2$ gives $\partial\Theta/\partial s=a/(R(R+1))$. Since $a\,ds=x\,dy-y\,dx$, we apply Green's theorem to the smooth $1$-form $(x\,dy-y\,dx)/(R(R+1))$, whose exterior derivative has density $2/(R(R+1))-(R-1)(R+1)(2R+1)/(R^3(R+1)^2)=R^{-3}$, and obtain~(1) and~(2).

For~(3), because $V\setminus\{v\}$ is nonempty and $\Theta_v=2\pi$, the support function $\widetilde\tau$ (or $u$) is Q-convex (or hyperbolically concave) across $w_v$, so $h|_{V\setminus\{v\}}$ satisfies all defining inequalities of $\mathcal{H}_K(d,V\setminus\{v\})$. Its canonical extension $\bar\tau_{\mathrm{PL}}\ge\widetilde\tau$ (or $\bar u_{\mathrm{PL}}\le u$) agrees with $h$ on $V\setminus\{v\}$ and defines a point of $\mathcal{H}_K(d,V)$. By convexity of $P(d,V)$ (or $\mathcal{U}_{-1}(d,V)$), the straight segment from $h$ to $(h|_{V\setminus\{v\}},h_{\mathrm{env}}(v))$ lies in $\mathcal{H}_K(d,V)$ with $\partial H_K/\partial h_v=\omega_v-2\pi=-\kappa_v\le 0$. At $h_{\mathrm{env}}(v)$, the polygon $Q_v$ degenerates to a point or crease segment, so $\kappa_v=0$ and deleting $v$ preserves both $P$ and $H_K$.
\end{proof}

\begin{lemma}\label{lem:eta-chip}
Let $d\in D_c(V)$ with $|V|\ge 2$ have a flat vertex $v'\in V$ ($\Theta_{v'}=2\pi$), and let $P'=P(d,V\setminus\{v'\},h')$ satisfy $h'\in\Int\mathcal{H}_K(d,V\setminus\{v'\})$ and $h'_i\ge h_{\min,0}>0$ (with $h'_i<\pi/2$ for $K=-1$) for all $i\in V\setminus\{v'\}$. Then for all sufficiently small $\eta>0$, setting $\tau'_{v'}:=\bar\tau_{\mathrm{PL}}(w_{v'})-\eta$ for $K=0$ or $u'_{v'}:=\bar u_{\mathrm{PL}}(w_{v'})+\eta$ for $K=-1$ produces $h=(h',h'_{v'})\in\Int\mathcal{H}_K(d,V)$ with $h'_{v'}>h_{\min,0}$, unchanged heights on $V\setminus\{v'\}$, and
\[
\lim_{\eta\downarrow 0} H_K\bigl(d,V,(h',h'_{v'})\bigr) = H_K\bigl(d,V\setminus\{v'\},h'\bigr).
\]
\end{lemma}

\begin{proof}
Since $h'\in\Int\mathcal{H}_K(d,V\setminus\{v'\})$, every face of $\mathcal{R}(P')$ is a strictly convex Euclidean ($K=0$) or hyperbolic ($K=-1$) polygon with all interior angles less than $\pi$. We first check that $h_{\mathrm{env}}(v')>h_{\min,0}$ strictly. The point $w_{v'}$ lies either in the interior of a face $F_1$ or in the interior of a strict edge $e_{jk}$ (possibly a loop $j=k$) of $\mathcal{R}(P')$. In a lifted development into $\E^2$ or $\Hy^2$, we can write $w_{v'}=\sum_a \lambda_a w_{p_a}$ with $\lambda_a\ge 0$ and at least two weights $\lambda_a>0$ on distinct developed vertices $w_{p_a}$. For $K=0$, we have $\sum\lambda_a=1$ and
\[
\bar\tau_{\mathrm{PL}}(w_{v'}) = \sum_a \lambda_a \tau'_{p_a} + \sum_a \lambda_a \|w_{p_a}-w_{v'}\|^2 > \min_a \tau'_{p_a} \ge h_{\min,0}^2.
\]
For $K=-1$, taking $-\langle w_{v'},\cdot\rangle_{2,1}$ gives $1=\sum_a \lambda_a\cosh d_{\Hy^2}(w_{v'},w_{p_a})>\sum_a\lambda_a$, so
\[
0 < \bar u_{\mathrm{PL}}(w_{v'}) = \sum_a \lambda_a u'_{p_a} < \max_a u'_{p_a} \le \cos h_{\min,0}.
\]
Hence $h'_{v'}>h_{\min,0}$ (and $h'_{v'}<\pi/2$ for $K=-1$) for all small $\eta>0$.

To prove $(h',h'_{v'})\in\Int\mathcal{H}_K(d,V)$, we treat both $w_{v'}\in\Int(F_1)$ and the case of a boundary crease in which a self-glued lifted face $\widetilde F$ of $\mathcal{R}(P')$ contains $m\ge 1$ lifted copies $w_{v'}^{(1)},\dots,w_{v'}^{(m)}$ of $w_{v'}$ in the interiors of $m$ distinct boundary edges $e^{(1)},\dots,e^{(m)}$ of $\widetilde F$. Each open edge of $\mathcal{R}(P')$ is embedded in $S_g\setminus(V\setminus\{v'\})$ and therefore holds at most one lift of $w_{v'}$. Work on each lifted face $\widetilde F$ meeting $\Gamma\cdot\{w_{v'}\}$ in $\E^2$ for $K=0$, or in the Klein disk $\D^2$ for $K=-1$. In the hyperbolic case, $1$-homogeneous concave perturbations $\delta=\hat u-\bar u_{\mathrm{PL}}$ on $\cone(\widetilde F)\subset\R^{2,1}$ correspond bijectively to Euclidean concave functions $f(q):=\sqrt{1-\|q\|^2}\,\delta(x(q))$ on the strictly convex Euclidean polygon $\widetilde F_{\mathrm{Klein}}\subset\D^2$, where $x(q)=(1,q_1,q_2)/\sqrt{1-\|q\|^2}$, and the $1$-homogeneous upper concave hull is $\SO^+(2,1)$-invariant. Prescribe $f(q_{p_b})=0$ at every old vertex $q_{p_b}$ of $\widetilde F$, and prescribe $f(q_{v'}^{(a)})=-\eta$ for $K=0$ or $f(q_{v'}^{(a)})=+\eta\sqrt{1-\|q_{v'}^{(a)}\|^2}>0$ for $K=-1$ at every lifted copy $q_{v'}^{(a)}$ ($a=1,\dots,m$). Let $\hat f_\eta$ be the Euclidean lower convex hull ($K=0$) or upper concave hull ($K=-1$) of these data on $\widetilde F$.

Each old vertex $q_{p_b}$ is an extreme point of the strictly convex polygon $\widetilde F$, so there is an affine function $L_b$ vanishing at $q_{p_b}$ and strictly positive at all other data points; comparing with $\mp ML_b$ for large $M>0$ gives $\hat f_\eta(q_{p_b})=0$. If $w_{v'}\in\Int(\widetilde F)$ ($m=1$), then $\hat f_\eta$ is the strict pyramid from $(q_{v'},f(q_{v'}))$ to $\partial\widetilde F$, whose faces are triangles with all angles less than $\pi$ and whose radial edges $[q_{v'},q_{p_b}]$ all have $\psi>0$ by strict convexity of $\widetilde F$. If instead $q_{v'}^{(a)}\in\Int(e^{(a)})$ ($a=1,\dots,m$), let $\ell_a$ be an affine function vanishing along $e^{(a)}$ and strictly positive on $\widetilde F\setminus e^{(a)}$. Any $1$-dimensional affine supporting function $a_1$ of the three-point data $(0,f(q_{v'}^{(a)}),0)$ along $e^{(a)}$ extends to a $2$-dimensional affine function $A(q)=a_1(q)\mp M\ell_a(q)$ ($-$ for $K=0$, $+$ for $K=-1$) agreeing with $a_1$ on $e^{(a)}$ and lying strictly below ($K=0$) or above ($K=-1$) all data on $\widetilde F\setminus e^{(a)}$ once $M$ is sufficiently large. Therefore $\hat f_\eta|_{e^{(a)}}$ coincides with the two-piece affine interpolation of $(0,f(q_{v'}^{(a)}),0)$ along $e^{(a)}$. In particular, $\hat f_\eta(q_{v'}^{(a)})=f(q_{v'}^{(a)})$, and adjacent lifted faces match along every subdivided crease edge $e^{(a)}$, so $\delta$ glues continuously across $e^{(a)}$.

Every $2$-dimensional face $F_0$ of $\hat f_\eta$ on $\widetilde F$ is a convex polygon contained in $\widetilde F$ with vertices in $\{q_{p_b}\}\cup\{q_{v'}^{(a)}\}$. At any old vertex $q_{p_b}$, we have $\angle_{q_{p_b}}(F_0)\le\angle_{q_{p_b}}(\widetilde F)<\pi$. At any boundary point $q_{v'}^{(a)}\in\Int(e^{(a)})$, the polygon $F_0$ lies on one side of the line carrying $e^{(a)}$, so $\angle_{q_{v'}^{(a)}}(F_0)=\pi$ would imply that $F_0$ contains a neighborhood of $q_{v'}^{(a)}$ inside $e^{(a)}$, making $\hat f_\eta$ affine across $q_{v'}^{(a)}$ along $e^{(a)}$. That is impossible because $\hat f_\eta|_{e^{(a)}}$ vanishes at both endpoints of $e^{(a)}$ and takes the nonzero value $f(q_{v'}^{(a)})$ at $q_{v'}^{(a)}$. Every interior angle of every face $F_0$ is therefore strictly less than $\pi$, and every interior edge between distinct faces of $\hat f_\eta$ has $\psi>0$.

Finally, because the prescribed values scale linearly with $\eta$, we have $\hat f_\eta=\eta\hat f_1$, so the face decomposition is independent of $\eta$ and its slopes are $O(\eta)$. For all sufficiently small $\eta>0$, every outer boundary edge of $\widetilde F$, along with both halves of each subdivided crease edge, retains $\psi>0$. Hence $(h',h'_{v'})\in\Int\mathcal{H}_K(d,V)$. Continuity of the brick geometry as $\eta\downarrow 0$ gives $\lim_{\eta\downarrow 0}H_K(d,V,(h',h'_{v'}))=H_K(d,V\setminus\{v'\},h')$.
\end{proof}

\begin{lemma}\label{lem:obs-rem}
Let $K\in\{0,-1\}$.
\begin{enumerate}[label=(\arabic*)]
\item For any $d\in D_{sc}(V)$ and $h\in\mathcal{H}_K(d)$, there exists $h'\in\Int\mathcal{H}_K(d)$ such that $h'_i\le h_i$ for all $i\in V$, $\min_V h'=\min_V h$, and $H_K(d,h')\le H_K(d,h)$ (strictly if $h\in\partial\mathcal{H}_K(d)$).
\item For any $d\in D_c(V)$ and any $h'\in\Int\mathcal{H}_K(d)$, there exists an open neighborhood $N(d,\zeta)\subset D_c(V)$ such that $h'\in\Int\mathcal{H}_K(d')$ for all $d'\in N(d,\zeta)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), if $h\in\Int\mathcal{H}_K(d)$ (which holds when $|V|=1$ by Lemma~\ref{lem:non-obs}(1)), take $h':=h$. Suppose $h\in\partial\mathcal{H}_K(d)$. Fix a compact box $B$ containing $h$ with room above $\max_V h$: set $B:=[\min_V\tau,(\max_V h+1)^2]^V$ in $\tau$-coordinates for $K=0$, or choose $\delta_0\in(0,\pi/2-\max_V h)$ and set $B:=[\sin\delta_0,\cos(\min_V h)]^V$ in $u$-coordinates for $K=-1$. By Proposition~\ref{prop:convex-finite}(2), $\mathcal{H}_K(d)\cap B$ is cut out by the finite set $\mathcal{Q}(B)$ of non-convex hinges occurring in triangulations of $\mathfrak{T}(B)$. Moreover, every obstructive vertex $w\in O(h)$ achieves equality in at least one hinge $Q_*\in\mathcal{Q}(B)$ centered at $w$. Indeed, by the proof of Lemma~\ref{lem:non-obs}(1), raising $h_w$ by any small $\delta>0$, replacing $\tau_w$ by $\tau_w+\delta$ for $K=0$ or $u_w$ by $u_w-\delta$ for $K=-1$ while fixing all other coordinates, remains in $B$ and leaves $\mathcal{H}_K(d)$, so Proposition~\ref{prop:convex-finite}(2) provides a hinge $Q_\delta\in\mathcal{Q}(B)$ violated by this perturbed vector. Since all weights $\lambda_m$ are non-negative, raising $h_w$ can only relax inequalities centered at vertices $i\neq w$; hence $Q_\delta$ is centered at $w$. As $\mathcal{Q}(B)$ is finite, we can pick $\delta_n\downarrow 0$ and a subsequence along which a single hinge $Q_*\in\mathcal{Q}(B)$ centered at $w$ achieves equality at $h$.

Let $O\subseteq V$ be the nonempty set of obstructive vertices of $P(d,V,h)$. By Lemma~\ref{lem:non-obs}(2), every $v\in O$ satisfies $\omega_v>2\pi$, so $\partial H_K/\partial h_v>0$. Choose $v_*\in\argmin_{v\in O} h_v$. For $K=0$, every tight defining inequality $Q\in\mathcal{Q}(B)$ at $v_*$ takes the form $\tau_{v_*}=\sum_{m\in I_+}\lambda_m\tau_m+K_Q$ with $\sum\lambda_m=1$ and $K_Q>0$, so $\tau_{v_*}>\min_{I_+}\tau$. Some $i_0\in I_+$ therefore satisfies $\tau_{i_0}<\tau_{v_*}$, so $i_0\notin O$ and $\min_O\tau=\tau_{v_*}>\min_V\tau$. Deform $\tau_v(\xi):=\tau_v-\xi$ for $v\in O$ and $\tau_i(\xi):=\tau_i$ for $i\notin O$ with small $\xi>0$. For every $i\in O$, since $\sum_{m\in O}\lambda_m\le 1$, we have
\[
\tau_i(\xi) = \tau_i - \xi \le \sum_{m\in O}\lambda_m(\tau_m-\xi) + \sum_{m\notin O}\lambda_m\tau_m + K_Q,
\]
with strict inequality at $i=v_*$ on every tight $Q\in\mathcal{Q}(B)$ because $i_0\notin O$ has $\lambda_{i_0}>0$. Moreover, $(dH_0/d\xi)|_{0^+}=-\sum_{v\in O}(\omega_v-2\pi)/(2h_v)<0$.

For $K=-1$, every tight defining inequality $Q\in\mathcal{Q}(B)$ at $v_*$ (where $u_{v_*}=\max_O u$) reads $u_{v_*}=\sum_{m\in I_+}\lambda_m u_m$ with $\sum\lambda_m<1$ and $u>0$, so $u_{v_*}<\max_{I_+}u$. Some $i_0\in I_+$ has $u_{i_0}>u_{v_*}$, hence $i_0\notin O$ and $\max_O u<\max_V u$ ($\min_O h>\min_V h$). Deform $u_v(\xi):=e^{\xi}u_v$ for $v\in O$ and $u_i(\xi):=u_i$ for $i\notin O$ with small $\xi>0$. For every $i\in O$,
\[
u_i(\xi) = e^\xi u_i \ge e^\xi \sum_m \lambda_m u_m \ge \sum_{m\in O}\lambda_m e^\xi u_m + \sum_{m\notin O}\lambda_m u_m,
\]
with strict inequality at $i=v_*$ on every tight $Q\in\mathcal{Q}(B)$ because $e^\xi u_{i_0}>u_{i_0}$. Here $(dH_{-1}/d\xi)|_{0^+}=-\sum_{v\in O}(\omega_v-2\pi)\cot h_v<0$.

Since $\mathcal{Q}(B)$ is finite and $h(\xi)$ stays inside $B$, choosing $\xi>0$ sufficiently small preserves $\min_V h(\xi)=\min_V h$ and all finitely many strict inequalities in $\mathcal{Q}(B)$. This gives $h(\xi)\in\mathcal{H}_K(d)\cap B$ with $h_i(\xi)\le h_i$, $H_K(d,h(\xi))<H_K(d,h)$, and $O(h(\xi))\subseteq O\setminus\{v_*\}$. Iterating at most $|V|$ times, we obtain $h'\in\Int\mathcal{H}_K(d)$ satisfying~(1).

For~(2), at $h'\in\Int\mathcal{H}_K(d)$ for any $d\in D_c(V)$, every face $F$ of $\mathcal{R}(P(d,V,h'))$ is a strictly convex polygon bounded by edges with $\psi_e>0$. For $d'\in D_c(V)$ sufficiently close to $d$, every perturbed face $F(d')$ remains strictly convex with no three vertices collinear, so every triangle in its lower-convex ($K=0$) or upper-concave ($K=-1$) hull for $h'$ stays uniformly non-degenerate with plane normal $O(\|d'-d\|)$-close to that of $F$. Consequently every outer boundary edge retains $\psi_e(d',h')>0$, every interior diagonal has $\psi\ge 0$, and every face of $\mathcal{R}(P(d',V,h'))$ has all interior angles less than $\pi$. Hence $h'\in\Int\mathcal{H}_K(d')$.
\end{proof}

\begin{lemma}\label{lem:cont}
Let $t\mapsto d_t\in D_c(V)$ ($t\in[0,T]$, $K\in\{0,-1\}$) be a piecewise-$C^1$ path of $\CAT(K)$ cone-metrics on a fixed finite vertex set $V$ such that $d_t\in D_{sc}(V)$ for all $t\in(0,T)$. Let $h_0\in\mathcal{H}_K(d_0)$ satisfy $h_{0,i}\ge h_{\min,0}>0$ (and $\max_V h_0<\pi/2$ for $K=-1$), and assume either $d_0\in D_{sc}(V)$ or $h_0\in\Int\mathcal{H}_K(d_0)$. Suppose there exist $M_0<\infty$ and $\Phi\in L^1([0,T],[0,\infty))$ such that for every $t\in(0,T)$ and every $h\in\mathcal{H}_K(d_t)$ with $h_{\min,0}\le h_i\le h_{0,i}$ ($i\in V$), we have $\max_{S_g}\widetilde\tau\le M_0$ (for $K=0$) and the signed bound
\begin{equation}\label{eq:cont-signed}
\sum_{e\in E(\mathcal{T}_h)} \psi_e\,\dot\ell_e(t) \le \Phi(t).
\end{equation}
Then there exists $h_T\in\mathcal{H}_K(d_T)$ such that:
\begin{enumerate}[label=(\arabic*)]
\item $h_{\min,0}\le h_{T,i}\le h_{0,i}$ for all $i\in V$;
\item $H_K(d_T,h_T) \le H_K(d_0,h_0) + \int_0^T \Phi(t)\,dt$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $I\subseteq[0,T]$ be the set of $t$ admitting $h_t\in\mathcal{H}_K(d_t)$ with $h_{\min,0}\le h_{t,i}\le h_{0,i}$ and $H_K(d_t,h_t)\le H_K(d_0,h_0)+\int_0^t\Phi(s)\,ds$. Clearly $0\in I$. Given $t\in I$ with $t<T$, set $h'_0:=h_0$ if $t=0$ and $h_0\in\Int\mathcal{H}_K(d_0)$; otherwise $d_t\in D_{sc}(V)$, and Lemma~\ref{lem:obs-rem}(1) gives $h'_t\in\Int\mathcal{H}_K(d_t)$ with $h_{\min,0}\le h'_{t,i}\le h_{t,i}\le h_{0,i}$ and $H_K(d_t,h'_t)\le H_K(d_t,h_t)$. By Lemma~\ref{lem:obs-rem}(2), we have $h'_t\in\Int\mathcal{H}_K(d_s)$ for all $s\in[t,t+\zeta]$ for some $\zeta>0$. Holding $h_s:=h'_t$ fixed on $[t,t+\zeta]$ and integrating $dH_K/ds=\sum_e\psi_e\dot\ell_e(s)\le\Phi(s)$ (Proposition~\ref{prop:reg}) gives $[t,t+\zeta]\subset I$, so $I$ is right-open.

To prove closedness, let $t_n\in I$ satisfy $t_n\uparrow t_*\le T$ with witnesses $h^{(n)}\in\mathcal{H}_K(d_{t_n})$, and pass to a subsequence with $h^{(n)}\to h_*\in[h_{\min,0},\max h_0]^V$. Set $D_{\max}:=\max_{t\in[0,T]}\diam(S_g,d_t)$. By Lemma~\ref{lem:grad-harnack}, the support functions are uniformly bounded and equi-Lipschitz on $S_g$: for $K=0$, $\widetilde\tau^{(n)}$ is bounded by $M_0$ and $2\sqrt{M_0}$-Lipschitz; for $K=-1$, $u^{(n)}$ takes values in $[e^{-D_{\max}}\cos(\max h_0),\cos h_{\min,0}]$ and is $1$-Lipschitz. Evaluating at edge midpoints, we bound all compatible edge lengths uniformly, with $\ell_e\le 2\sqrt{M_0}$ for $K=0$ and $\ell_e\le 2\arccosh(e^{D_{\max}})$ for $K=-1$. Fix a compact box $B$ containing $h_*$ inside $(0,\infty)^V$ for $K=0$ or $(0,\pi/2)^V$ for $K=-1$, represented in $\tau$- or $u$-coordinates. By Proposition~\ref{prop:convex-finite}(2) applied to $(S_g,d_{t_*})$, to prove $h_*\in\mathcal{H}_K(d_{t_*})$ it suffices to verify every hinge $Q_*=ikjl=\triangle ijk\cup\triangle ijl\in\mathcal{Q}(B)$ with $\angle_i(Q_*)\ge\pi$, occurring in a geodesic triangulation $\mathcal{T}_*\in\mathfrak{T}(B)$ of $(S_g,d_{t_*})$. Because no open edge of $\mathcal{T}_*$ contains any vertex of $V$, the lifted closed quadrilateral $\overline{Q}_*$ in $(\widetilde S_g,\tilde d_{t_*})$ meets $\widetilde V$ only at $\{i,j,k,l\}$; hence for all sufficiently large $n$, the perturbed quadrilateral $Q_n$ in $(\widetilde S_g,\tilde d_{t_n})$ satisfies $\overline{Q}_n\cap\widetilde V=\{i,j,k,l\}$. If $\angle_i(Q_*)>\pi$, or if $\angle_i(Q_*)=\pi$ with $\angle_i(Q_n)\ge\pi$ along a subsequence, then $Q_n$ is a non-convex quadrilateral of $d_{t_n}$ without interior cone points, and its defining inequality passes to the limit. If instead $\angle_i(Q_*)=\pi$ (so $i\in(k,l)$ and $\angle_j(Q_*),\angle_k(Q_*),\angle_l(Q_*)<\pi$) and $\angle_i(Q_n)<\pi$ for all large $n$, then $Q_n$ is strictly convex, so its open diagonal $(k,l)$ lies in $\Int(Q_n)$, avoids $\widetilde V$ in its interior, and passes within $\eps_n\to 0$ of $i$ at some point $x_n\in(k,l)$. We apply $1$-dimensional Q-convexity ($K=0$) or hyperbolic concavity ($K=-1$) along $[k,l]$ at $x_n$ by Lemma~\ref{lem:cone-jump}(1); by uniform Lipschitzness, $|\widetilde\tau^{(n)}(x_n)-\tau_i^{(n)}|=O(\eps_n)\to 0$ for $K=0$ or $|u^{(n)}(x_n)-u_i^{(n)}|=O(\eps_n)\to 0$ for $K=-1$, which transfers the $\angle_i(Q_*)=\pi$ inequality to $h_*$. Hence $h_*\in\mathcal{H}_K(d_{t_*})$. Continuity of $H_K$ on $\mathcal{H}_K(D_c(V))$ (Proposition~\ref{prop:reg}) gives $t_*\in I$, so $I=[0,T]$.
\end{proof}
\space
\section{The variational proof of Theorem~\ref{thm:var-ads}}\label{sec:var}

We construct the Minkowski and $\AdS^3$ bricks and the functionals $H_K$ on the admissible height spaces, and then prove Theorem~\ref{thm:var-ads} for $K=-1$ and global minimality for $K=0$.

\subsection{Minkowski bricks and the admissible domain for \texorpdfstring{$K=0$}{K = 0}}\label{sec:var-k0}
For $d\in D_c(V)$ with $K=0$ and a height vector $h\in(0,\infty)^V$, we set $\tau_i:=h_i^2\in(0,\infty)$. On any non-degenerate Euclidean triangle $\Delta=(1,2,3)$ developed to $w_1,w_2,w_3\in\R^2$, the linear system $\tau_i=t_0^2-\|w_i-\omega\|^2$, equivalently $2\omega\cdot w_i+(t_0^2-\|\omega\|^2)=\tau_i+\|w_i\|^2$, has a unique solution $\omega\in\R^2$ and $t_0(\Delta)^2=\tau_i+\|w_i-\omega\|^2\ge\max_i\tau_i>0$. This realizes $\Delta$ as a spacelike triangle in $I^+(O)\subset\R^{2,1}$ at timelike distance $t_0(\Delta)$ from $O$, with hyperbolic base edge lengths $\cosh a_{12}=(h_1^2+h_2^2+\ell_{12}^2)/(2h_1h_2)>1$, radial quantity $R_{12}:=h_1\cosh\rho_{12}=h_2\cosh\rho_{21}>0$, height relation $t_0(\Delta)=R_{12}\cosh\alpha_{123}$, and outward normal derivative $\partial\widetilde\tau/\partial n_e=-2R_{12}\sinh\alpha_{123}$~\cite[\S3]{Bru25}. Across an edge $e=(12)$ separating $\Delta_3$ and $\Delta_4$,
\begin{equation}\label{eq:jump-k0}
\left[\frac{\partial\widetilde\tau}{\partial n_e}\right] := \frac{\partial\widetilde\tau^{(4)}}{\partial n_e} - \frac{\partial\widetilde\tau^{(3)}}{\partial n_e} = 2R_{12}(\sinh\alpha_{123}+\sinh\alpha_{124}) = 4R_{12}\sinh\!\left(\frac{\psi_e}{2}\right)\cosh\!\left(\frac{\alpha_{123}-\alpha_{124}}{2}\right) \ge 0
\end{equation}
if and only if $\psi_e\ge 0$ (Q-convexity of $\widetilde\tau$).

Since $\Theta_v\ge 2\pi$ at every vertex on the oriented surface $S_g$, no triangle can be self-glued along an edge, as doing so would create a vertex of angle less than $\pi$. Thus for every edge $e$ of every geodesic triangulation $\mathcal{T}$, the two incident triangles $\Delta_3,\Delta_4$ are distinct and $\Int(\Delta_3)\cup\Int(e)\cup\Int(\Delta_4)$ is an embedded open disk in $S_g$; every strictly convex hinge is therefore flippable. By~\cite[Theorem~3, Propositions~4.24 and~4.26]{Bru25}, the map $\tau=h^2$ sends the admissible height space $\mathcal{H}_0(d)$ diffeomorphically onto the convex domain $P(d)\subset(0,\infty)^V$ defined by the affine non-convex quadrilateral inequalities
\begin{equation}\label{eq:k0-quad}
\tau_C \le \sum_{m\in\{A,B,D\}}\lambda_m\tau_m + K_Q,
\qquad
K_Q := \sum_{m\in\{A,B,D\}}\lambda_m\|m-C\|^2 > 0,
\end{equation}
over all immersed non-convex quadrilaterals $ABCD$ without interior cone points with $\angle_C\ge\pi$ and $C=\sum_{m\in\{A,B,D\}}\lambda_m m$ ($\lambda_A\ge 0$, $\lambda_B,\lambda_D>0$, $\sum\lambda_m=1$). Constant heights lie in $\Int P(d)$, and translations $\tau\mapsto\tau+c\cdot\mathbf{1}_V$ preserve $P(d)$ and the canonical cellulation $\mathcal{R}(P)$ whenever $\tau+c\cdot\mathbf{1}_V\in(0,\infty)^V$.

\subsection{Anti-de Sitter bricks and the Schl\"afli formula}\label{sec:var-ads}

\begin{proposition}\label{prop:ads-brick}
Let $\Delta=(1,2,3)$ be a non-degenerate hyperbolic triangle ($\ell_{12},\ell_{23},\ell_{31}>0$ satisfying the strict triangle inequalities), and let $(h_1,h_2,h_3)\in(0,\pi/2)^3$ with $u_i:=\cos h_i\in(0,1)$. Develop $\Delta$ into $\Pi_0:=\{x_1=0,\ x_0>0\}\cap\widetilde{\AdS}^3\cong\Hy^2$ with vertices $w_1,w_2,w_3\in\Pi_0$ satisfying $\langle w_i,w_j\rangle_{2,1}=-\cosh\ell_{ij}$. Then:
\begin{enumerate}[label=(\arabic*)]
\item There is a unique point $c_{-1}=(c_0,c_1,c_2,c_3)\in\widetilde{\AdS}^3$ with $c_1>0$ and $\langle w_i,c_{-1}\rangle_{2,2}=-\cos h_i$ for $i=1,2,3$. It is determined by $\langle w_i,c_{\mathrm{vec}}\rangle_{2,1}=-u_i$ for $c_{\mathrm{vec}}=(c_0,c_2,c_3)$ and $c_1:=\sqrt{1+\langle c_{\mathrm{vec}},c_{\mathrm{vec}}\rangle_{2,1}}\ge\max_i\sin h_i>0$.
\item The base projections $q_i:=(w_i-\cos(h_i)\,c_{-1})/\sin h_i$ ($i=1,2,3$) lie in the same connected sheet $H_0\cong\Hy^2$ of $c_{-1}^\perp\cap\widetilde{\AdS}^3$, with pairwise hyperbolic distances
\begin{equation}\label{eq:ads-base-dist}
\cosh a_{ij} = -\langle q_i,q_j\rangle_{2,2} = \frac{\cosh\ell_{ij}-\cos h_i\cos h_j}{\sin h_i\sin h_j} = 1 + \frac{\cosh\ell_{ij}-\cos(h_i-h_j)}{\sin h_i\sin h_j} > 1,
\end{equation}
and span a non-degenerate compact hyperbolic triangle $\triangle q_1q_2q_3\subset H_0$.
\item For every $q\in\triangle q_1q_2q_3$, the timelike ray $r\mapsto p(q,r)=\cos(r)\,c_{-1}+\sin(r)\,q$ meets $\Pi_0$ at a unique smooth height $h(q)\in(0,\pi/2)$, and $q\mapsto p(q,h(q))$ is a diffeomorphism from $\triangle q_1q_2q_3$ onto $\triangle w_1w_2w_3$. Consequently, the brick
\[
B_{123} := \bigl\{p(q,r) : q\in\triangle q_1q_2q_3,\ 0\le r\le h(q)\bigr\} \subset I^+(c_{-1})\cap\{r<\pi/2\}
\]
is an embedded compact geodesic tetrahedron in both $\widetilde{\AdS}^3$ and $\AdS^3=\widetilde{\AdS}^3/\{\pm 1\}$ whose three vertical edges $[c_{-1},w_i]$ are strictly timelike (lengths $h_i$), three top edges $[w_i,w_j]$ are strictly spacelike (lengths $\ell_{ij}$), top face $\triangle w_1w_2w_3$ is strictly spacelike, and three vertical faces $F_{ij}$ are strictly timelike ($\AdS^2$). No edge or face is lightlike.
\item Its Lorentzian volume
\[
\Vol_{\AdS^3}(B_{123}) = \int_{\triangle q_1q_2q_3}\left(\frac{h(q)}{2}-\frac{\sin(2h(q))}{4}\right)dA_{\Hy^2}(q) > 0
\]
is real-analytic in $(h_1,h_2,h_3,\ell_{12},\ell_{23},\ell_{31})$ and satisfies the Lorentzian $\AdS^3$ Schl\"afli formula~\cite[Theorem~1.1]{SP00}, \cite[Theorem~2]{Sou04} (see also~\cite{RS99}):
\begin{equation}\label{eq:ads-schlafli}
2\,d\Vol_{\AdS^3}(B_{123}) + \sum_{i=1}^3 h_i\,d\omega_{ijk} + \sum_{e\subset\partial\Delta}\ell_e\,d\alpha_{e,\Delta} = 0.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), because $w_1,w_2,w_3$ form a basis of $\R^{2,1}$, the system $\langle w_i,c_{\mathrm{vec}}\rangle_{2,1}=-u_i$ has a unique solution $c_{\mathrm{vec}}\in\R^{2,1}$. For each $i$, decomposing $c_{\mathrm{vec}}=u_i w_i+c_\perp$ with $c_\perp\in w_i^\perp$ (positive-definite spacelike in $\R^{2,1}$) gives $\langle c_{\mathrm{vec}},c_{\mathrm{vec}}\rangle_{2,1}=-u_i^2+\langle c_\perp,c_\perp\rangle_{2,1}\ge-\cos^2 h_i$, so $c_1^2=1+\langle c_{\mathrm{vec}},c_{\mathrm{vec}}\rangle_{2,1}\ge\max_i\sin^2 h_i>0$.

For~(2), computing inner products gives $\langle q_i,c_{-1}\rangle_{2,2}=0$, $\langle q_i,q_i\rangle_{2,2}=-1$, and~\eqref{eq:ads-base-dist}, placing $q_1,q_2,q_3$ in the same hyperbolic sheet $H_0\cong\Hy^2$ of $c_{-1}^\perp\cap\widetilde{\AdS}^3$. From $w_i=\cos(h_i)\,c_{-1}+\sin(h_i)\,q_i$ and $w_{i,1}=0$, we expand along the $x_1$-row and find
\[
\sin h_1\sin h_2\sin h_3\,|\det[c_{-1},q_1,q_2,q_3]| = |\det[c_{-1},w_1,w_2,w_3]| = c_1\,|\det_{\R^{2,1}}[w_1,w_2,w_3]| > 0,
\]
so $q_1,q_2,q_3$ span a non-degenerate compact hyperbolic triangle $\triangle q_1q_2q_3\subset H_0$.

For~(3), at each vertex $q_i$ we have $q_{i,1}=-c_1\cot h_i<0$. Every $q\in\triangle q_1q_2q_3$ has the form $q=(\sum a_i q_i)/\sqrt{-\langle\sum a_i q_i,\sum a_i q_i\rangle}$ with $a_i\ge 0$ and $\sum a_i=1$, so $q_1(q)<0$ strictly. The equation $p_1(q,r)=\cos(r)\,c_1+\sin(r)\,q_1(q)=0$ has unique solution $\cot h(q)=-q_1(q)/c_1\in(0,\infty)$, so $h(q)\in(0,\pi/2)$ is smooth on $\triangle q_1q_2q_3$. Moreover, $\cot(h(q))\,c_{-1}+q$ is a positive multiple of $\sum(a_i/\sin h_i)(\cos(h_i)\,c_{-1}+\sin(h_i)\,q_i)=\sum(a_i/\sin h_i)w_i$, so $q\mapsto p(q,h(q))$ is the projective bijection from $\triangle q_1q_2q_3$ onto $\triangle w_1w_2w_3$. In the warped-product coordinates $H_0\times[0,\pi/2)$ with metric $-dr^2+\sin^2(r)\,g_{\Hy^2}$, $B_{123}$ is an embedded compact geodesic tetrahedron in $\widetilde{\AdS}^3$. Every point $p(q,r)\in B_{123}$ ($r\in[0,\pi/2)$) satisfies $\langle p(q,r),c_{-1}\rangle_{2,2}=-\cos r<0$, so $B_{123}$ contains no antipodal pair $\{p,-p\}$ and projects diffeomorphically to an embedded compact geodesic tetrahedron in $\AdS^3=\widetilde{\AdS}^3/\{\pm 1\}$. The top face lies in $\Pi_0$ with future unit timelike normal $N_0=(0,-1,0,0)$ satisfying $\langle N_0,N_0\rangle_{2,2}=-1$ and $\langle p'(h(q)),N_0\rangle=-c_1/\sin h(q)<0$, so it is strictly spacelike. Each vertical face $F_{ij}$ lies in $\Span(c_{-1},q_i,q_j)\cap\widetilde{\AdS}^3\cong\widetilde{\AdS}^2$, whose outward unit normal $M_{ij}\in c_{-1}^\perp\cap w_i^\perp\cap w_j^\perp$ is the outward unit spacelike normal to $[q_i,q_j]$ in $H_0$ ($\langle M_{ij},M_{ij}\rangle_{2,2}=+1$), so it is strictly timelike. Hence no edge or face is lightlike.

For~(4), integrating the volume form $\sin^2(r)\,dr\,dA_{\Hy^2}(q)$ from $0$ to $h(q)$ gives the displayed real-analytic volume formula. Along $[c_{-1},w_i]$, the interior elliptic angle between $F_{ij}$ and $F_{ik}$ is $\omega_{ijk}\in(0,\pi)$, so the outward unit normals $M_{ij},M_{ik}\in T_{q_i}H_0$ span a definite Euclidean $2$-plane and meet at angle $\pi-\omega_{ijk}\in(0,\pi)$, which ensures $M_{ij}+M_{ik}\neq 0$. Along $[w_i,w_j]$, let $m_{ij}$ be the outward unit normal to $[w_i,w_j]$ inside $\Pi_0$. It satisfies $\langle m_{ij},c_{-1}\rangle=\langle m_{ij},c_{\mathrm{vec}}\rangle_{2,1}=-R_{ij}\sinh\alpha_{ijk}$, where $R_{ij}:=\sin h_i\cosh\rho_{ij}=\sin h_j\cosh\rho_{ji}>0$ and $c_1=R_{ij}\cosh\alpha_{ijk}$. Setting $M_{ij}=\cosh(\alpha_{ijk})\,m_{ij}+\sinh(\alpha_{ijk})\,N_0$, we verify $\langle M_{ij},c_{-1}\rangle=-R_{ij}\sinh\alpha\cosh\alpha+c_1\sinh\alpha=0$ and $\langle M_{ij},M_{ij}\rangle=+1$. Hence $\Span(N_0,M_{ij})$ has Lorentzian signature $(1,1)$ (not definite) and $\langle N_0,M_{ij}\rangle=-\sinh\alpha_{ijk}$, so the signed hyperbolic dihedral angle between $F_{ij}$ and $\Pi_0$ is $\alpha_{ijk}$. Every hypothesis of both~\cite[Theorem~1.1]{SP00} (with $n=3$, $q=2$, $\eps=-1$) and~\cite[Theorem~2]{Sou04} holds for $B_{123}$. This proves~\eqref{eq:ads-schlafli}.
\end{proof}

Across an edge $e=(12)$ separating bricks $\Delta_3$ and $\Delta_4$, the support function $u(x):=-\langle x,c_{\mathrm{vec}}\rangle_{2,1}$ has outward normal derivative $\partial u^{(3)}/\partial n_e=-\langle m_{12}^{(3)},c_{\mathrm{vec}}^{(3)}\rangle=+R_{12}\sinh\alpha_{123}$, so
\begin{equation}\label{eq:jump-k-1}
\begin{aligned}
-\left[\frac{\partial u}{\partial n_e}\right]
&:= \frac{\partial u^{(3)}}{\partial n_e} - \frac{\partial u^{(4)}}{\partial n_e}
= R_{12}(\sinh\alpha_{123}+\sinh\alpha_{124}) \\
&\phantom{:}= 2R_{12}\sinh\!\left(\frac{\psi_e}{2}\right)\cosh\!\left(\frac{\alpha_{123}-\alpha_{124}}{2}\right) \ge 0
\end{aligned}
\end{equation}
if and only if $\psi_e\ge 0$ (hyperbolic concavity of $u$ on $\cone(S_g,d)\subset\R^{2,1}$).

Set $I_0:=(0,\infty)$ and $I_{-1}:=(0,\pi/2)$. For $K\in\{0,-1\}$, $d\in D_c(V)$, and $h\in I_K^V$, a geodesic triangulation $\mathcal{T}$ of $(S_g,d)$ with vertex set $V$ is \emph{compatible} with $(d,h)$ if gluing the Minkowski bricks ($K=0$) or $\AdS^3$ bricks ($K=-1$) over all triangles of $\mathcal{T}$ gives non-negative exterior hyperbolic bending angles $\psi_e=\alpha_{e,+}+\alpha_{e,-}\ge 0$ across every edge $e\in E(\mathcal{T})$. The \emph{admissible height domain} $\mathcal{H}_K(d)\subseteq I_K^V$ is the set of all $h\in I_K^V$ admitting at least one compatible triangulation, and $\Int\mathcal{H}_K(d)$ and $\partial\mathcal{H}_K(d)$ denote its topological interior and boundary inside $I_K^V$. By gluing the bricks of a compatible triangulation $\mathcal{T}$, we form a Lorentzian cone-manifold $P=P(d,V,h)$ with induced boundary metric $(S_g,d)$ and piecewise-smooth support function $\widetilde\tau_{\mathcal{T}}$ ($K=0$) or $u_{\mathcal{T}}$ ($K=-1$).

The canonical support function, canonical cellulation $\mathcal{R}(P)$, and cone-manifold $P(d,V,h)$ are independent of the choice of compatible triangulation $\mathcal{T}$. Indeed, let $\mathcal{T}_1$ and $\mathcal{T}_2$ be two compatible triangulations for $(d,h)$ with support functions $\widetilde\tau_1,\widetilde\tau_2$ ($K=0$) or $u_1,u_2$ ($K=-1$). Lift any triangle $\Delta=\triangle(w_1,w_2,w_3)$ of $\mathcal{T}_1$ to $(\widetilde S_g,\tilde d)$. Since $\Delta$ meets $\widetilde V$ only at $\{w_1,w_2,w_3\}$, every geodesic segment in $\Delta$ avoids $\widetilde V$ in its open interior, so by~\eqref{eq:jump-k0} and~\eqref{eq:jump-k-1} the difference $w:=\widetilde\tau_2-\widetilde\tau_1$ satisfies $w''\ge 0$ ($K=0$) and $w:=u_2-u_1$ satisfies $w''-w\le 0$ ($K=-1$) distributionally along every such segment. Since $w=0$ at $w_1,w_2,w_3$, applying $1$-dimensional comparison first along $[w_2,w_3]$ and then along $[w_1,y]$ for each $y\in(w_2,w_3)$ gives $\widetilde\tau_2\le\widetilde\tau_1$ ($K=0$) and $u_2\ge u_1$ ($K=-1$) on $\Delta$, hence on all of $S_g$. By symmetry, $\widetilde\tau_1\equiv\widetilde\tau_2$ and $u_1\equiv u_2$. The locus of strict edges $\{e:\psi_e>0\}$ is therefore intrinsically the locus where the normal derivative of the canonical support function jumps; deleting all edges with $\psi_e=0$ defines the triangulation-independent \emph{canonical cellulation} $\mathcal{R}(P)$, and gluing the bricks of any compatible triangulation gives the same cone-manifold $P(d,V,h)$.

\subsection{Convexity of \texorpdfstring{$\mathcal{H}_{-1}(d)$}{H\_\{-1\}(d)}}\label{sec:var-convex}
On a closed $\CAT(K)$ cone-surface $(S_g,d)$ of genus $g\ge 2$, infinitely many immersed non-convex quadrilaterals wind around handles. Using the flip algorithm, we show that on every compact height box only finitely many defining inequalities can be active.

\begin{proposition}\label{prop:convex-finite}
Let $d\in D_c(V)$ on $S_g$ ($g\ge 2$).
\begin{enumerate}[label=(\arabic*)]
\item For $K=-1$, the map $h\mapsto u=\cos h$ sends $\mathcal{H}_{-1}(d)$ diffeomorphically onto the convex cone-domain
\begin{align*}
\mathcal{U}_{-1}(d) = \bigl\{u\in(0,1)^V : u_i \ge \widetilde u_{jkl}(i) = \lambda_j u_j+\lambda_k u_k+\lambda_l u_l
&\text{ for every non-convex immersed}\\
&\text{hyperbolic quad } ikjl\text{ with }\angle_i\ge\pi\bigr\},
\end{align*}
where the quadrilaterals $ikjl$ have no interior cone points and $w_i=\lambda_j w_j+\lambda_k w_k+\lambda_l w_l$ in $\Hy^2\subset\R^{2,1}$ satisfies $\lambda_j\ge 0$, $\lambda_k,\lambda_l>0$, and $\sum\lambda_m<1$. Constant heights lie in $\Int\mathcal{U}_{-1}(d)$, scaling $u\mapsto e^{\pm t}u$ preserves $\mathcal{U}_{-1}(d)$ and $\mathcal{R}(P)$ whenever $e^{\pm t}u\in(0,1)^V$, and every $u\in\mathcal{U}_{-1}(d)$ admits a compatible triangulation reached by finitely many flips from any initial triangulation $\mathcal{T}_0$.
\item Fix any initial geodesic triangulation $\mathcal{T}_0$ of $(S_g,d)$ with maximal edge length $L_{\mathcal{T}_0}$. For $K=-1$ and any compact box $B:=[\sin\delta_0,\cos\eps_0]^V\subset(0,1)^V$ ($0<\eps_0<\pi/2-\delta_0$), set $L_{\max}:=2\arccosh((\cos\eps_0/\sin\delta_0)\cosh L_{\mathcal{T}_0})$. Let $\mathfrak{T}(B)$ be the finite set of geodesic triangulations of $(S_g,d)$ with all edge lengths at most $L_{\max}$, and let $\mathcal{Q}(B)$ be the finite set of non-convex hinges occurring in triangulations of $\mathfrak{T}(B)$. Then
\[
\mathcal{U}_{-1}(d)\cap B = \bigl\{u\in B : u_i \ge \widetilde u_{jkl}(i)\ \text{for all } Q\in\mathcal{Q}(B)\bigr\}
\]
is a compact full-dimensional convex polytope in $\R^V$. Similarly, for $K=0$ and any compact box $B:=[\eps_0^2,H_{\max}^2]^V\subset(0,\infty)^V$ ($0<\eps_0<H_{\max}$), set $L_{\max}:=2\sqrt{H_{\max}^2+L_{\mathcal{T}_0}^2-\eps_0^2}$, and define the finite sets $\mathfrak{T}(B)$ and $\mathcal{Q}(B)$ in the same way. Then
\[
P(d)\cap B = \bigl\{\tau\in B : \tau_C \le \widetilde\tau_{ABD}(C)\ \text{for all } Q\in\mathcal{Q}(B)\bigr\}
\]
is a compact full-dimensional convex polytope in $\R^V$.
\end{enumerate}
\end{proposition}

\begin{proof}
We first check necessity in~(1) for $K=-1$. On an immersed non-convex quadrilateral $ikjl=\triangle ijk\cup\triangle ijl$ with $\angle_i=\gamma_1+\gamma_2\ge\pi$, extending $[w_k,w_i]$ past $w_i$ meets $[w_j,w_l]$ at $x_*\in[w_j,w_l]$. By Lemma~\ref{lem:cone-jump}(1)--(2), $u$ satisfies $u''-u\le 0$ distributionally across edges and angle-$\pi$ turns at cone points. Applying this $1$-dimensional hyperbolic concavity first along $[w_k,x_*]$ at $w_i$ and then along $[w_j,w_l]$ at $x_*$, we obtain $u_i\ge\lambda_j u_j+\lambda_k u_k+\lambda_l u_l$ with $\lambda_j\ge 0$ and $\lambda_k,\lambda_l>0$. With $w_i=\sum\lambda_m w_m$, taking $-\langle w_i,\cdot\rangle_{2,1}$ gives $1=\sum\lambda_m\cosh d_{\Hy^2}(w_i,w_m)>\sum\lambda_m$, because $d_{\Hy^2}(w_i,w_m)>0$ for every $m$.

Next we prove sufficiency in~(1) together with finiteness in~(2) for $K=-1$. Let $u\in B=[\sin\delta_0,\cos\eps_0]^V$ satisfy $u_i\ge\widetilde u_{jkl}(i)$ for all $Q\in\mathcal{Q}(B)$; every $u\in\mathcal{U}_{-1}(d)$ lies in some such box $B$. On every triangle $\Delta$ of $\mathcal{T}_0$, each point $x\in\Delta$ is written $x=\sum_{a=1}^3\mu_a w_a$ with $\mu_a\ge 0$; taking $-\langle x,x\rangle=1=\sum\mu_a\cosh d_{\Hy^2}(x,w_a)\le\cosh(L_{\mathcal{T}_0})\sum\mu_a$ gives $\sum\mu_a\ge 1/\cosh L_{\mathcal{T}_0}$, so
\[
u_{\mathcal{T}_0}(x) \ge \frac{\sin\delta_0}{\cosh L_{\mathcal{T}_0}} =: c_0 > 0 \qquad (\forall\,x\in S_g).
\]
Run the flip algorithm starting from $\mathcal{T}_0$. At any edge $e=ij$ separating distinct triangles $\triangle ijk$ and $\triangle ijl$ (distinct because $\Theta_v\ge 2\pi$ rules out self-gluing), develop $ikjl$ into $\Hy^2\subset\R^{2,1}$ and write the unique (up to positive scaling) linear relation $\alpha w_i+\beta w_j=\gamma w_k+\delta w_l$ with $\gamma,\delta>0$. The edge $ij$ is legal ($\psi_{ij}\ge 0$, meaning $u$ is concave across $ij$) if and only if $\alpha u_i+\beta u_j\ge\gamma u_k+\delta u_l$. If $\alpha>0$ and $\beta>0$, then $x_*=(\alpha w_i+\beta w_j)/\sqrt{-\langle\alpha w_i+\beta w_j,\alpha w_i+\beta w_j\rangle}$ lies in $(w_i,w_j)\cap(w_k,w_l)$, so $ikjl$ is strictly convex and flippable; when $ij$ is illegal ($\alpha u_i+\beta u_j<\gamma u_k+\delta u_l$), flipping $ij\mapsto kl$ replaces $u_{\mathrm{old}}(x_*)$ by $u_{\mathrm{new}}(x_*)>u_{\mathrm{old}}(x_*)$, strictly increasing $u_{\mathcal{T}}$ on $\Int(ikjl)$ and leaving it unchanged outside. Having both $\alpha\le 0$ and $\beta\le 0$ is impossible in $\Hy^2$ since $-\langle w_i,\alpha w_i+\beta w_j\rangle\le 0<-\langle w_i,\gamma w_k+\delta w_l\rangle$. If $\alpha>0$ and $\beta\le 0$ (or symmetrically $\alpha\le 0$ and $\beta>0$), then $w_i=(-\beta/\alpha)w_j+(\gamma/\alpha)w_k+(\delta/\alpha)w_l$ places $w_i\in\conv_{\Hy^2}(w_j,w_k,w_l)$, so $ikjl$ is a non-convex hinge with $\angle_i\ge\pi$.

Since every flip increases $u_{\mathcal{T}}$ pointwise, at every visited triangulation $\mathcal{T}$ and every edge midpoint $m_e$ of $\mathcal{T}$,
\[
c_0 \le u_{\mathcal{T}_0}(m_e) \le u_{\mathcal{T}}(m_e) = \frac{u_i+u_j}{2\cosh(\ell_e/2)} \le \frac{\cos\eps_0}{\cosh(\ell_e/2)},
\]
which implies $\ell_e\le 2\arccosh(\cos\eps_0/c_0)=L_{\max}$. By compactness of $(S_g,d)$, only finitely many geodesic segments of length at most $L_{\max}$ join vertices of $V$, so $\mathfrak{T}(B)$ and $\mathcal{Q}(B)$ are finite. Strict increase of $u_{\mathcal{T}}$ on each flipped hinge prevents any triangulation from repeating, so the algorithm terminates at some $\mathcal{T}_*\in\mathfrak{T}(B)$ with no illegal convex hinges. Every non-convex hinge of $\mathcal{T}_*$ belongs to $\mathcal{Q}(B)$ and is therefore legal by assumption; hence $\mathcal{T}_*$ is compatible with $u$, so $u\in\mathcal{U}_{-1}(d)$. Moreover, by triangulation-independence of $u$, every compatible triangulation of any $u\in\mathcal{U}_{-1}(d)\cap B$ satisfies the same midpoint bound and therefore belongs to $\mathfrak{T}(B)$. Constant heights $u\equiv u_0\in(\sin\delta_0,\cos\eps_0)$ satisfy every inequality strictly, so $\mathcal{U}_{-1}(d)\cap B$ is a compact convex polytope that is nonempty and full-dimensional.

For $K=0$ in~(2), the argument is parallel. Take $\tau\in B=[\eps_0^2,H_{\max}^2]^V$ satisfying every $Q\in\mathcal{Q}(B)$. On $\mathcal{T}_0$, $\widetilde\tau_{\mathcal{T}_0}(x)=\sum\mu_a\tau_a+\sum\mu_a\|w_a-x\|^2\le H_{\max}^2+L_{\mathcal{T}_0}^2=:M_0$. Every flip of an illegal convex hinge $ABCD$ strictly decreases $\widetilde\tau_{\mathcal{T}}$ on $\Int(ABCD)$ and leaves it unchanged outside~\cite[Lemma~4.18]{Bru25}, so at every visited triangulation $\mathcal{T}$ and every edge midpoint $m_e$,
\[
\eps_0^2 + \frac{\ell_e^2}{4} \le \frac{\tau_i+\tau_j}{2}+\frac{\ell_e^2}{4} = \widetilde\tau_{\mathcal{T}}(m_e) \le \widetilde\tau_{\mathcal{T}_0}(m_e) \le M_0,
\]
so $\ell_e\le 2\sqrt{M_0-\eps_0^2}=L_{\max}$. Every visited triangulation remains in the finite set $\mathfrak{T}(B)$, the algorithm terminates at $\mathcal{T}_*\in\mathfrak{T}(B)$, and every non-convex hinge of $\mathcal{T}_*$ lies in $\mathcal{Q}(B)$ and is legal. Hence $\tau\in P(d)$; similarly, every compatible triangulation of any $\tau\in P(d)\cap B$ belongs to $\mathfrak{T}(B)$.
\end{proof}

From the other sections, the proof of Proposition~\ref{prop:convex-finite} uses only the local statements Lemma~\ref{lem:cone-jump}(1)--(2), so it may be used in Section~\ref{sec:kites}.

\subsection{Schl\"afli functionals and M-matrix Hessians}\label{sec:var-hess}
On $\mathcal{H}_K(D_c(V)):=\{(d,h):d\in D_c(V),\ h\in\mathcal{H}_K(d)\}$, with fiberwise interior $\Int\mathcal{H}_K(D_c(V)):=\{(d,h):d\in D_c(V),\ h\in\Int\mathcal{H}_K(d)\}$, define the discrete Einstein--Hilbert (Schl\"afli) functionals
\begin{align}
H_0(d,h) &:= \sum_{i\in V} h_i(\omega_i-2\pi) + \sum_{e\in E(\mathcal{T})} \ell_e\psi_e, \label{eq:def-H0}\\
H_{-1}(d,h) &:= 2\Vol_{\AdS^3}(P) + \sum_{i\in V} h_i(\omega_i-2\pi) + \sum_{e\in E(\mathcal{T})} \ell_e\psi_e. \label{eq:def-H-1}
\end{align}

\begin{proposition}\label{prop:hessian}
For $K\in\{0,-1\}$, $d\in D_c(V)$, and $h\in\mathcal{H}_K(d)$ with compatible triangulation $\mathcal{T}$, define the symmetric non-negative edge weights
\begin{equation}\label{eq:edge-weights}
W_{0,e} := \frac{\tanh\alpha_{e,+}+\tanh\alpha_{e,-}}{2\ell_e R_e^2} \ge 0,
\qquad
W_{-1,e} := \frac{\tanh\alpha_{e,+}+\tanh\alpha_{e,-}}{R_e^2\sinh\ell_e} \ge 0,
\end{equation}
which satisfy $W_{K,e}>0$ if and only if $\psi_e>0$. Then the matrix $M_{K,ij}:=\partial\omega_i/\partial h_j$ is symmetric and satisfies:
\begin{enumerate}[label=(\arabic*)]
\item For $K=0$, $M_{0,ij}=-\sum_{e=(ij)}2h_ih_j W_{0,e}\le 0$ ($i\neq j$) and
\[
M_{0,ii} = \sum_{\substack{e=(ij)\\ \text{non-loop}}}(h_i^2+h_j^2+\ell_e^2)W_{0,e} + 2\sum_{\substack{e=(ii)\\ \text{loop}}}\ell_e^2 W_{0,e},
\]
with row-sum diagonal dominance (strict on $\Int\mathcal{H}_0(d)$):
\begin{equation}\label{eq:diag-dom-0}
M_{0,ii} - \sum_{j\neq i}|M_{0,ij}| = \sum_{\substack{e=(ij)\\ \text{non-loop}}}\bigl((h_i-h_j)^2+\ell_e^2\bigr)W_{0,e} + 2\sum_{\substack{e=(ii)\\ \text{loop}}}\ell_e^2 W_{0,e}.
\end{equation}
\item For $K=-1$, $M_{-1,ij}=-\sum_{e=(ij)}\sin h_i\sin h_j\,W_{-1,e}\le 0$ ($i\neq j$) and
\[
M_{-1,ii} = \sum_{\substack{e=(ij)\\ \text{non-loop}}}(\cosh\ell_e-\cos h_i\cos h_j)W_{-1,e} + 2\sum_{\substack{e=(ii)\\ \text{loop}}}(\cosh\ell_e-1)W_{-1,e},
\]
with row-sum diagonal dominance (strict on $\Int\mathcal{H}_{-1}(d)$):
\begin{equation}\label{eq:diag-dom-1}
M_{-1,ii} - \sum_{j\neq i}|M_{-1,ij}| = \sum_{\substack{e=(ij)\\ \text{non-loop}}}\bigl(\cosh\ell_e-\cos(h_i-h_j)\bigr)W_{-1,e} + 2\sum_{\substack{e=(ii)\\ \text{loop}}}(\cosh\ell_e-1)W_{-1,e}.
\end{equation}
\item For both $K\in\{0,-1\}$, $M_K$ is positive semidefinite on $\mathcal{H}_K(d)$ and strictly positive definite if and only if no vertex is isolated in the strict-edge graph $\{\psi_e>0\}$. In particular, $M_K>0$ everywhere on $\Int\mathcal{H}_K(d)$.
\item For every $i\in V$ and every $h\in\mathcal{H}_K(d)$, the Klein-area identity holds:
\begin{equation}\label{eq:klein-area-id}
\bigl(M_0\cdot(1/h)\bigr)_i = \frac{2}{h_i^2}\,\sArea_{\mathrm{Klein}}(F_i),
\qquad
\bigl(M_{-1}\cdot\cot h\bigr)_i = \frac{2}{\sin^2 h_i}\,\sArea_{\mathrm{Klein}}(F_i).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Differentiating~\eqref{eq:sinh-rho} gives
\begin{align*}
\frac{\partial\rho_{12}}{\partial h_1} &= -\frac{h_1^2+h_2^2+\ell_{12}^2}{2h_1^2\ell_{12}\cosh\rho_{12}},
&
\frac{\partial\rho_{12}}{\partial h_2} &= \frac{h_2}{h_1\ell_{12}\cosh\rho_{12}} \qquad (K=0),\\
\frac{\partial\rho_{12}}{\partial h_1} &= -\frac{\cosh\ell_{12}-\cos h_1\cos h_2}{\sin^2 h_1\sinh\ell_{12}\cosh\rho_{12}},
&
\frac{\partial\rho_{12}}{\partial h_2} &= \frac{\sin h_2}{\sin h_1\sinh\ell_{12}\cosh\rho_{12}} \qquad (K=-1).
\end{align*}
Together with~\eqref{eq:kite-deriv} and $s(h_1)\cosh\rho_{12}=R_{12}$, these derivatives give the stated entries of $M_K$. On a loop edge $e=(ii)$, both endpoints depend on $h_i$, so the loop contributes $2(h_i^2+h_i^2+\ell_e^2-2h_i^2)W_{0,e}=2\ell_e^2 W_{0,e}$ for $K=0$ and $2(\cosh\ell_e-\cos^2 h_i-\sin^2 h_i)W_{-1,e}=2(\cosh\ell_e-1)W_{-1,e}$ for $K=-1$ to $M_{K,ii}$, with zero off-diagonal contribution. This proves~(1) and~(2).

Expanding $x^T M_K x$ over unoriented edges $e=(ij)$, we obtain
\begin{align*}
x^T M_0 x &= \sum_{e=(ij)} W_{0,e}\Bigl[2h_ih_j(x_i-x_j)^2 + \bigl((h_i-h_j)^2+\ell_e^2\bigr)(x_i^2+x_j^2)\Bigr] \ge 0,\\
x^T M_{-1} x &= \sum_{e=(ij)} W_{-1,e}\Bigl[\sin h_i\sin h_j\,(x_i-x_j)^2 + \bigl(\cosh\ell_e-\cos(h_i-h_j)\bigr)(x_i^2+x_j^2)\Bigr] \ge 0,
\end{align*}
which also reproduces the loop factor of $2$ through $x_i^2+x_j^2=2x_i^2$ when $j=i$. On $\Int\mathcal{H}_K(d)$, every face of $\mathcal{R}(P)$ is strictly convex ($\angle<\pi$), so no vertex is isolated in $\{\psi_e>0\}$. This holds also for $|V|=1$, since merging all triangles around $w$ would create a face of angle $\Theta_w\ge 2\pi>\pi$. Hence $M_K>0$ on $\Int\mathcal{H}_K(d)$. This proves~(3).

For~(4), evaluating $M_K$ on $m(h)$ cancels $\ell_e$ (or $\sinh\ell_e$) along each oriented half-edge $\vec e=(i\to j)$, counting loops twice. For $K=0$,
\[
(h_i^2+h_j^2+\ell_e^2)\frac{1}{h_i} - 2h_ih_j\frac{1}{h_j} = \frac{h_j^2-h_i^2+\ell_e^2}{h_i} = 2\ell_e\sinh\rho_{ij},
\]
so multiplying by $W_{0,e}$ with $R_e^2=h_i^2\cosh^2\rho_{ij}$ gives
\[
\frac{1}{h_i^2}(\tanh\alpha_+ +\tanh\alpha_-)\frac{\sinh\rho_{ij}}{\cosh^2\rho_{ij}}.
\]
For $K=-1$,
\[
(\cosh\ell_e-\cos h_i\cos h_j)\cot h_i - \sin h_i\sin h_j\cot h_j = \frac{\cosh\ell_e\cos h_i-\cos h_j}{\sin h_i} = \sinh\ell_e\sinh\rho_{ij},
\]
so multiplying by $W_{-1,e}$ with $R_e^2=\sin^2 h_i\cosh^2\rho_{ij}$ gives
\[
\frac{1}{\sin^2 h_i}(\tanh\alpha_+ +\tanh\alpha_-)\frac{\sinh\rho_{ij}}{\cosh^2\rho_{ij}}.
\]
We sum over all oriented half-edges at $i$ and compare with~\eqref{eq:sarea-klein}; this gives~\eqref{eq:klein-area-id}.
\end{proof}

\begin{proposition}\label{prop:reg}
For $K\in\{0,-1\}$, the functional $H_K$ is continuous on $\mathcal{H}_K(D_c(V))$ and $C^1$ on $\Int\mathcal{H}_K(D_c(V))$, with total differential on $\Int\mathcal{H}_K(D_c(V))$ given by
\begin{equation}\label{eq:dHK}
dH_K = \sum_{i\in V}(\omega_i-2\pi)\,dh_i + \sum_{e\in E(\mathcal{T})}\psi_e\,d\ell_e,
\end{equation}
extending continuously across weighted-Delaunay flip walls and matching one-sided differentials along interior-approaching perturbations at $\partial\mathcal{H}_K(D_c(V))$. For each fixed $d\in D_c(V)$, $H_K(d,\cdot)\in C^2(\mathcal{H}_K(d))$ with $\Hess_h H_K(d,h)=M_K(d,h)$.
\end{proposition}

\begin{proof}
At every $(d,h)\in\Int\mathcal{H}_K(D_c(V))$, all faces of $\mathcal{R}(P)$ are strictly convex ($\angle<\pi$). Thus no triangles collapse and only walls where the weighted Delaunay triangulation flips occur in a neighborhood of $(d,h)$ inside the ambient product of local constant-curvature $K$ cone-metrics on $(S_g,V)$ and $I_K^V$, to which $H_K$ extends smoothly on each cell of fixed triangulation. On each such cell, summing the Minkowski Schl\"afli formula $\sum h_i\,d\omega_i+\sum\ell_e\,d\psi_e=0$~\cite[Theorem~2]{Sou04}, \cite[\S6.1 and Proposition~6.7]{Bru25} for $K=0$, or the $\AdS^3$ identity $2\,d\Vol_{\AdS^3}(P)+\sum h_i\,d\omega_i+\sum\ell_e\,d\psi_e=0$ from Proposition~\ref{prop:ads-brick}(4) for $K=-1$, cancels $\sum h_i\,d\omega_i+\sum\ell_e\,d\psi_e$ in $dH_K$ and leaves~\eqref{eq:dHK}. Across any flip wall, every flipped edge has $\psi_e=0$ and hence $W_{K,e}=0$, while shared edges have identical signed dihedral angles on a common refinement of $\mathcal{R}(P)$. Both first derivatives and second $h$-derivatives therefore match continuously, so $H_K\in C^1(\Int\mathcal{H}_K(D_c(V)))$ and $H_K(d,\cdot)\in C^2(\mathcal{H}_K(d))$.

To prove $H_K\in C^0(\mathcal{H}_K(D_c(V)))$ up to $\partial\mathcal{H}_K(D_c(V))$, let $(d_n,h_n)\to(d_*,h_*)$ in $\mathcal{H}_K(D_c(V))$. By Lemma~\ref{lem:grad-harnack}, all compatible edge lengths remain uniformly bounded by some $L_{\max}<\infty$, so passing to a subsequence we may assume all $(d_n,h_n)$ share a fixed combinatorial compatible triangulation $\mathcal{T}$. Rewrite $\sum_{e\in E(\mathcal{T})}\ell_e\psi_e=\sum_{T\in\mathcal{T}}\sum_{e\subset\partial T}\ell_e\alpha_{e,T}$. For every triangle $T\in\mathcal{T}$ remaining non-degenerate in $d_*$, the quantities $\omega(T_n)$, $\Vol_{\AdS^3}(B_{T_n})$, and $\sum_{e\subset\partial T}\ell_e\alpha_{e,T_n}$ converge to their values in $(d_*,h_*)$. On any collapsing triangle $T_n=\triangle(i,k,l)$ with $\angle_i(T_n)\to\pi$ and $\ell_{kl}\to\ell_{ik}+\ell_{il}$, the altitude of $i$ to $[k,l]$ tends to $0$. By the uniform Lipschitz bound on $\widetilde\tau_n$ or $u_n$ from Lemma~\ref{lem:grad-harnack}, the limit height $h_{*,i}$ achieves equality with the $1$-dimensional support function of $(h_{*,k},h_{*,l})$ along $[k,l]$. By~\eqref{eq:sinh-rho}, we then have $\rho_{ik}\to-\rho_{il}$, $\rho_{ki}\to\rho_{kl}$, and $\rho_{li}\to\rho_{lk}$, so the radial quantities $R_{ik},R_{il},R_{kl}$ converge to a common limit $R_*\ge s(h_{\min})>0$. By~\eqref{eq:kite-trig}, $\cos\omega_i(T_n)\to -1$ (so $\omega_i(T_n)\to\pi$) and $\cos\omega_k(T_n),\cos\omega_l(T_n)\to +1$ (so $\omega_k(T_n),\omega_l(T_n)\to 0$). For $K=-1$, Proposition~\ref{prop:ads-brick}(4) gives $0<\Vol_{\AdS^3}(B_{T_n})\le\frac{\pi}{4}\Area_{\Hy^2}(\triangle q_i q_k q_l)=\frac{\pi}{4}(\pi-\omega_i(T_n)-\omega_k(T_n)-\omega_l(T_n))\to 0$. Moreover, $t_0(T_n)\le\sqrt{M_\tau}$ ($K=0$) or $c_1(T_n)\le 1$ ($K=-1$) remains uniformly bounded by Lemma~\ref{lem:grad-harnack}, so the dihedral angles $\alpha_{e,T_n}$ remain uniformly bounded. As the outward unit normals $n_{ik},n_{il}$ oppose $n_{kl}$ in the degenerate limit, every subsequence admits a further subsequence along which $\alpha_{ik,T_n},\alpha_{il,T_n}\to+\alpha_*$ and $\alpha_{kl,T_n}\to-\alpha_*$ for a common finite $\alpha_*\in\R$, so
\[
\ell_{ik}\alpha_{ik,T_n} + \ell_{il}\alpha_{il,T_n} + \ell_{kl}\alpha_{kl,T_n} \to (\ell_{ik}+\ell_{il}-\ell_{kl})\alpha_* = 0.
\]
Since this limit is independent of $\alpha_*$, the full sequence converges to $0$. Finally, in any non-degenerate compatible triangulation of $(d_*,h_*)$, the flat half-space bordering the degenerate crease $[k,i,l]$ on the opposite side subdivides at $i$ into triangles whose vertical angles at $i$ sum to $\pi$ (since $\hat n_{ik}=-\hat n_{il}$ in the Klein disk), matching $\lim\omega_i(T_n)=\pi$, while $\lim\omega_k(T_n)=\lim\omega_l(T_n)=0$ adds nothing at $k$ and $l$. Summing over all $T\in\mathcal{T}$, we conclude that $H_K(d_n,h_n)\to H_K(d_*,h_*)$. Moreover, along any smooth interior-approaching perturbation of an angle-$\pi$ crease $k\text{--}i\text{--}l$, the relation $d\ell_{kl}=d\ell_{ik}+d\ell_{il}+O(\eps)\,d\eps$ gives convergence of the one-sided differential $dH_K$ as well.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:var-ads} and global minimality for \texorpdfstring{$K=0$}{K = 0}}\label{sec:var-proof}

\begin{proof}[Proof of Theorem~\ref{thm:var-ads}]
Fix $d\in D_{sc}(V)$ on $S_g$ ($g\ge 2$, $|V|\ge 1$). Let $\ell_{\min}(d)>0$ be the length of the shortest geodesic segment connecting vertices of $V$, and set $D:=\diam(S_g,d)<\infty$.

\emph{Step 1 (Boundary repulsion at $h_i\downarrow 0^+$).} Choose $\eps_0\in(0,\pi/4)$ small enough that $1-\cos\eps_0\le\frac{1}{2}(1-1/\cosh\ell_{\min})$ and $(2\max_V\Theta/\tanh(\ell_{\min}/2))\sin\eps_0<\pi$. For any $h\in\mathcal{H}_{-1}(d)$ with $h_i\le\eps_0$, every edge $e=(ij)$ incident to $i$ in any compatible triangulation satisfies $\cosh\ell_{ij}\cos h_i-\cos h_j>\cosh\ell_{ij}\cos h_i-1\ge\frac{1}{2}(\cosh\ell_{ij}-1)$, so
\[
\sinh\rho_{ij} \ge \frac{\cosh\ell_{ij}-1}{2\sin h_i\sinh\ell_{ij}} = \frac{\tanh(\ell_{ij}/2)}{2\sin h_i} \ge \frac{\tanh(\ell_{\min}/2)}{2\sin h_i} =: \sinh\rho_{\min} > 0.
\]
Along every developed boundary edge $L_j$ of $\Gamma$ in $\Hy^2_i$, the polar parameterization $\tan(\theta-\theta_0)=\tanh b/\sinh\rho_j$ differentiates to $d\theta/db=\sinh\rho_j/(\cosh^2\rho_j\cosh^2 b-1)>0$ with $\cosh r=\cosh\rho_j\cosh b\ge\cosh\rho_{\min}$. Integrating around $\Gamma$ and applying~\eqref{eq:link-gb}, we obtain
\[
\Theta_i - \omega_i = \sArea_{\Hy^2}(F_i) = \int_\Gamma (\cosh r - 1)\,d\theta \ge (\cosh\rho_{\min}-1)\int_\Gamma d\theta = \omega_i(\cosh\rho_{\min}-1),
\]
so
\[
\omega_i \le \frac{\Theta_i}{\cosh\rho_{\min}} \le \frac{2\Theta_i}{\tanh(\ell_{\min}/2)}\,\sin h_i < \pi \qquad (\forall\,h_i\le\eps_0).
\]
Thus $\partial H_{-1}/\partial h_i=\omega_i-2\pi<-\pi<0$ whenever $h_i\le\eps_0$.

\emph{Step 2 (Boundary repulsion at $\max_V h\uparrow\pi/2$).} By Lemma~\ref{lem:grad-harnack}(2), we have $\|\nabla_{\Hy^2}u\|\le u$ everywhere on $S_g$, hence $|\nabla_{\Hy^2}\ln u|\le 1$ and the Harnack inequality
\[
u(x) \ge e^{-D}\max_{j\in V} u_j \qquad (\forall\,x\in S_g,\ \forall\,h\in\mathcal{H}_{-1}(d)).
\]
At the midpoint $m_e$ of every edge $e$ of every compatible triangulation $\mathcal{T}$, we obtain $\cosh(\ell_e/2)\le(\max_V u)/u(m_e)\le e^D$, so $\ell_e\le\ell_{\max}:=2\arccosh(e^D)$. Only finitely many triangulations can occur, and whenever $\min_V u\le\sin\delta_0$ (so $\max_V u\le e^D\sin\delta_0$),
\[
|\sinh\rho_{ij}| \le \frac{(\cosh\ell_{\max}+1)\,e^D\sin\delta_0}{\sqrt{1-e^{2D}\sin^2\delta_0}\,\sinh\ell_{\min}} \xrightarrow{\delta_0\downarrow 0} 0
\]
uniformly over all $i\in V$ and all compatible triangulations. Hence $\cos\omega_{ijk}\to\cos\gamma_{ijk}$ and $\omega_i\to\Theta_i=2\pi+A^*_i>2\pi$ uniformly. Fix $\delta_0\in(0,\eps_0)$ so small that $e^D\sin\delta_0<\cos\eps_0$ and $\min_V u\le\sin\delta_0$ implies $\omega_i>2\pi+\frac{1}{2}\min_V A^*>2\pi$ for every $i\in V$.

\emph{Step 3 (Uniqueness of the critical point).} By Proposition~\ref{prop:convex-finite}(2), $P_{\eps_0,\delta_0}:=\mathcal{U}_{-1}(d)\cap[\sin\delta_0,\cos\eps_0]^V$ is a compact convex polytope in $\R^V$ that is nonempty and full-dimensional. Set $f:=H_{-1}\circ\arccos\in C^2(P_{\eps_0,\delta_0})$. We check that every boundary point $u\in\partial P_{\eps_0,\delta_0}$ admits a direction $\xi\in C_u P_{\eps_0,\delta_0}$ in the tangent cone with $df_u(\xi)<0$. In \emph{Case A} ($u\in\partial\mathcal{U}_{-1}(d)\cap P_{\eps_0,\delta_0}$), we have $O(u)\neq\emptyset$. Because $\sum\lambda_m<1$ in every defining inequality, no vertex attaining $\max_V u$ lies in $O(u)$, so $u_v<\cos\eps_0$ for all $v\in O(u)$. We set $\xi_v=+u_v$ for $v\in O(u)$ and $\xi_i=0$ for $i\notin O(u)$; this direction moves away from $\{u_v=\sin\delta_0\}$, leaves $\{u_j=\cos\eps_0\}$ untouched, preserves $\mathcal{U}_{-1}(d)$ (Lemma~\ref{lem:obs-rem}(1)), and satisfies $df_u(\xi)=-\sum_{v\in O(u)}(\omega_v-2\pi)\cot h_v<0$ by Lemma~\ref{lem:non-obs}(2). In \emph{Case B} ($u\in\Int\mathcal{U}_{-1}(d)$ with $\max_V u=\cos\eps_0$), set $\xi_j=-1$ on $S_{\max}:=\{j:u_j=\cos\eps_0\}$ and $\xi_i=0$ elsewhere. Since $\cos\eps_0>\sin\delta_0$, we have $\xi\in C_u P_{\eps_0,\delta_0}$ and $df_u(\xi)=\sum_{j\in S_{\max}}(\omega_j-2\pi)/\sin\eps_0<0$ by Step~1. In \emph{Case C} ($u\in\Int\mathcal{U}_{-1}(d)$ with $\max_V u<\cos\eps_0$ and $\min_V u=\sin\delta_0$), set $\xi_i=+u_i>0$ for all $i\in V$. This preserves $\mathcal{U}_{-1}(d)$, increases every coordinate away from $\sin\delta_0$ while staying below $\cos\eps_0$, and satisfies $df_u(\xi)=-\sum_{i\in V}(\omega_i-2\pi)\cot h_i<0$ by Step~2.
At every interior critical point $u\in\Int(P_{\eps_0,\delta_0})$, we have $\nabla H_{-1}(h)=0$, so $\Hess_u f(u)=D(\arccos)^T M_{-1}(h)\,D(\arccos)>0$ by Proposition~\ref{prop:hessian}(3). Hence $\Crit(f)=\{p_1,\dots,p_k\}\subset\Int(P_{\eps_0,\delta_0})$ is finite and nonempty (it contains the global minimizer of $f$ on $P_{\eps_0,\delta_0}$).

For each $x\in\partial P_{\eps_0,\delta_0}$, density of $\R_{>0}(\Int(P_{\eps_0,\delta_0})-x)$ in $C_x P_{\eps_0,\delta_0}=\overline{\R_{>0}(P_{\eps_0,\delta_0}-x)}$ gives a point $y_x\in\Int(P_{\eps_0,\delta_0})$ and an open neighborhood $U_x\ni x$ disjoint from $\Crit(f)$ such that $df_z(y_x-z)<0$ for all $z\in U_x$. Cover compact $\partial P_{\eps_0,\delta_0}$ by finitely many sets $U_{x_1},\dots,U_{x_m}$ and take a smooth partition of unity $\{\phi_0,\phi_1,\dots,\phi_m\}$ on $P_{\eps_0,\delta_0}$ subordinate to $\{\Int(P_{\eps_0,\delta_0}),U_{x_1},\dots,U_{x_m}\}$ with $\phi_0\equiv 0$ on $\partial P_{\eps_0,\delta_0}$ and $\phi_0\equiv 1$ near $\Crit(f)$. Define the $C^1$ pseudo-gradient vector field (cf.~\cite[Appendix~B]{Far04})
\[
W(z) := \phi_0(z)\bigl(-\nabla f(z)\bigr) + \sum_{r=1}^m \phi_r(z)(y_{x_r}-z).
\]
At every $z\in\partial P_{\eps_0,\delta_0}$, we have $W(z)=\bar y(z)-z$ with $\bar y(z):=\sum_{r=1}^m\phi_r(z)y_{x_r}\in\Int(P_{\eps_0,\delta_0})$ by convexity of $\Int(P_{\eps_0,\delta_0})$, so $W(z)$ points strictly inward and every forward trajectory $\varphi_t(z)$ remains in $P_{\eps_0,\delta_0}$ for all $t\ge 0$. We have $df_z(W(z))<0$ on $P_{\eps_0,\delta_0}\setminus\Crit(f)$, so every trajectory converges as $t\to+\infty$ to some $p_j\in\Crit(f)$. Since $W=-\nabla f$ near each non-degenerate strict local minimizer $p_j$, each basin of attraction $B_j:=\{z\in P_{\eps_0,\delta_0}:\lim_{t\to+\infty}\varphi_t(z)=p_j\}$ is nonempty and open in $P_{\eps_0,\delta_0}$. Connectedness of $P_{\eps_0,\delta_0}=\bigsqcup_{j=1}^k B_j$ forces $k=1$. Exhausting $\mathcal{H}_{-1}(d)=\bigcup_{\eps'\downarrow 0,\ \delta'\downarrow 0}\arccos(P_{\eps',\delta'})$, we conclude that $h^1:=\arccos(p_1)\in\Int\mathcal{H}_{-1}(d)$ is the unique critical point ($\omega(h^1)=2\pi$) and unique global minimizer of $H_{-1}(d,\cdot)$ on all of $\mathcal{H}_{-1}(d)$.

\emph{Step 4 (Realization by an embedded polyhedron).} At $h^1$, we have $\omega_i(h^1)=2\pi$ at every $i\in V$, so gluing the finitely many compact hyperbolic base triangles $\triangle q_iq_jq_k\subset H_0$ equips the compact surface $S_g$ with a complete smooth hyperbolic metric $g_0$. By the Cartan--Hadamard and Killing--Hopf theorems, the developing map $\dev\colon(\widetilde S_g,\tilde g_0)\to H_0\cong\Hy^2$ is a global isometry. Hence the holonomy $\Gamma\subset\SO^+(2,1)\subset\SO^+(2,2)$ fixing $c_{-1}$ and preserving $H_0$ is discrete and cocompact, and the $\Gamma$-equivariant radial timelike projection $\pi_{H_0}\circ\iota\colon\widetilde S_g\to H_0\cong\Hy^2$ of the developed polyhedral immersion $\iota\colon\widetilde S_g\to I^+(c_{-1})\cap\{x_0>0,\ x_1>0\}$, which agrees with $\dev$ up to the triangle-wise diffeomorphisms of Proposition~\ref{prop:ads-brick}(3), is a global homeomorphism. Therefore $\iota(\widetilde S_g)$ is a $\Gamma$-invariant spacelike polyhedral graph over $H_0\cong\Hy^2$, and it is globally embedded, with uniform height bounds $0<\min_V h^1\le h\le\max_{S_g}h<\pi/2$. In Labeni's affine chart $\phi_0$, $\iota(\widetilde S_g)$ is the graph $\bar x_1(\bar q)=\cot(h(q))\sqrt{1-\|\bar q\|^2}$ over the convex open Klein disk $\D^2$; it is continuous and locally concave ($\psi_e\ge 0$ across every edge), hence globally concave on $\D^2$, so $\iota(\widetilde S_g)=\partial^+G$ for the closed hypograph $G=\{0\le\bar x_1\le\bar x_1(\bar q)\}$, which is $\Gamma$-invariant and future-convex. Conversely, any embedded future-convex Fuchsian polyhedron in $\AdS^3$ realizing $(S_g,d)$ decomposes into bricks over its canonical cellulation with $\omega=2\pi$; this gives a critical point in $\Int\mathcal{H}_{-1}(d)$, which must equal $h^1$ by uniqueness.
\end{proof}

\begin{corollary}\label{cor:k0-min}
Let $d\in D_{sc}(V)$ ($K=0$, $g\ge 2$, $|V|\ge 1$), and let $h^1\in\Int\mathcal{H}_0(d)$ be the unique critical point of $H_0(d,\cdot)$~\cite[Proposition~6.8 and Theorem~5]{Bru25}. Then $h^1$ is the unique global minimizer of $H_0(d,\cdot)$ on all of $\mathcal{H}_0(d)$.
\end{corollary}

\begin{proof}
Fix any $h^2\in\mathcal{H}_0(d)$ and set $D:=\diam(S_g,d)$. Choose $\eps_0\in(0,\min(\min_V h^1,\min_V h^2))$ small enough that $\eps_0^2<\ell_{\min}^2/4$ and $(8\max_V\Theta/(3\ell_{\min}))\eps_0<\pi$. For $h_i\le\eps_0$, every incident edge satisfies $\sinh\rho_{ij}=(h_j^2-h_i^2+\ell_{ij}^2)/(2h_i\ell_{ij})\ge(3/8)\ell_{\min}/h_i$, and the polar integral of Step~1 of Theorem~\ref{thm:var-ads} gives $\omega_i\le(8\Theta_i/(3\ell_{\min}))h_i<\pi$. By Lemma~\ref{lem:grad-harnack}(1), $\max_V\tau-\min_V\tau\le 3D^2$ and $M_\tau\le\max_V\tau+D^2\le\min_V\tau+4D^2$ hold globally on $\mathcal{H}_0(d)$, so at every edge midpoint $m_e$ of every compatible triangulation $\mathcal{T}$,
\[
\min_V\tau + \frac{\ell_e^2}{4} \le \frac{\tau_i+\tau_j}{2}+\frac{\ell_e^2}{4} = \widetilde\tau(m_e) \le \min_V\tau + 4D^2,
\]
which gives the bound $\ell_e\le 4D$ on edge lengths. As $\min_V h\to\infty$, we therefore have $|\sinh\rho_{ij}|\le(3D^2+16D^2)/(2h_i\ell_{\min})\to 0$ uniformly over all compatible triangulations, so $\omega_i\to\Theta_i>2\pi$ uniformly for every $i\in V$. Choose $H_{\mathrm{crit}}>0$ so that $\min_V h\ge H_{\mathrm{crit}}$ implies $\omega_i>2\pi$ for all $i\in V$, and pick $H_{\mathrm{big}}>\max(\max_V h^1,\max_V h^2)$ with $H_{\mathrm{big}}^2>H_{\mathrm{crit}}^2+3D^2$.

By Proposition~\ref{prop:convex-finite}(2), $Q:=P(d)\cap[\eps_0^2,H_{\mathrm{big}}^2]^V$ is a compact convex polytope of full dimension containing $\tau^1=(h^1)^2$ and $\tau^2=(h^2)^2$. The $C^2$ function $f(\tau):=H_0(d,\sqrt{\tau})$ has no critical point or local minimizer on $\partial Q$. If $\tau\in\partial P(d)\cap Q$, then $O(\tau)\neq\emptyset$ and $\min_O\tau>\min_V\tau\ge\eps_0^2$, so moving $\tau_v\mapsto\tau_v-\xi$ on $O(\tau)$ (Lemma~\ref{lem:obs-rem}(1)) enters $Q$ with $df<0$. If $\tau\in\Int P(d)$ with $\min_V\tau=\eps_0^2$, raising $\tau_j$ on $S_{\min}:=\{j:\tau_j=\eps_0^2\}$ enters $Q$ (since $H_{\mathrm{big}}>\eps_0$) with $df=\sum_{j\in S_{\min}}(\omega_j-2\pi)/(2\eps_0)<0$. If $\tau\in\Int P(d)$ with $\min_V\tau>\eps_0^2$ and $\max_V\tau=H_{\mathrm{big}}^2$, then $\min_V\tau\ge H_{\mathrm{big}}^2-3D^2>H_{\mathrm{crit}}^2$, so all $\omega_i>2\pi$; we translate $\tau\mapsto\tau-\xi\cdot\mathbf{1}_V$, which preserves $P(d)$ (Section~\ref{sec:var-k0}) and enters $Q$ with $df(-\mathbf{1}_V)=-\sum_i(\omega_i-2\pi)/(2h_i)<0$.
The global minimizer of $f$ on $Q$ therefore lies in $\Int(Q)$ and is an interior critical point of $H_0(d,\cdot)$, which must equal $h^1$ by~\cite[Theorem~5]{Bru25}. Uniqueness also follows independently from the inward pseudo-gradient flow of Theorem~\ref{thm:var-ads}, Step~3, since $\Hess_\tau f(p)=\diag(1/(2h_i))\,M_0(\sqrt{p})\,\diag(1/(2h_i))>0$ at every interior critical point $p$. Hence $H_0(d,h^1)\le H_0(d,h^2)$.
\end{proof}
\space
\section{A priori bounds for the stability estimate}\label{sec:stab}

We first record how the support function jumps at edges and cone points, then turn these jumps into gradient, Harnack, oscillation and bending-angle bounds, and finally combine these into the stability theorem, Theorem~\ref{thm:stab}.

\subsection{Distributional inequalities across edges and cone points}\label{sec:stab-jump}

\begin{lemma}\label{lem:cone-jump}
Let $P=P(d,V,h)$ with $d\in D_c(V)$, $h\in\mathcal{H}_K(d)$, and $K\in\{0,-1\}$ have piecewise-smooth support function $\widetilde\tau$ ($K=0$) or $u$ ($K=-1$), and let $\gamma\colon[0,L]\to(S_g,d)$ be a unit-speed local geodesic meeting an interior point $\gamma(s_0)$ ($s_0\in(0,L)$).
\begin{enumerate}[label=(\arabic*)]
\item Inside each brick, $\widetilde\tau''+2=0$ ($K=0$) and $u''-u=0$ ($K=-1$). At any transverse crossing of a triangulation edge $e$ at angle $\gamma_e\in(0,\pi)$,
\begin{equation}\label{eq:edge-jump}
\begin{aligned}
\widetilde\tau'(s_0^+)-\widetilde\tau'(s_0^-) &= \left[\frac{\partial\widetilde\tau}{\partial n_e}\right]\sin\gamma_e \ge 0 && (K=0),\\
u'(s_0^+)-u'(s_0^-) &= -\left(-\left[\frac{\partial u}{\partial n_e}\right]\right)\sin\gamma_e \le 0 && (K=-1).
\end{aligned}
\end{equation}
\item For any $h\in\mathcal{H}_K(d)$ and any cone point $v=\gamma(s_0)\in V$ ($\Theta_v\ge 2\pi$) where $\gamma$ turns at angle $\pi$ on at least one side,
\[
\widetilde\tau'(s_0^+)-\widetilde\tau'(s_0^-) \ge 0 \quad (K=0),
\qquad
u'(s_0^+)-u'(s_0^-) \le 0 \quad (K=-1).
\]
Consequently, $\widetilde\tau''+2\ge 0$ ($K=0$) and $u''-u\le 0$ ($K=-1$) hold distributionally on $[0,L]$.
\item Suppose $P$ is a genuine embedded future-convex Fuchsian polyhedron ($\omega_v=2\pi$ at $v$) and $\gamma$ makes angles at least $\pi$ on both sides at a strictly conical vertex $v=\gamma(s_0)\in V$ ($\Theta_v>2\pi$), as holds along every minimizing geodesic of $P$. Set $U_-:=-\dot\gamma(s_0^-)$, $U_+:=+\dot\gamma(s_0^+)$, and $W:=U_++U_-\in T_{p_v}M_K$. Then $W$ is a nonzero future-directed causal vector ($\langle W,W\rangle\le 0$, $\langle o,W\rangle<0$ for every $o\in\Hy^2_v$), and
\begin{equation}\label{eq:cone-jump-gen}
\begin{aligned}
\widetilde\tau'(s_0^+)-\widetilde\tau'(s_0^-) &= -2h_v\langle q_v,W\rangle > 0 && (K=0),\\
u'(s_0^+)-u'(s_0^-) &= \sin(h_v)\langle v_v,W\rangle_{2,2} < 0 && (K=-1).
\end{aligned}
\end{equation}
In particular, $\widetilde\tau''+2\ge 0$ ($K=0$) and $u''-u\le 0$ ($K=-1$) hold distributionally on $[0,L]$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) follows from $\widetilde\tau(x)=t_0^2-\|x-\omega\|^2$ (which gives $(d^2/ds^2)(-\|x_0+s\xi-\omega\|^2)=-2$), $u(x)=-\langle x,c_{\mathrm{vec}}\rangle_{2,1}$ (which gives $(d^2/ds^2)(\cosh(s)w+\sinh(s)\xi)=\cosh(s)w+\sinh(s)\xi$), and the formulas~\eqref{eq:jump-k0} and~\eqref{eq:jump-k-1} for the jump in the normal derivative.

For~(2), on the unit tangent circle $S^1_{\Theta_v}$ at $v$, set $g(\phi):=\partial_r\widetilde\tau|_{r=0}(\phi)$ for $K=0$ and $g(\phi):=-\partial_r u|_{r=0}(\phi)$ for $K=-1$. On each brick sector $\Delta_j$, $g(\phi)$ has the form $a_j\cos\phi+b_j\sin\phi$ (so $g''+g=0$), with non-negative derivative jump $g'(\phi_e^+)-g'(\phi_e^-)=[\partial\widetilde\tau/\partial n_e]\ge 0$ ($K=0$) or $-[\partial u/\partial n_e]\ge 0$ ($K=-1$) across each edge ray $\phi_e$. Thus $g''+g\ge 0$ distributionally on $S^1_{\Theta_v}$. Let $\phi_-$ be the incoming direction (so $\gamma(s_0-r)$ leaves $v$ along $\phi_-$) and $\phi_+=\phi_-+\pi$ the outgoing direction, assuming without loss of generality that the left angle is $\pi$. We test $g''+g\ge 0$ against $\sin(\phi-\phi_-)\ge 0$ on $[\phi_-,\phi_-+\pi]$ and obtain
\[
0 \le \int_{\phi_-}^{\phi_-+\pi}\sin(\phi-\phi_-)\bigl(g''(\phi)+g(\phi)\bigr)\,d\phi = g(\phi_-+\pi)+g(\phi_-),
\]
which equals $\widetilde\tau'(s_0^+)-\widetilde\tau'(s_0^-)$ for $K=0$ and $-(u'(s_0^+)-u'(s_0^-))$ for $K=-1$.

For~(3), since $\omega_v=2\pi$, the dual link face $F_v\subset\Hy^2_v$ is an embedded compact convex polygon in $\Hy^2_v$ of area $\Area_{\Hy^2}(F_v)=A^*_v>0$. Every point $\gamma(s_0\pm s)\in P\subset G$ lies on the future side of every supporting plane $N^\perp$ ($N\in F_v$) and touches a face or edge at $p_v$, so $\langle N,U_\pm\rangle\le 0$ for all $N\in F_v$ with equality at some $N_\pm\in\partial F_v$. Thus $L_\pm:=U_\pm^\perp\cap\Hy^2_v$ are supporting geodesics of $F_v$ in $\Hy^2_v$ with outward unit normals $U_\pm$.

We verify that $L_-\cap L_+=\emptyset$. If $L_-=L_+$, then $U_-=U_+$ would give link angle $0<\pi$, while $U_-=-U_+$ would force $F_v\subset L_+$, contradicting $\Area_{\Hy^2}(F_v)=A^*_v>0$. If $L_-$ and $L_+$ intersect transversely at $q\in\Hy^2_v$, forming a wedge $W_q\supset F_v$ of interior angle $\beta\in(0,\pi)$, let $N'_\pm\in L_\pm\cap\partial F_v$ be the points closest to $q$. Either $q=N'_-=N'_+\in\partial F_v$, which gives link angle $\pi-\beta<\pi$ between $U_-$ and $U_+$ on the $q$-side, or $q\notin F_v$, in which case hyperbolic Gauss--Bonnet on the simple polygon $Q\subset W_q\setminus\Int(F_v)$ bounded by $[q,N'_-]$, $[q,N'_+]$, and the $q$-facing arc of $\partial F_v$ gives exterior angle sum $\pi-\beta-\Area_{\Hy^2}(Q)<\pi$ between $U_-$ and $U_+$ on the $q$-side. Both contradict the assumption that $\gamma$ makes angles at least $\pi$ on both sides at $v$.

Therefore $L_-$ and $L_+$ are disjoint (ultraparallel or asymptotic) in $\Hy^2_v$ with $F_v$ strictly between them, so $\langle U_-,U_+\rangle\le -1$. Setting $W:=U_++U_-$, we have $W\neq 0$ (as $L_-\neq L_+$), $\langle W,W\rangle=2+2\langle U_-,U_+\rangle\le 0$, and $\langle N,W\rangle<0$ for every $N\in\Int(F_v)\subset\Hy^2_v$. Thus $W$ is nonzero future-directed causal, so $\langle o,W\rangle<0$ for every $o\in\Hy^2_v$. For $K=0$, differentiating $\widetilde\tau(s)=-\langle\gamma(s),\gamma(s)\rangle$ gives $\widetilde\tau'(s)=-2\langle\gamma(s),\dot\gamma(s)\rangle$, hence $\widetilde\tau'(s_0^+)-\widetilde\tau'(s_0^-)=-2\langle p_v,W\rangle=-2h_v\langle q_v,W\rangle>0$. For $K=-1$, the identity $u(s)=-\langle\gamma(s),c_{-1}\rangle_{2,2}$ has derivative $u'(s)=-\langle\dot\gamma(s),c_{-1}\rangle_{2,2}$; substituting $c_{-1}=\cos(h_v)\,p_v-\sin(h_v)\,v_v$ with $\langle W,p_v\rangle=0$, we obtain $u'(s_0^+)-u'(s_0^-)=-\langle W,c_{-1}\rangle_{2,2}=\sin(h_v)\langle v_v,W\rangle_{2,2}<0$.
\end{proof}

On an arbitrary non-embedded cone-manifold with $\omega_v>2\pi$, part~(3) of Lemma~\ref{lem:cone-jump} does not hold without $\omega_v=2\pi$: on a double-covered flat plane with $\Theta_v=\omega_v=4\pi$, $g(\phi)=-\cos\phi$ satisfies $g''+g\equiv 0$ and $g(0)+g(\pi)=0$ (part~(2)), yet $g(0)+g(2\pi)=-2<0$. Accordingly, in Sections~\ref{sec:stab-grad}--\ref{sec:stab-thm} we apply only part~(2) on angle-$\pi$ geodesics to general $h\in\mathcal{H}_K(d)$, whereas in Proposition~\ref{prop:flat-uniq} we apply part~(3) to embedded Fuchsian polyhedra where $\omega_v=2\pi$.

\subsection{Gradient and Harnack bounds}\label{sec:stab-grad}

\begin{lemma}\label{lem:grad-harnack}
Let $P=P(d,V,h)$ with $d\in D_c(V)$ and $h\in\mathcal{H}_K(d)$, and set $D:=\diam(S_g,d)$.
\begin{enumerate}[label=(\arabic*)]
\item For $K=0$, set $M_\tau:=\max_{S_g}\widetilde\tau$ and $H_{\max}:=\max_V h$. For every $x\in S_g$ and every unit direction $\xi\in S^1_x$, the directional derivative of $f_\xi(s)=\widetilde\tau(\gamma(s))$ satisfies $|f'_\xi(0^+)|\le 2\sqrt{M_\tau-\widetilde\tau(x)}\le 2\sqrt{M_\tau}$. Every brick $\Delta$ satisfies $t_0(\Delta)\le\sqrt{M_\tau}$, and $M_\tau\le H_{\max}^2+\rho_{\mathrm{net}}^2\le H_{\max}^2+D^2$, where $\rho_{\mathrm{net}}:=\max_{x\in S_g}\dist_d(x,V)\le D$. In particular, all vertices of $F_w$ lie in $B_{\Hy^2}(o_w,R)$ with $\cosh R=\sqrt{H_{\max}^2+D^2}/h_w$. Moreover, the oscillation bound
\begin{equation}\label{eq:k0-osc}
\max_{i\in V} h_i^2 - \min_{j\in V} h_j^2 \le 3D^2
\end{equation}
holds globally on $\mathcal{H}_0(d)$.
\item For $K=-1$, for every $x\in S_g$ and unit direction $\xi\in S^1_x$ we have $|f'_\xi(0^+)|\le u(x)<1$, so $\|\nabla_{\Hy^2}u(x)\|\le u(x)<1$. Every brick $\Delta$ satisfies $c_1(\Delta)\le 1$ globally, and on a genuine Fuchsian surface with $h_S\le H_{\mathrm{surf}}<\pi/2$ we have $c_1(\Delta)\le\sin H_{\mathrm{surf}}<1$; hence all vertices of $F_w$ lie in $B_{\Hy^2}(o_w,R)$ with $\cosh R=1/\sin h_w$. Furthermore, $\ln u$ is globally $1$-Lipschitz on $(S_g,d)$, which implies the Harnack inequality
\begin{equation}\label{eq:k-1-harnack}
u(x) \ge e^{-d(x,y)}u(y) \ge e^{-D}\max_{j\in V}\cos h_j \qquad (\forall\,x,y\in S_g),
\end{equation}
and every edge $e$ of every compatible triangulation $\mathcal{T}_h$ satisfies $\ell_e\le 2\arccosh(e^D)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1) ($K=0$), from $(x,\xi)$ shoot a unit-speed local geodesic $\gamma\colon[0,L]\to(S_g,d)$ of arbitrary length $L>0$, turning at angle $\pi$ on the left at every cone point it meets (finitely many visits on $[0,L]$ since $V$ is finite). By Lemma~\ref{lem:cone-jump}(1)--(2), $f(s)=\widetilde\tau(\gamma(s))$ satisfies $f''+2\ge 0$ distributionally on $[0,L]$. Integrating against $(L-s)\ge 0$, we obtain $0\le f(L)-f(0)-Lf'(0^+)+L^2$, so $f'(0^+)\le(M_\tau-f(0))/L+L$. Choosing $L=\sqrt{M_\tau-f(0)}$ (or letting $L\downarrow 0$ if $f(0)=M_\tau$) gives $f'_\xi(0^+)\le 2\sqrt{M_\tau-\widetilde\tau(x)}$. Combining this with $f'_\xi(0^+)+f'_{\xi'}(0^+)\ge 0$ for an opposite direction $\xi'$ at angle $\pi$, we see that $|f'_\xi(0^+)|\le 2\sqrt{M_\tau-\widetilde\tau(x)}$. On every brick $\Delta$, we then have $t_0(\Delta)^2=\widetilde\tau(x)+\|\nabla\widetilde\tau|_\Delta(x)\|^2/4\le\widetilde\tau(x)+(M_\tau-\widetilde\tau(x))=M_\tau$. At $x_0\in\argmax_{S_g}\widetilde\tau$, maximality ($g\le 0$) together with $g(\phi)+g(\phi+\pi)\ge 0$ implies $f'_\xi(0^+)=0$ in all directions. We shoot a shortest geodesic of length $\rho=\dist_d(x_0,V)\le\rho_{\mathrm{net}}\le D$ to a nearest vertex $v\in V$ (which avoids cone points in its interior) and integrate $f''+2\ge 0$ against $(\rho-s)$; this gives $0\le\tau_v-M_\tau+\rho^2$, hence $M_\tau\le\tau_v+\rho_{\mathrm{net}}^2\le H_{\max}^2+\rho_{\mathrm{net}}^2\le H_{\max}^2+D^2$.

To prove~\eqref{eq:k0-osc}, choose $i\in\argmax_V\tau$ and $j\in\argmin_V\tau$. Since $\tau_i\ge\tau_v$, we have $M_\tau-\tau_i\le M_\tau-\tau_v\le D^2$, so $\sqrt{M_\tau-\tau_i}\le D$. For any $\eps>0$, define the globally Lipschitz function $\Psi_\eps(x):=\sqrt{M_\tau+\eps-\widetilde\tau(x)}$ on $(S_g,d)$. Along any minimizing geodesic $\gamma\colon[0,L]\to(S_g,d)$ from $i$ to $j$ ($L=d(i,j)\le D$), the composition $\Psi_\eps\circ\gamma$ is continuous and piecewise smooth outside the finitely many edge and vertex crossings of $\gamma$, with
\[
\left|\frac{d}{ds}\bigl(\Psi_\eps(\gamma(s))\bigr)\right| = \frac{|\widetilde\tau'(\gamma(s))|}{2\sqrt{M_\tau+\eps-\widetilde\tau(\gamma(s))}} \le \frac{2\sqrt{M_\tau-\widetilde\tau(\gamma(s))}}{2\sqrt{M_\tau+\eps-\widetilde\tau(\gamma(s))}} < 1 \qquad \text{a.e.\ on } [0,L].
\]
Integrating over $[0,L]$, we obtain $\Psi_\eps(j)\le\Psi_\eps(i)+L\le\sqrt{M_\tau+\eps-\tau_i}+D$. Letting $\eps\downarrow 0$ gives $\sqrt{M_\tau-\tau_j}\le\sqrt{M_\tau-\tau_i}+D$; squaring both sides and subtracting $M_\tau-\tau_i$, we arrive at
\[
\max_{i\in V} h_i^2 - \min_{j\in V} h_j^2 = \tau_i - \tau_j \le 2D\sqrt{M_\tau-\tau_i} + D^2 \le 3D^2.
\]

For~(2) ($K=-1$), shoot $\gamma\colon[0,L]\to(S_g,d)$ from $(x,\xi)$ turning at angle $\pi$ on the left at cone points. By Lemma~\ref{lem:cone-jump}(1)--(2), $f(s)=u(\gamma(s))\in(0,1)$ satisfies $f''-f\le 0$ distributionally on $[0,L]$. Integrating against $\sinh(L-s)\ge 0$ gives
\[
0 \ge \int_0^L \sinh(L-s)\bigl(f''(s)-f(s)\bigr)\,ds = f(L) - f(0)\cosh L - f'(0^+)\sinh L,
\]
so $f'_\xi(0^+)\ge(f(L)-f(0)\cosh L)/\sinh L>-\coth(L)\,f(0)$. Letting $L\to+\infty$, we obtain $f'_\xi(0^+)\ge -u(x)$, and together with $f'_\xi(0^+)+f'_{\xi'}(0^+)\le 0$ this implies $|f'_\xi(0^+)|\le u(x)<1$. On every brick $\Delta$ with $u(x)=-\langle x,c_{\mathrm{vec}}\rangle_{2,1}$, we decompose $c_{\mathrm{vec}}=u(x)x-\nabla_{\Hy^2}u(x)$ with $\nabla_{\Hy^2}u(x)\in x^\perp$ spacelike and find $c_1(\Delta)^2=1+\langle c_{\mathrm{vec}},c_{\mathrm{vec}}\rangle_{2,1}=1-u(x)^2+\|\nabla_{\Hy^2}u(x)\|^2\le 1$. Thus $\cosh d_{\Hy^2}(o_w,N_\Delta)=c_1(\Delta)/\sin h_w\le 1/\sin h_w$. Since $|\nabla_{\Hy^2}\ln u|=\|\nabla_{\Hy^2}u\|/u\le 1$, integrating along minimizing geodesics proves~\eqref{eq:k-1-harnack}. Finally, evaluating $u$ at the midpoint $m_e$ of any edge $e=(ij)$ of a compatible triangulation shows that $e^{-D}\max_V u\le u(m_e)=(u_i+u_j)/(2\cosh(\ell_e/2))\le(\max_V u)/\cosh(\ell_e/2)$, so $\ell_e\le 2\arccosh(e^D)$.
\end{proof}

\subsection{Maximum bounds along cone edges and sums of bending angles}\label{sec:stab-bend}

\begin{lemma}\label{lem:cone-edge-max}
Let $(S_g,d)$ ($d\in D_c(V)$, $K=0$) be partitioned into globally $\CAT(0)$ geodesic triangles $T\in\mathcal{T}$ with boundary edges $e$ of length $l_e\le\Delta$ and intrinsic diameter $\diam(T,d_T)\le 2\Delta$ (equal to $\diam(T,d)$ whenever $\Delta<\frac{1}{4}\sysess(d)$), where each edge $e$ may contain interior cone points $p_1,\dots,p_r$ with excess angles $\alpha_\ell\ge 0$ on a chosen side of $e$ (interior angle $\pi+\alpha_\ell$) satisfying $\sum_{\ell=1}^r\alpha_\ell\le\alpha_{\mathrm{edge}}$. Let $P=P(d,V,h)$ satisfy $h_v\le H_{\max}$ for all $v\in V(\mathcal{T})\subseteq V$.
\begin{enumerate}[label=(\arabic*)]
\item If $\alpha_{\mathrm{edge}}=0$ (smooth boundary edges), then $M_\tau:=\max_{S_g}\widetilde\tau\le H_{\max}^2+\frac{17}{4}\Delta^2$.
\item Whenever $\Delta\alpha_{\mathrm{edge}}\le 1$,
\begin{equation}\label{eq:cone-edge-max}
M_\tau \le 2H_{\max}^2 + \frac{17}{2}\Delta^2 + \frac{1}{4}(\Delta\alpha_{\mathrm{edge}})^2 < 2H_{\max}^2 + 9\Delta^2 + 1,
\qquad
\|\nabla\widetilde\tau\| \le 2\sqrt{M_\tau}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:grad-harnack}(1), $|g(\phi)|\le 2\sqrt{M_\tau}$ on $S^1_{\Theta_p}$ at every point $p\in S_g$. Consider the slope jump $f'(s_\ell^+)-f'(s_\ell^-)=g(0)+g(\pi+\alpha_\ell)$ of $f(s)=\widetilde\tau(e(s))$ at $p_\ell\in\Int(e)$. If $\alpha_\ell\ge\pi$, then $g(0)+g(\pi+\alpha_\ell)\ge -4\sqrt{M_\tau}\ge-(4/\pi)\alpha_\ell\sqrt{M_\tau}>-2\alpha_\ell\sqrt{M_\tau}$. If $\alpha_\ell\in[0,\pi)$, set $m:=(\pi+\alpha_\ell)/2\in[\pi/2,\pi)$ and test $g''+g\ge 0$ on $(0,m)$ and $(m,\pi+\alpha_\ell)$ against the continuous non-negative function $\psi(\phi)=\sin\phi$ on $[0,m]$, $\psi(\phi)=\sin(\pi+\alpha_\ell-\phi)$ on $[m,\pi+\alpha_\ell]$. Integrating by parts and using $\psi(m)=\cos(\alpha_\ell/2)>0$ and $g'(m^+)-g'(m^-)\ge 0$, we obtain
\begin{align*}
0 &\le g(0)+g(\pi+\alpha_\ell) + 2\sin\!\left(\frac{\alpha_\ell}{2}\right)g(m) + \cos\!\left(\frac{\alpha_\ell}{2}\right)\bigl(g'(m^-)-g'(m^+)\bigr) \\
&\le g(0)+g(\pi+\alpha_\ell) + 2\sin\!\left(\frac{\alpha_\ell}{2}\right)g(m),
\end{align*}
so $g(0)+g(\pi+\alpha_\ell)\ge -4\sin(\alpha_\ell/2)\sqrt{M_\tau}\ge -2\alpha_\ell\sqrt{M_\tau}$. Thus $f''+2\ge -2\sqrt{M_\tau}\sum_\ell\alpha_\ell\delta_{s_\ell}$ distributionally on $[0,l_e]$. We test this inequality against the non-negative Euclidean Green's function $G_{l_e}(t,s):=\min(t,s)(l_e-\max(t,s))/l_e\le l_e/4\le\Delta/4$, which satisfies $\int_0^{l_e}2G_{l_e}(t,s)\,ds=t(l_e-t)\le\Delta^2/4$, and obtain
\[
\widetilde\tau|_e \le H_{\max}^2 + \frac{\Delta^2}{4} + \frac{1}{2}\Delta\alpha_{\mathrm{edge}}\sqrt{M_\tau} \qquad (\forall\,e\in E(\mathcal{T})).
\]
Now let $x_0\in T$ attain $M_\tau$. If $x_0\in\partial T$, the edge bound already applies. If $x_0\in\Int(T)$, then $f'_\xi(0^+)=0$ in all directions. We shoot a unit-speed local geodesic $\gamma$ from $x_0$ inside the globally $\CAT(0)$ triangle $(T,d_T)$, turning at angle $\pi$ on the left at interior cone points; it exits $\partial T$ at some point $b=\gamma(L)\in\partial T$ with $L\le\diam(T,d_T)\le 2\Delta$. Integrating $f''+2\ge 0$ against $(L-s)$ on $[0,L]$, we obtain $M_\tau\le\widetilde\tau(b)+L^2\le\widetilde\tau(b)+4\Delta^2$, hence
\[
M_\tau \le H_{\max}^2 + \frac{17}{4}\Delta^2 + \frac{1}{2}\Delta\alpha_{\mathrm{edge}}\sqrt{M_\tau}.
\]
Setting $\alpha_{\mathrm{edge}}=0$ gives~(1). For~(2), applying $\frac{1}{2}\Delta\alpha_{\mathrm{edge}}\sqrt{M_\tau}\le\frac{1}{2}M_\tau+\frac{1}{8}(\Delta\alpha_{\mathrm{edge}})^2$ and multiplying by $2$, we obtain~\eqref{eq:cone-edge-max}.
\end{proof}

For $K=-1$, Lemma~\ref{lem:grad-harnack}(2) already gives $\|\nabla_{\Hy^2}u\|\le u<1$ globally, so in $\AdS^3$ this bound replaces Lemma~\ref{lem:cone-edge-max}.

\begin{lemma}\label{lem:perim}
Let $P=P(d,V,h)$ with $d\in D_c(V)$ and $h\in\mathcal{H}_K(d)$ satisfy $h_i\ge h_{\min}>0$ for all $i\in V$ (and $\max_{S_g}\widetilde\tau\le M_\tau$ for $K=0$). Then:
\begin{enumerate}[label=(\arabic*)]
\item On every edge $e\in E(\mathcal{T}_h)$, $[\partial\widetilde\tau/\partial n_e]\ge 2h_{\min}\psi_e$ ($K=0$) and $-[\partial u/\partial n_e]\ge\sin(h_{\min})\psi_e$ ($K=-1$).
\item Along any unit-speed geodesic segment $\gamma\colon[0,L]\to(S_g,d)$ avoiding cone points in its interior, counting transverse crossings of edges of $\mathcal{T}_h$ at angle $\gamma_e\in(0,\pi)$ with multiplicity,
\begin{equation}\label{eq:cross-bound}
\sum_{\text{crossings of }\gamma}\psi_e\sin\gamma_e \le \begin{cases}
\dfrac{2\sqrt{M_\tau}+L}{h_{\min}} & (K=0), \\[10pt]
\dfrac{2+L}{\sin h_{\min}} & (K=-1).
\end{cases}
\end{equation}
\item At every vertex $w\in V$ (counting each loop edge at $w$ twice),
\begin{equation}\label{eq:perim-bound}
\Perim(F_w) := \sum_{\vec e\text{ at }w}\psi_e \le \begin{cases}
\dfrac{\Theta_w\sqrt{M_\tau}}{h_{\min}} & (K=0), \\[10pt]
\dfrac{\Theta_w}{\sin h_{\min}} & (K=-1).
\end{cases}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) follows from~\eqref{eq:jump-k0} and~\eqref{eq:jump-k-1} together with $R_e=s(h_i)\cosh\rho_{ij}\ge s(h_{\min})$ and $2\sinh(\psi_e/2)\cosh((\alpha_+-\alpha_-)/2)\ge\psi_e$. For~(2), when $K=0$, integrating $f''+2=\sum[\partial\widetilde\tau/\partial n_e]\sin\gamma_e\,\delta_{s_e}$ over $[0,L]$ and using $|f'|\le 2\sqrt{M_\tau}$, we obtain $2h_{\min}\sum\psi_e\sin\gamma_e\le f'(L^-)-f'(0^+)+2L\le 4\sqrt{M_\tau}+2L$. When $K=-1$, integrating $-f''+f=\sum(-[\partial u/\partial n_e])\sin\gamma_e\,\delta_{s_e}$ over $[0,L]$ with $|f'|\le f<1$ gives $\sin(h_{\min})\sum\psi_e\sin\gamma_e\le -f'(L^-)+f'(0^+)+\int_0^L f\le 2+L$. For~(3), we integrate $g''+g=\sum[\partial\widetilde\tau/\partial n_e]\delta_{\phi_e}$ with $|g|\le 2\sqrt{M_\tau}$ ($K=0$) or $g''+g=\sum(-[\partial u/\partial n_e])\delta_{\phi_e}$ with $|g|\le u_w<1$ ($K=-1$) around $S^1_{\Theta_w}$, which proves~\eqref{eq:perim-bound}.
\end{proof}

\subsection{The stability theorem}\label{sec:stab-thm}

\begin{theorem}\label{thm:stab}
Let $K\in\{0,-1\}$, $d\in D_{sc}(V)$ on $S_g$ ($g\ge 2$), $P^1=P(d,V,h^1)$ be the unique genuine Fuchsian polyhedron realizing $(S_g,d)$ ($\omega(h^1)=2\pi$, by~\cite[Theorem~5]{Bru25} for $K=0$ and Theorem~\ref{thm:var-ads} for $K=-1$), and $P^2=P(d,V,h^2)$ be any admissible cone-manifold ($h^2\in\mathcal{H}_K(d)$). Let $W\subseteq V$ be nonempty with $0<h_{\min,W}\le h^2_w<h^1_w\le H_{\max}$ for all $w\in W$ ($H_{\max}<\pi/2$ for $K=-1$), and assume $H_{\max}\ge\max_V h^1$. Set $A^*_W:=\sum_{w\in W}A^*_w>0$, $A^*_{\mathrm{tot}}:=4\pi(g-1)\ge\sum_{i\in V}A^*_i$,
\[
\tau := \begin{cases}
\dfrac{1}{2}\min_{w\in W}\bigl((h^1_w)^2-(h^2_w)^2\bigr) & (K=0), \\[10pt]
\min_{w\in W}\ln\!\left(\dfrac{\cos h^2_w}{\cos h^1_w}\right) & (K=-1),
\end{cases}
\]
and let $R>0$ satisfy
\begin{equation}\label{eq:stab-R}
\cosh R \ge \begin{cases}
\dfrac{\sqrt{H_{\max}^2+\diam(S_g,d)^2}}{h_{\min,W}} & (K=0), \\[10pt]
\dfrac{1}{\sin h_{\min,W}} & (K=-1).
\end{cases}
\end{equation}
Define the constants
\begin{equation}\label{eq:stab-consts}
C_1 := \frac{2\cosh^{-3}(R)}{s(H_{\max})^2} > 0,
\qquad
\tilde C_2 := \max\!\left(\frac{1}{s(h_{\min,W})^2},\ \frac{2C_1 A^*_{\mathrm{tot}}}{\pi}\right) > 0.
\end{equation}
Then
\begin{equation}\label{eq:stab-bound}
H_K(P^2) - H_K(P^1) \ge m(H_{\max})\,\frac{C_1}{\tilde C_2}\,A^*_W\!\left(\tau - \frac{1-e^{-\tilde C_2\tau}}{\tilde C_2}\right) > 0.
\end{equation}
\end{theorem}

\begin{proof}
For $t\in[0,\tau]$, define the constrained admissible sets
\begin{align*}
\mathcal{H}_0^-(t) &:= \bigl\{h\in\mathcal{H}_0(d) : h_w^2 \le (h^1_w)^2-2t\text{ for all } w\in W\bigr\},\\
\mathcal{H}_{-1}^-(t) &:= \bigl\{h\in\mathcal{H}_{-1}(d) : \cos h_w \ge e^t\cos h^1_w\text{ for all } w\in W\bigr\}.
\end{align*}
In both cases $h^2\in\mathcal{H}_K^-(t)$ for all $t\in[0,\tau]$, so $\mathcal{H}_K^-(t)$ is nonempty. Set $D:=\diam(S_g,d)$.

\emph{Step 1 (Constrained minimizer at $t=\tau$).} Choose $\eps_0\in(0,\min(h_{\min,W},\min_V h^2))$ small enough that $h_i\le\eps_0$ implies $\omega_i<\pi$ on $\mathcal{H}_K(d)$, using Step~1 of Theorem~\ref{thm:var-ads} for $K=-1$ and Corollary~\ref{cor:k0-min} for $K=0$. Because $W\neq\emptyset$ pins $\min_V h\le H_{\max}$, every $h\in\mathcal{H}_K^-(\tau)$ satisfies a uniform upper height bound: for $K=0$, Lemma~\ref{lem:grad-harnack}(1) gives $\max_V h^2\le\min_V h^2+3D^2\le H_{\max}^2+3D^2=:D_0^2$; for $K=-1$, Lemma~\ref{lem:grad-harnack}(2) gives $\min_V\cos h\ge e^{-D}\max_V\cos h\ge e^{-D}\cos H_{\max}>0$, so $\max_V h\le\arccos(e^{-D}\cos H_{\max})=:D_0<\pi/2$. After we enlarge $D_0$ slightly (keeping $D_0<\pi/2$ for $K=-1$), the compact set $\mathcal{H}_K^-(\tau)\cap[\eps_0,D_0]^V$ is nonempty and $H_K$ attains its minimum on it at some $\check h$ with $\max_V\check h<D_0$.

We claim that $\check h_i>\eps_0$ for all $i\in V$. If $\min_V\check h=\eps_0$, choose a single vertex $i\in\argmin_V\check h$, so $\check h_i=\eps_0<h_{\min,W}\le\min_W h^2$. On the compact box $B=[\eps_0,D_0]^V$ (Proposition~\ref{prop:convex-finite}(2)), the minimum vertex $i$ cannot attain equality in any defining inequality $Q\in\mathcal{Q}(B)$ centered at $i$ (as verified in the proof of Lemma~\ref{lem:obs-rem}(1)). If we raise $\check h_i$ slightly, we relax all inequalities centered at $k\neq i$, preserve all finitely many strict inequalities in $\mathcal{Q}(B)$ centered at $i$, keep any constraint at $i\in W$ strictly inactive (as $\eps_0<h_{\min,W}$), and strictly decrease $H_K$ (since $\omega_i<\pi<2\pi$), contradicting minimality. Moreover, $\check h$ cannot lie on $\partial\mathcal{H}_K(d)$, because lowering $h_v$ on $O(\check h)$ ($\tau_v\mapsto\tau_v-\xi$ for $K=0$, $u_v\mapsto e^\xi u_v$ for $K=-1$, Lemma~\ref{lem:obs-rem}(1)) remains in $\mathcal{H}_K^-(\tau)$ and strictly decreases $H_K$. Thus $\check h\in\Int\mathcal{H}_K(d)\cap\mathcal{H}_K^-(\tau)$ is a global minimizer of $H_K$ on $\mathcal{H}_K^-(\tau)$ (in particular $H_K(\check h)\le H_K(P^2)$) and satisfies the first-order Karush--Kuhn--Tucker conditions:
\begin{gather*}
\check\kappa_v = 0 \quad (\forall\,v\in V\setminus W),
\qquad
\check\kappa_w \ge 0 \quad (\forall\,w\in W),\\
\text{with the constraint at } w \text{ tight whenever } \check\kappa_w>0.
\end{gather*}

\emph{Step 2 (Backward continuation and sign properties).} Set $A(\tau):=\{w\in W:\check\kappa_w>0\}$. Since $\check\kappa\equiv 0$ would imply $\check h=h^1$, contradicting $\tau>0$, the set $A(\tau)$ is nonempty. Continue $h(t)\in\Int\mathcal{H}_K(d)$ backward from $t=\tau$ ($h(\tau)=\check h$) by the $C^1$ implicit function theorem (using $M_{K,V\setminus A,V\setminus A}>0$ from Proposition~\ref{prop:hessian}(3)), solving $\dot h_w=-m(h_w)$ on $A$ (that is, $h_w(t)^2=(h^1_w)^2-2t$ for $K=0$ and $\cos h_w(t)=e^t\cos h^1_w$ for $K=-1$) and $\kappa_v(h(t))=0$ on $V\setminus A$, removing $w$ from $A$ whenever $\kappa_w(t)$ reaches $0$.

Along any smooth segment with $A\neq\emptyset$, first observe that $\dot h_v(t)<0$ for all $v\in V$: let $v_0\in\argmax_V\dot h$. If $\dot h_{v_0}\ge 0$, then $v_0\notin A$ (since $\dot h_w=-m(h_w)<0$ on $A$), so
\[
0 = (M_K\cdot\dot h)_{v_0} = \sum_{u\neq v_0} M_{K,v_0 u}(\dot h_u-\dot h_{v_0}) + \Bigl(\sum_{u\in V} M_{K,v_0 u}\Bigr)\dot h_{v_0} \ge 0,
\]
using $M_{K,v_0 u}\le 0$, $\dot h_u-\dot h_{v_0}\le 0$, and $\sum_u M_{K,v_0 u}>0$. In case of equality, $\dot h_{v_0}=0$, which propagates $\dot h_u=0$ across the graph of strict edges $\{\psi_e>0\}$ to $A\neq\emptyset$, a contradiction; this graph is connected on $\Int\mathcal{H}_K(d)$ because it is the $1$-skeleton of the disk cellulation $\mathcal{R}(P)$ of connected $S_g$ with no isolated vertices. Second, set $z_v:=\dot h_v+m(h_v)$. Then $z_w=0$ on $A$, and for every $v\in V\setminus A$ (where $\kappa_v=0$), Proposition~\ref{prop:hessian}(4) and Lemma~\ref{lem:klein-cut}(1) give $(M_K\cdot z)_v=(M_K\cdot m(h))_v=(2/s(h_v)^2)\Area_{\mathrm{Klein}}(\widehat F_v)>0$. At $v_0\in\argmin_V z$, having $z_{v_0}\le 0$ and $v_0\in V\setminus A$ would give $(M_K\cdot z)_{v_0}=\sum_{u\neq v_0}M_{K,v_0 u}(z_u-z_{v_0})+(\sum_u M_{K,v_0 u})z_{v_0}\le 0$, a contradiction; hence $z_v>0$ on $V\setminus A$. Third, for every $w\in A$, using $M_{K,wu}\le 0$ ($u\neq w$) and $z_u>0$ on $V\setminus A$,
\begin{equation}\label{eq:dkappa-dt}
\dot\kappa_w(t) = -(M_K\cdot\dot h)_w = (M_K\cdot m(h))_w - \sum_{u\in V\setminus A} M_{K,wu}z_u \ge \frac{2}{s(h_w(t))^2}\,\sArea_{\mathrm{Klein}}\bigl(F_w(t)\bigr).
\end{equation}
Whenever $\kappa_w(t)=0$, we have $\sArea_{\mathrm{Klein}}(F_w)=\Area_{\mathrm{Klein}}(\widehat F_w)>0$, so $\dot\kappa_w(t)>0$. When $t$ decreases, each vertex $w$ therefore exits $A$ at most once (at most $|W|$ switches) and never re-enters.

\emph{Step 3 (Continuation back to $h(0)=h^1$).} As $t$ decreases, $\dot h_v<0$ implies that every $h_v(t)$ strictly increases, so $\min_V h(t)\ge\min_V\check h>0$. On any compact interval $[t_1,\tau]$ where $A\neq\emptyset$, the coordinates $h_w(t)$ for $w\in A$ stay bounded away from $\infty$ ($K=0$) or $\pi/2$ ($K=-1$), so by Lemma~\ref{lem:grad-harnack}, $\max_V h(t)$ stays bounded away from $\infty$ or $\pi/2$. Monotonicity ensures that $\lim h(t)$ exists, and since $\kappa_i\ge 0$ everywhere, the limit lies in $\Int\mathcal{H}_K(d)$ by Lemma~\ref{lem:non-obs}(2). Moreover, $A(t)$ cannot remain nonempty as $t\to-\infty$: for $K=0$, $h_w(t)^2=(h^1_w)^2-2t\to+\infty$ implies $\min_V h(t)^2\ge\max_V h(t)^2-3D^2\to+\infty$ with $\ell_e\le 4D$ (as in Corollary~\ref{cor:k0-min}), so $\sinh\rho_{ij}\to 0$ and $\omega_i\to\Theta_i>2\pi$; for $K=-1$, $\cos h_w(t)=e^t\cos h^1_w\to 0^+$ implies $\max_V\cos h(t)\le e^D\min_V\cos h(t)\to 0^+$, so $\omega_i\to\Theta_i>2\pi$ by Step~2 of Theorem~\ref{thm:var-ads}. Both contradict $\kappa_i\ge 0$.

Therefore at some finite $\check t_0<\tau$ the last vertex exits $A$, so $\kappa(h(\check t_0))=0$ and hence $h(\check t_0)=h^1$ by uniqueness of the realizing polyhedron $P^1$. The last exiting vertex $w_0$ satisfies $h_{w_0}(\check t_0)=h^1_{w_0}$, so $\check t_0=0$. On $(0,\tau]$, every $w\in W\setminus A(t)$ has $z_w=\dot h_w+m(h_w)>0$, meaning $(d/dt)(h_w^2+2t)>0$ ($K=0$) or $(d/dt)(e^{-t}\cos h_w)<0$ ($K=-1$). If any $w\in W$ lay outside $A(t)$ on any subinterval of $(0,\tau]$, then at $t=\tau$ it would violate $\check h\in\mathcal{H}_K^-(\tau)$. Hence $A(t)\equiv W$ on $(0,\tau]$, $h(t)$ is $C^1$ on $[0,\tau]$ with $h(0)=h^1$ and $h(\tau)=\check h$, and $\dot h_v<0$ gives
\begin{gather*}
h_{\min,W} \le h_w(\tau) \le h_w(t) \le h^1_w \le H_{\max} \qquad (\forall\,w\in W),\\
h_v(t) \le h^1_v \le H_{\max} \qquad (\forall\,v\in V,\ t\in[0,\tau]).
\end{gather*}

\emph{Step 4 (Comparison barrier and integration).} By Lemma~\ref{lem:grad-harnack} and~\eqref{eq:stab-R}, every vertex of $F_w(t)$ ($w\in W$, $t\in[0,\tau]$) lies in $B_{\Hy^2}(o_w,R)$. Set $y_w(t):=(C_1/\tilde C_2)A^*_w(1-e^{-\tilde C_2 t})$ and $z_\delta(t):=(1-\delta)y_w(t)$ for $\delta\in(0,1)$. By~\eqref{eq:stab-consts},
\[
0 \le z_\delta(t) < y_w(t) < \frac{C_1}{\tilde C_2}A^*_w \le \frac{\pi}{2}\frac{A^*_w}{A^*_{\mathrm{tot}}} \le \frac{\pi}{2} < \pi.
\]
At $t=0$, $\dot\kappa_w(0)\ge C_1 A^*_w>\dot z_\delta(0)$, so $\kappa_w>z_\delta$ for small $t>0$. At a hypothetical first crossing $t_1\in(0,\tau]$ with $\kappa_w(t_1)=z_\delta(t_1)<\pi/2<\pi$, Lemma~\ref{lem:klein-cut}(2) applies and combined with~\eqref{eq:dkappa-dt} gives
\begin{align*}
\dot\kappa_w(t_1) &\ge \frac{2}{s(h_w(t_1))^2}\left(\cosh^{-3}(R)\,A^*_w - \frac{1}{2}\kappa_w(t_1)\right) \\
&\ge C_1 A^*_w - \tilde C_2 z_\delta(t_1) > (1-\delta)\bigl(C_1 A^*_w - \tilde C_2 y_w(t_1)\bigr) = \dot z_\delta(t_1),
\end{align*}
a contradiction. Letting $\delta\downarrow 0$ gives $\kappa_w(t)\ge y_w(t)$ on $[0,\tau]$ for every $w\in W$. Since $m(h)$ is strictly decreasing in $h$,
\[
\dot H_K(h(t)) = \sum_{w\in W}(\omega_w-2\pi)\dot h_w = \sum_{w\in W}\kappa_w(t)\,m\bigl(h_w(t)\bigr) \ge m(H_{\max})\sum_{w\in W} y_w(t).
\]
Integrating from $0$ to $\tau$ and using $H_K(P^2)\ge H_K(h(\tau))$, we obtain~\eqref{eq:stab-bound}.
\end{proof}
\space
\section{Metric surgeries and coarse transport paths}\label{sec:surgery}

Let $K\in\{0,-1\}$. We remove cone points from the interiors and edges of a coarse triangulation and then connect nearby coarse metrics by paths.

\subsection{Smooth \texorpdfstring{$\CAT(0)$}{CAT(0)} approximation and coarse triangulations}\label{sec:surgery-triang}

\begin{lemma}\label{lem:smooth-cat0}
Let $(S_g,d)$ ($g\ge 2$) be a closed $\CAT(0)$ surface. Then there exists a sequence of smooth Riemannian metrics $d_k$ on $S_g$ of Gaussian curvature at most $0$ everywhere converging uniformly to $d$ on $S_g\times S_g$.
\end{lemma}

\begin{proof}
By~\cite[Corollary~2.21]{FS19} (from~\cite[Chapter~III, Theorem~10]{AZ67}), there exist flat cone-metrics $d_n$ with finitely many cone points $p_1,\dots,p_N$ of angles $\Theta_i=2\pi+A^*_i>2\pi$ ($\alpha_i:=\Theta_i/(2\pi)>1$) converging uniformly to $d$. Fix $d_n$ and choose $r_0\in(0,\frac{1}{4}\min(\min_{i\neq j}d_n(p_i,p_j),\sysess(d_n)))$, so the closed disks $B_i:=\overline{B}_{d_n}(p_i,r_0)$ are pairwise disjoint and each $B_i$ is isometric to $([0,r_0]\times S^1,d\rho^2+(\alpha_i\rho)^2\,d\theta^2)$. Fix a smooth non-decreasing cutoff $\chi\in C^\infty([0,\infty))$ with $\chi\equiv 0$ on $[0,1/4]$, $\chi\equiv 1$ on $[1,\infty)$, and $\chi'\ge 0$. For any $\delta\in(0,r_0/3)$, define
\[
f'_\delta(r) := 1 + (\alpha_i-1)\chi(r/\delta),
\qquad
f_\delta(r) := \int_0^r f'_\delta(s)\,ds \qquad (r\ge 0).
\]
On $[0,\delta/4]$ we have $f_\delta(r)=r$, so $dr^2+f_\delta(r)^2\,d\theta^2$ is smooth Euclidean at $r=0$. Everywhere on $[0,\infty)$, $f''_\delta(r)=((\alpha_i-1)/\delta)\chi'(r/\delta)\ge 0$, so the Gaussian curvature is $K(r)=-f''_\delta(r)/f_\delta(r)\le 0$. For all $r\ge\delta$, we have $f_\delta(r)=\alpha_i r-c_\delta=\alpha_i(r-c_\delta/\alpha_i)$, where $c_\delta:=(\alpha_i-1)\int_0^\delta(1-\chi(s/\delta))\,ds\in(0,(\alpha_i-1)\delta)$. Setting $\rho:=r-c_\delta/\alpha_i$ identifies $([\delta,r_0+c_\delta/\alpha_i]\times S^1,dr^2+f_\delta(r)^2\,d\theta^2)$ isometrically with $([\delta-c_\delta/\alpha_i,r_0]\times S^1,d\rho^2+(\alpha_i\rho)^2\,d\theta^2)$, where $\delta-c_\delta/\alpha_i>\delta/\alpha_i>0$.

Replacing each $B_i$ by $([0,r_0+c_\delta/\alpha_i]\times S^1,dr^2+f_\delta(r)^2\,d\theta^2)$ and gluing smoothly along $\partial B_i$ to $(S_g\setminus\bigcup B_i,d_n)$, we obtain a smooth metric $d_{n,\delta}$ of Gaussian curvature at most $0$ with total curvature $-2\pi(\alpha_i-1)=-A^*_i$ on each smoothed disk. Define a smooth radial diffeomorphism $\Phi_\delta$ to be the identity outside $\bigcup B_{d_n}(p_i,\delta)$ (matching $r=\rho+c_\delta/\alpha_i$ on $[\delta,r_0]$) and on $[0,\delta]\to[0,R_i]$ a smooth radial diffeomorphism that is strictly increasing, linear near $0$, and agrees with $\rho+c_\delta/\alpha_i$ to all orders at $\rho=\delta$, where $R_i:=\delta+c_\delta/\alpha_i\in(\delta,2\delta)$ since $c_\delta/\alpha_i<\delta$. Then $\Phi_\delta^*d_{n,\delta}$ is a smooth Riemannian metric on $S_g$, $\Phi_\delta(B_{d_n}(p_i,\delta))=B_{d_{n,\delta}}(p_i,R_i)$, and the choice $\delta<r_0/3$ ensures
\[
2R_i = 2\delta + \frac{2c_\delta}{\alpha_i} = \left(2\delta+\frac{c_\delta}{\alpha_i}\right)+\frac{c_\delta}{\alpha_i} < 3\delta + \frac{c_\delta}{\alpha_i} < r_0 + \frac{c_\delta}{\alpha_i}.
\]
Any subarc of a $d_{n,\delta}$-shortest path between its first and last visits to $B_{d_{n,\delta}}(p_i,R_i)$ therefore has length at most $2R_i<4\delta$ and stays strictly inside $\Phi_\delta(B_i)$; symmetrically, any $d_n$-shortest path between first and last visits to $B_{d_n}(p_i,\delta)$ has length at most $2\delta<r_0$ and stays inside $B_i$. Replacing each such subarc (at most $N$ disks) by two radial segments to $p_i$ and applying $\Phi_\delta$ (or $\Phi_\delta^{-1}$), which is an isometry outside $\bigcup B_{d_n}(p_i,\delta)$, gives $\|\Phi_\delta^*d_{n,\delta}-d_n\|_\infty\le 4N\delta\to 0$ as $\delta\downarrow 0$. A diagonal sequence $d_{n,\delta_n}$ converges uniformly to $d$.
\end{proof}

For $K=-1$, the smooth approximation theorem~\cite[Theorem~4.2]{Lab22} (proved using~\cite[Theorem~5.9 and Proposition~5.16]{Lab22}) provides smooth Riemannian metrics of sectional curvature strictly less than $-1$ converging uniformly to any closed $\CAT(-1)$ surface $(S_g,d)$.

\begin{proposition}\label{prop:triang}
Let $(S_g,d)$ ($g\ge 2$, $K\in\{0,-1\}$) be a closed $\CAT(K)$ surface with essential systole $\sysess(d)>0$. Given any $x_0\in S_g$, $\Delta\in(0,\min(1/4,\frac{1}{4}\sysess(d)))$, and $\delta\in(0,1/4)$, there exists a geodesic triangulation $\mathcal{T}$ of $(S_g,d)$ such that:
\begin{enumerate}[label=(\arabic*)]
\item $x_0\in V(\mathcal{T})$;
\item every edge $e\in E(\mathcal{T})$ has $l_e(d)\le\Delta$ and $\mu_d(\Int(e))=0$;
\item every triangle $T\in\mathcal{T}$ has $\diam(T,d)\le 2\Delta$, all three corner angles in $[19.5^\circ,134.5^\circ]\subset(0,\pi)$, and interior curvature excess $A^*(T,d):=\mu_d(\Int(T))<\delta$.
\end{enumerate}
\end{proposition}

\begin{proof}
Set $\eta_0:=\min(10^{-8},\delta/4)$, $S_{\mathrm{big}}:=\{p\in S_g:A^*_p(d)\ge\eta_0\}$ (finite because $\mu_d(S_g)\le 4\pi(g-1)<\infty$), and $S_{\mathrm{fix}}:=S_{\mathrm{big}}\cup\{x_0\}$. Decompose $\mu_d=\sum_{p\in S_{\mathrm{big}}}A^*_p(d)\delta_p+\mu'_d$, where $\mu'_d$ has no atoms of mass at least $\eta_0$. Since $|\cdot|_d$ is a finite atomless Borel measure on compact $S_g$, compactness provides $r_1>0$ such that simultaneously
\[
\sup_{x\in S_g}\mu'_d\bigl(B_d(x,3r_1)\bigr) < 2\eta_0,
\qquad
\sup_{x\in S_g}\bigl|B_d(x,3r_1)\bigr|_d < \eta_0.
\]
Choose $r\in(0,\min(r_1,\Delta/4,d_{\mathrm{sep}}))$, where $d_{\mathrm{sep}}:=\min(10^{-3},\frac{1}{20}\sysess(d),\frac{1}{10}\min_{a\neq b\in S_{\mathrm{fix}}}d(a,b))$.

\emph{Step 1 (Ring net and smooth Delaunay transfer).} Around each $p\in S_{\mathrm{fix}}$, choose a ring $R_p\subset S_d(p,r)$ of $m_p:=\lfloor\Theta_p\rfloor\ge 6$ points with sector angles $\Theta_p/m_p\in[57^\circ,67^\circ]$, and extend greedily outside $\bigcup B_d(p,1.60r)$ to a maximal $0.90r$-separated $r$-dense net $V_0\subset S_g$. Let $d_0$ be a smooth approximation of curvature at most $K$ from Lemma~\ref{lem:smooth-cat0} ($K=0$) or~\cite[Theorem~4.2]{Lab22} ($K=-1$) with $\|d_0-d\|_\infty<10^{-10}r$. By Cartan--Hadamard, $(S_g,d_0)$ has no conjugate points and injectivity radius $\frac{1}{2}\sysess(d_0)>4r$, so every $3r$-ball is uniquely geodesic, Voronoi cells are star-shaped, and any two geodesic circles of radius at most $1.01r$ intersect in at most two points, because $\phi(x):=d_0(x,c')$ on $S_{d_0}(c,R)$ has critical points only along the unique geodesic line through $c$ and $c'$. Thus $(S_g,d_0)$ admits an embedded geodesic Delaunay triangulation $\mathcal{T}_{\mathrm{Del}}$ on $V_0$ with all circumradii at most $1.01r$, where each $p\in S_{\mathrm{fix}}$ has Delaunay star equal to its ring fan $R_p$ and no edge connects two points of $S_{\mathrm{fix}}$. We transfer $\mathcal{T}_{\mathrm{Del}}$ to $(S_g,d)$ to obtain an embedded geodesic triangulation $\mathcal{T}_0$ whose triangles have edge lengths in $[0.89r,2.02r]$, circumradius at most $1.01r$, $\mu_d(\Int\triangle)<2\eta_0$, $|\Int\triangle|_d<\eta_0$, and (since $r\le 10^{-3}$ keeps $\sinh(s)/s=1+O(10^{-6})$ and $\Area_{\Hy^2}(\triangle)<3\times 10^{-6}$) all corner angles in $[26^\circ,128^\circ]$, with movable vertex degrees at most $13$. If we perturb each $v_k\in V_0\setminus S_{\mathrm{fix}}$ inside $B_d(v_k,\rho)$ ($\rho:=0.005r$), all edge lengths stay in $[0.87r,2.04r]\subset(0,\Delta)$, all angles stay in $[19.5^\circ,134.5^\circ]$, and $A^*(T,d)<2\eta_0<\delta$.

\emph{Step 2 (Inductive placement avoiding $\mu_d(\Int(e))>0$).} If $K=-1$ and $d$ is hyperbolic, then $\mu_d=0$, so condition~(2) holds for every geodesic triangulation with edges of length at most $\Delta$, and $\mathcal{T}:=\mathcal{T}_0$ has all the required properties. We may therefore assume that $d$ is not hyperbolic when $K=-1$. Order $V_0\setminus S_{\mathrm{fix}}=\{v_1,\dots,v_M\}$. For each already-placed neighbor $w_j$ of $v_k$, set $[R_1,R_2]:=[d(w_j,v_k)-\rho,d(w_j,v_k)+\rho]\subset[0.86r,2.05r]$, $\delta_0:=0.05r$, and $B_j:=\{x\in B_d(v_k,\rho):\mu_d(\Int([w_j,x]))>0\}$. Let $\pi_{w_j}(y)$ denote the initial direction at $w_j$ of the unique shortest path $[w_j,y]$ for $y\in B_d(w_j,3r)\setminus\{w_j\}$. For any direction interval $I$ and radius $R\le 3r$, define the geodesic sector $S(I;R):=\{y\in B_d(w_j,R):\pi_{w_j}(y)\in I\}$ and the open annular sector $A_d(I^\circ;R_1,R_2):=\{y\in S_g:R_1<d(w_j,y)<R_2,\ \pi_{w_j}(y)\in I^\circ\}$, and let $E_{\mathrm{branch}}$ be the set of points $y\in A_d(I^\circ;R_1,R_2)$ whose shortest path $[w_j,y]$ shares its initial direction with a distinct shortest path $[w_j,y']$ that separates from $[w_j,y]$ before $y$. As in~\cite[Proposition~6.3]{PaperF}, the geodesic hull $\mathcal{K}=\bigcup_{x\in\overline{B}_d(v_k,\rho)}[w_j,x]$ stays at distance at least $0.54r$ from $S_{\mathrm{fix}}\setminus\{w_j\}$. Enclosing $\pi_{w_j}(\overline{B}_d(v_k,\rho))$ in a non-branching direction interval $I=[\theta_-,\theta_+]$ ($|I|<\pi$), take any $p'\in(S_{\mathrm{fix}}\setminus\{w_j\})\cap B_d(w_j,R_2+\delta_0)$ and $x\in\overline{B}_d(v_k,\rho)$. Since $R_2+\delta_0\le 2.10r<3r_1$ and distinct points of $S_{\mathrm{fix}}$ are separated by at least $10r$, the closed triangle $\overline{\triangle}=\overline{\triangle}_d(w_j,p',x)$ lies in $B_d(w_j,3r_1)$ with $\overline{\triangle}\setminus\{w_j,p'\}\subset B_d(w_j,3r_1)\setminus S_{\mathrm{fix}}$, so the $\CAT(K)$ Gauss--Bonnet comparison on $\triangle$ gives
\[
\widetilde\angle^{(K)}_d(w_j;p',x) \le \angle_d(w_j;p',x) + \mu_d\bigl(\overline{\triangle}\setminus\{w_j,p'\}\bigr) + |K|\,|\Int\triangle|_d < \angle_d(w_j;p',x) + 3\eta_0,
\]
where the area term for $K=-1$ is bounded by $\eta_0$ from the choice of $r_1$. Hence the sector $S(I;R_2+\delta_0)$ avoids $S_{\mathrm{fix}}\setminus\{w_j\}$ and satisfies $\mu_d(S(I;R_2+\delta_0)\setminus\{w_j\})<2\eta_0$. Let $S=\partial^+G$ be a Fuchsian convex surface realizing $(S_g,d)$ (\cite[Theorem~1.3]{FS19} for $K=0$, \cite[Theorem~1.4]{Lab22} and Proposition~\ref{prop:tot-geod}(3) for $K=-1$), and apply Proposition~\ref{prop:pushing} to the singleton $\{w_j\}$ to obtain polyhedral metrics $d_m$ on $S_g$ with $d_m\to d$ uniformly, $|\cdot|_{d_m}\rightharpoonup|\cdot|_d$, $\mu_{d_m}\rightharpoonup\mu_d$, and $\liminf_m A^*_{w_j}(d_m)\ge A^*_{w_j}(d)$. For small $\eps>0$, let $I_m(\eps)$ be the direction interval at $w_j$ in $d_m$ between the $d_m$-shortest paths to the points $a_\eps,b_\eps$ at distance $\eps$ along the boundary rays $\theta_\pm$. As $\angle_{d_m}\le\widetilde\angle^{(K)}_{d_m}$ in $\CAT(K)$ and $d_m\to d$ uniformly, we have $\limsup_m|I_m(\eps)|\le\widetilde\angle^{(K)}_d(w_j;a_\eps,b_\eps)$, while Portmanteau and $\liminf_m A^*_{w_j}(d_m)\ge A^*_{w_j}(d)$ bound $\limsup_m\mu_{d_m}(S_m(I_m(\eps);R_2+\delta_0/2)\setminus\{w_j\})<2\eta_0$. On $(S_g,d_m)$, each cone point $p\in S_m(I_m(\eps);s)\setminus\{w_j\}$ at distance $s_p$ opens a shadow of arc length at most $A^*_p(d_m)s_K(s-s_p)\le A^*_p(d_m)s_K(s)$ on $S_{d_m}(w_j,s)$, so passing to $m\to\infty$ and then letting $\eps\downarrow 0$ (where $\widetilde\angle^{(K)}_d(w_j;a_\eps,b_\eps)\to|I|$) gives
\[
\Area_d\bigl(A_d(I^\circ;R_1,R_2)\bigr) \le \int_{R_1}^{R_2}(|I|+2\eta_0)\,s_K(s)\,ds.
\]
Conversely, by $\CAT(K)$ comparison the polar map $\Psi(y)=(d(w_j,y),\pi_{w_j}(y))$ into $((R_1,R_2)\times I^\circ,ds^2+s_K(s)^2\,d\theta^2)$ is $1$-Lipschitz and maps $A_d\setminus E_{\mathrm{branch}}$ onto a full-measure set, so $\Area_d(A_d\setminus E_{\mathrm{branch}})\ge\int_{R_1}^{R_2}|I|\,s_K(s)\,ds$. Subtracting, we obtain $|A_d\cap E_{\mathrm{branch}}|_d\le 2\eta_0(2\rho)s_K(2.05r)<9\eta_0\rho r$. Outside $E_{\mathrm{branch}}$, distinct directions have disjoint open geodesics, so at most countably many carry positive $\mu_d$-mass (total $2$-dimensional measure $0$). Over at most $13$ neighbors, we therefore have $\sum|B_j|_d\le 117\eta_0\rho r$, while $|B_d(v_k,\rho)|_d\ge\Area_{M_K}(B_{M_K}(0,\rho))\ge\pi\rho^2>3\rho^2$, so $(\sum|B_j|_d)/|B_d(v_k,\rho)|_d\le 7800\eta_0<10^{-4}<1$. A valid point $v'_k\in B_d(v_k,\rho)\setminus\bigcup B_j$ therefore exists.
\end{proof}

\subsection{Clearing interior cone points in \texorpdfstring{$\E^2$}{E\^2} and \texorpdfstring{$\Hy^2$}{H\^2}}\label{sec:surgery-boom}
We consider a $\CAT(K)$ triangle $(T,d)$ ($K\in\{0,-1\}$) with smooth boundary edges $e_1=[A_2,A_3]$, $e_2=[A_3,A_1]$, $e_3=[A_1,A_2]$ of lengths $l_m\le\Delta$, $\diam(T,d)\le 2\Delta$, and a finite nonempty set $V_{\mathrm{int}}(T)$ of interior cone points.

\begin{lemma}\label{lem:two-leg}
For every $v\in\Int(T)$ and $m\in\{1,2,3\}$, $(v,A_m)\subset\Int(T)$ and $d(v,A_m)<\Delta$. Moreover, if $v\in\argmin_{u\in V_{\mathrm{int}}(T)}\dist_d(u,\partial T)$ achieves $h:=\dist_d(v,e_1)=d(v,q)$ at $q\in e_1$, then the open shortest paths $(v,A_2)$ and $(v,A_3)$ contain no point of $V_{\mathrm{int}}(T)$, the three shortest paths $[v,A_m]$ are pairwise disjoint except at $v$, and all three sector angles $\phi_1,\phi_2,\phi_3$ at $v$ lie in $(0,\pi)$.
\end{lemma}

\begin{proof}
Strict convexity of metric balls in $\E^2$ and $\Hy^2$ gives $(v,A_m)\subset\Int(T)$ and $d(v,A_m)<\Delta$. For the second statement, if $q=A_2$, then $\dist_d(p,e_1)\le d(p,A_2)<d(v,A_2)=h$ along $(v,A_2)$. If $q\in(A_2,A_3]$, minimality gives $\angle_d(v,q,A_2)\ge\pi/2$, so in the $\E^2$ or $\Hy^2$ comparison triangle $\bar\triangle(\bar v,\bar q,\bar A_2)$ (sides $h,b,c<\Delta$) we have $\bar\angle(\bar q)\ge\pi/2$ and hence $\bar\alpha:=\bar\angle(\bar v,\bar A_2,\bar q)\in(0,\pi/2)$. We drop the perpendicular from $\bar p(t)\in(\bar A_2,\bar v)$ ($t\in(0,c)$) to the line $\bar A_2\bar q$, obtaining foot distance $s(t)$ and altitude $f(t)$ given by $s(t)=t\cos\bar\alpha$, $f(t)=t\sin\bar\alpha$ for $K=0$ and $\tanh s(t)=\tanh t\cos\bar\alpha$, $\sinh f(t)=\sinh t\sin\bar\alpha$ for $K=-1$. Both are strictly increasing with $0<f(t)<f(c)\le h$. If $s(t)\le b$, then $d(\bar p(t),\bar q'(t))=f(t)<h$. If $s(t)>b$, then $0<s(t)-b<s(c)-b$, so the Euclidean ($f(t)^2+(s(t)-b)^2<f(c)^2+(s(c)-b)^2=h^2$) or hyperbolic ($\cosh f(t)\cosh(s(t)-b)<\cosh f(c)\cosh(s(c)-b)=\cosh h$) Pythagorean theorem gives $d(\bar p(t),\bar q)<h$. By $\CAT(K)$ comparison, $\dist_d(p,e_1)<h$, so $(v,A_2)$ (and symmetrically $(v,A_3)$) avoids $V_{\mathrm{int}}(T)$. Because $(v,A_2)$ and $(v,A_3)$ contain no interior cone points, the three shortest paths $[v,A_m]$ cannot share initial segments and branch, so they are pairwise disjoint except at $v$. The paths $[v,A_m]$ therefore partition $T$ into three sector subdisks $T_m$, which are globally $\CAT(K)$ because $K\le 0$; having $\phi_m\ge\pi$ would make $[A_{m+1},v]\cup[v,A_{m-1}]$ a second local geodesic in $T_m$ joining $A_{m+1}$ to $A_{m-1}$, contradicting $\CAT(K)$ uniqueness.
\end{proof}

Given three disjoint smooth spokes $[v,w_1],[v,w_2],[v,w_3]$ of lengths $x_1,x_2,x_3$ meeting at an interior cone point $v$ with sector angles $\phi_m\in(0,\pi)$ (indices modulo~$3$, $\phi_m$ between spokes $m+1$ and $m-1$), let $\triangle_m(0)$ be the $\E^2$ or $\Hy^2$ triangle with sides $x_{m+1},x_{m-1}$ and included angle $\phi_m$ (third side $c_m$), and for $t\ge 0$ let $\triangle_m(t)$ be the triangle on the same base $c_m$ with sides $x_{m+1}+t,x_{m-1}+t$ and opposite angles $\beta_m(t),\alpha_m(t),\phi'_m(t)$; the \emph{boomerang} $B_m(t):=\triangle_m(t)\setminus\Int(\triangle_m(0))$ is the non-convex quadrilateral glued into the slit along the spokes so that its inner edges cancel the old cone angle at $v$ and its outer edges meet at a new apex $v'(t)$ of cone angle $\theta_{v'}(t)=\sum_m\phi'_m(t)$.

\begin{theorem}\label{thm:boomerang}
Let $(S_g,d_0)$ ($d_0\in D_{sc}(V_0)$, $K\in\{0,-1\}$) be triangulated by a geodesic triangulation $\mathcal{T}$ with $V(\mathcal{T})\subseteq V_0$, smooth edges of length $l_e\le\Delta<1/4$, and $A^*(T,d_0)<1/4$ on every $T\in\mathcal{T}$. At each step $s$, select $v_s\in\argmin_{V_{\mathrm{int}}(T_{s-1})}\dist(\cdot,\partial T)$, label its nearest boundary edge $e_1=[A_2,A_3]$ with opposite corner $A_1$, let $w_1$ be the first vertex of $V_{\mathrm{int}}(T_{s-1})\cup\{A_1\}$ encountered along $(v_s,A_1]$, and set $w_2:=A_2$ and $w_3:=A_3$. Sequentially inflating the three $\E^2$ or $\Hy^2$ boomerangs $B_1(t),B_2(t),B_3(t)$ along $[v_s,w_1],[v_s,w_2],[v_s,w_3]$ until $\theta_{v'_s}(\tau_s)=2\pi$ produces a piecewise real-analytic path $d_t$ from $d_0$ to the coarse metric $\bar d_0\in D_{sc}(V(\mathcal{T}),\mathcal{T})$ such that:
\begin{enumerate}[label=(\arabic*)]
\item Each step satisfies the boomerang differential equations $s_K(x_{m+1}+t)\dot\alpha_m=s_K(x_{m-1}+t)\dot\beta_m=\tan(\phi'_m/2)$, $\dot\phi'_m=-c_K(x_{m+1}+t)\dot\alpha_m-c_K(x_{m-1}+t)\dot\beta_m$, $s_K(x_m+t)\dot\Theta_{w_m}=\tan(\phi'_{m+1}/2)+\tan(\phi'_{m-1}/2)$, $-\dot\theta_{v'}=\sum_m c_K(x_m+t)\dot\Theta_{w_m}$, strict excess monotonicity
\[
\frac{d}{dt}A^*(T_t) \le \bigl(1-c_K(x_1+t)\bigr)\dot\Theta_{w_1} - c_K(x_2+t)\dot\Theta_{w_2} - c_K(x_3+t)\dot\Theta_{w_3} < 0,
\]
the uniform spoke bound $x_m^{(s)}+t<1.1\Delta$, $\phi'_m(t)\in(0,\pi)$, and $\diam(T_t)\le 2\Delta$.
\item The integrated spoke variations and durations satisfy
\begin{equation}\label{eq:boom-int}
\sum_{s=1}^k\int_0^{\tau_s}\sum_{m=1}^3 s_K\bigl(x_m^{(s)}+t\bigr)\dot\Theta_{w_m^{(s)}}(t)\,dt < 2s_K(2\Delta)\,A^*(T,d_0),
\qquad
\sum_{s=1}^k\tau_s < \frac{1}{3\sqrt{3}}\,s_K(2\Delta)\,A^*(T,d_0).
\end{equation}
\item Along every open step, $\dot\ell_e(t)\ge 0$ for all $e\in E(\mathcal{T}_h)$. Consequently, for any transport by Lemmas~\ref{lem:flat-del}--\ref{lem:cont} with coarse vertex heights in $[h_{\min,0},H_{\max}]$ (setting $M_\tau:=H_{\max}^2+\frac{17}{4}\Delta^2$ for $K=0$), the forward transport ($d_0\to\bar d_0$) satisfies
\begin{align}
H_0(\bar d_0,\bar h_0) - H_0(d_0,h_0) &\le \frac{2\bigl((2+3\pi)\sqrt{M_\tau}+2\Delta\bigr)}{h_{\min,0}}\,(2\Delta)\,A^*(S_g,d_0), \label{eq:boom-fwd-0}\\
H_{-1}(\bar d_0,\bar h_0) - H_{-1}(d_0,h_0) &\le \frac{2(2+2\Delta+3\pi)}{\sin h_{\min,0}}\,\sinh(2\Delta)\,A^*(S_g,d_0). \label{eq:boom-fwd-1}
\end{align}
For the reverse transport ($\bar d_0\to d_0$), at each flat-vertex insertion point $d_{\tau_s}\in D_c(V)$ we have $d_{\tau_s}\in D_{sc}(V\setminus\{v'_s\})$; Lemma~\ref{lem:obs-rem}(1) first moves $h\in\mathcal{H}_K(d_{\tau_s},V\setminus\{v'_s\})$ into $\Int\mathcal{H}_K(d_{\tau_s},V\setminus\{v'_s\})$ without raising heights or $H_K$, Lemma~\ref{lem:eta-chip} then produces $h'\in\Int\mathcal{H}_K(d_{\tau_s},V)$, Lemma~\ref{lem:obs-rem}(2) steps off $d_{\tau_s}\in D_c(V)$ into $D_{sc}(V)$, and on every open reverse step $dH_K/d(-t)=-\sum\psi_e\dot\ell_e\le 0$. Lemma~\ref{lem:cont} therefore applies with $\Phi\equiv 0$ and gives $H_K(d_0,h'_0)-H_K(\bar d_0,\bar h_0)\le\eps_{\mathrm{ins}}$ for arbitrarily small $\eps_{\mathrm{ins}}>0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Differentiating the Euclidean or hyperbolic cosine law on $\triangle_m(t)$ with fixed base $c_m$ gives the angular rates in~(1). By Jensen's inequality on $\sum\tan(\phi'_m/2)\ge 3\sqrt{3}$, writing $r(t):=r_{\max}(0)+t$ gives $-d\theta_{v'}/dr\ge 6\sqrt{3}\,c_K(r)/s_K(r)=6\sqrt{3}\,(d/dr)\ln s_K(r)$. Integrating up to $\tau_s$ with $A^*_{v_s}<1/4$, we obtain $s_K(r(t))\le e^{A^*_{v_s}/(6\sqrt{3})}s_K(r(0))<1.025s_K(\Delta)<s_K(1.1\Delta)$, so $x_m+t<1.1\Delta$ and $\phi'_m(t)\ge 2\pi-\phi_{m+1}(0)-\phi_{m-1}(0)>0$ on $[0,\tau_s]$. Every locally $\CAT(K)$ disk $(T_t,d_t)$ is globally $\CAT(K)$ because $K\le 0$, which closes the continuation argument and proves~(1). For~(2), dominance of the two boundary legs, $\sum_{m=1}^3 s_K(x_m+t)\dot\Theta_{w_m}<2(s_K(x_2+t)\dot\Theta_{w_2}+s_K(x_3+t)\dot\Theta_{w_3})$, bounds the integrand by twice the rate of change of the corner angles at $A_2$ and $A_3$. By Gauss--Bonnet on $T$, the total increase in the corner angles satisfies $\sum(\lambda_m^0-\lambda_m(T,d_0))=A^*(T,d_0)$ for $K=0$, and $\sum(\lambda_m^0-\lambda_m(T,d_0))=A^*(T,d_0)-(\Area_{\Hy^2}(T_0)-\Area_{\Hy^2}(T,d_0))<A^*(T,d_0)$ for $K=-1$, because $\frac{d}{dt}\Area_{\Hy^2}(B_1\cup B_2\cup B_3)=\sum(\cosh(x_m+t)-1)\dot\Theta_{w_m}>0$. We combine this with $x_m^{(s)}+t<1.1\Delta<2\Delta$ and $\sum\tan(\phi'_m/2)\ge 3\sqrt{3}$ to obtain~\eqref{eq:boom-int}.

For~(3), across each seam $\gamma'_m(t)$ of length less than $2\Delta$, the metric variation opens a normal wedge by the Killing rotation field around $w_m$ (zero shear), adding $+s_K(r_j)\sin(\gamma_j)\dot\Theta_{w_m}\ge 0$ per transverse crossing, $0$ at $w_m$, and $+\cos\delta_{\vec e}/\cos(\phi'_m/2)\in[1,1/\cos(\phi'_m/2)]$ per half-edge at the moving apex $v'_s(t)$. Using $1/\cos(\phi'_m/2)\le 1+\tan(\phi'_m/2)<2\sum_j\tan(\phi'_j/2)=\sum_{j=1}^3 s_K(x_j+t)\dot\Theta_{w_j}$ and $\Theta_{v'_s}<3\pi$, we apply Lemma~\ref{lem:perim}(2)--(3) on each seam and at $v'_s(t)$, and integrate over $[0,\tau_s]$ via~\eqref{eq:boom-int}; this gives~\eqref{eq:boom-fwd-0} and~\eqref{eq:boom-fwd-1}. In the reverse direction, $\dot\ell_e(t)\ge 0$ ensures $-\sum\psi_e\dot\ell_e(t)\le 0$, so Lemma~\ref{lem:cont} with $\Phi\equiv 0$ and the pre-step of Lemmas~\ref{lem:obs-rem}(1), \ref{lem:eta-chip}, and~\ref{lem:obs-rem}(2) at each insertion point gives the reverse bound.
\end{proof}

\subsection{Clearing cone points from coarse edges}\label{sec:surgery-clear}

\begin{proposition}\label{prop:edge-clear}
Let $\mathcal{T}$ be a fixed coarse triangulation from Proposition~\ref{prop:triang} with $E:=|E(\mathcal{T})|$ edges of length at most $0.95\Delta$ ($\Delta<1/8$), realized on $d_0\in D_{sc}(V_0)$ with all corner angles at least $19^\circ$ ($>0.33\,\mathrm{rad}$), such that $A^*_{\mathrm{edge}}:=\sum_{e\in E(\mathcal{T})}\sum_{p\in\Int(e)}A^*_p(d_0)$ satisfies $E A^*_{\mathrm{edge}}<\min(1/16,1/(2\Delta))$ and $\frac{1}{2}s_K(2\Delta)E A^*_{\mathrm{edge}}<0.05\Delta$. Then there is a finite sequence of piecewise-$C^1$ boomerang deformations from $d_0$ to a cleared metric $d_0^{\mathrm{cl}}\in D_{sc}(V_0^{\mathrm{cl}})$ ($V(\mathcal{T})\subseteq V_0^{\mathrm{cl}}$) such that:
\begin{enumerate}[label=(\arabic*)]
\item Every edge $e\in E(\mathcal{T})$ is smooth (cone-free in its interior) in $d_0^{\mathrm{cl}}$, with
\[
\bigl|l_e(d_0^{\mathrm{cl}})-l_e(d_0)\bigr| \le \frac{1}{2}s_K(2\Delta)E A^*_{\mathrm{edge}},
\]
$A^*(T,d_0^{\mathrm{cl}})\le A^*(T,d_0)+E A^*_{\mathrm{edge}}$, and $\diam(T,d_0^{\mathrm{cl}})\le 2\Delta+s_K(2\Delta)E A^*_{\mathrm{edge}}$. In particular, $l_e(d_0^{\mathrm{cl}})\le\Delta$ for every $e\in E(\mathcal{T})$.
\item Every open step stays in $D_{sc}$, with flat-vertex deletion by Lemma~\ref{lem:flat-del} and reverse flat-vertex insertion by Lemma~\ref{lem:eta-chip} at the endpoint of each Phase~$2$. For transport in either direction ($d_0\to d_0^{\mathrm{cl}}$ or $d_0^{\mathrm{cl}}\to d_0$) with coarse heights in $[h_{\min,0},H_{\max}]$, we have $M_\tau\le 2H_{\max}^2+9\Delta^2+1$ uniformly ($K=0$, Lemma~\ref{lem:cone-edge-max}(2)), $\|\nabla u\|\le u<1$ ($K=-1$, Lemma~\ref{lem:grad-harnack}(2)), and
\begin{equation}\label{eq:edge-clear-HK}
H_K(\text{target}) - H_K(\text{source}) \le C(h_{\min,0},H_{\max})\,s_K(2\Delta)E A^*_{\mathrm{edge}} + \eps_{\mathrm{ins}}.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Order $E(\mathcal{T})=\{e_1,\dots,e_E\}$ and clear cone points $p_1,\dots,p_r\in\Int(e_j)$ from left to right along $[A_a,A_b]$. On $\triangle(A_a,p_\ell,A_c^+)$ inside the adjacent triangle $T^+$, $\CAT(K)$ comparison ($K\le 0$) gives
\[
\phi_{13} = \angle_{T^+}(A_c^+,p_\ell,A_a) \le \bar\angle(p_\ell) = \pi - \Area_{M_K}(\bar\triangle) - \bar\angle(A_a) - \bar\angle(A_c^+) < \pi - \lambda_{\min} < \pi - 0.3,
\]
and symmetrically $\phi_{32}<\pi-0.3$. Since $\phi_{13}+\phi_{32}=\pi+\alpha^+\ge\pi$, both $\phi_{13},\phi_{32}$ lie in $(0.3,\pi-0.3)$, and likewise $\phi_{24},\phi_{41}\in(0.3,\pi-0.3)$ on $T^-$. Therefore $[p_\ell,A_c^\pm]$ enters $\Int(T^\pm)$ transversely up to a first cone point $w_3$ or $w_4$ avoiding all previously cleared edges $e_{j'}$ ($j'<j$). The first cone point $w_3$ or $w_4$ may lie on a later uncleared edge $e_{j'}$ ($j'>j$), whose interior cone points have interior angle greater than $\pi$ inside $T^\pm$; any excess deposited there enters the term $\Delta\Theta_{\mathrm{later}}$ below.

If $\alpha^+,\alpha^->0$, run \emph{Phase 1}: a symmetric $4$-spoke boomerang along $r_1,r_3,r_2,r_4$ until one side reaches angle $\pi$ at $t_*$, governed by the identity
\[
s_K(r_1+t)\dot\Theta_{A_a} + s_K(r_2+t)\dot\Theta_{p_{\ell+1}} = s_K(r_3+t)\dot\Theta_{w_3} + s_K(r_4+t)\dot\Theta_{w_4} = \sum_{k=1}^4\tan(\phi'_k/2).
\]
Then run \emph{Phase 2} (transverse detachment into $T^-$): attach the $\E^2$ or $\Hy^2$ triangle $\triangle_{\mathrm{out}}(s)$ on the fixed straight base $[A_a,p_{\ell+1}]$ of length $R_1+R_2$ with sides $R_1+s,R_2+s$ and apex angle $\phi'_{\mathrm{out}}(s)$ satisfying
\[
\cos^2\!\left(\frac{\phi'_{\mathrm{out}}(s)}{2}\right) = \frac{s_K(s)\,s_K(R_1+R_2+s)}{s_K(R_1+s)\,s_K(R_2+s)}.
\]
Under the reparameterization $s=\sigma^2$ ($\sigma\in[0,\sqrt{\tau_-}]$), the apex detaches transversely into $\Int(T^-)$ at finite nonzero speed $2\sigma/\cos(\phi'_{\mathrm{out}}/2)\to 2\sqrt{s_K(R_1)s_K(R_2)/s_K(R_1+R_2)}\in(0,\infty)$ with real-analytic angular rates down to $\sigma=0$, while the coarse edge $[A_a,p_{\ell+1}]$ stays stationary and smooth. Dominance over the three spokes bounds the cost of Phase~2 by $\Delta\Theta_{A_a}+\Delta\Theta_{w_4}$.

To bound the total excess linearly in $E$, observe that at step $\ell$ along $e_j$, Gauss--Bonnet on the inserted boomerangs in $K\le 0$ has non-positive area contribution ($0$ for $K=0$, $-\Delta\Area_{\Hy^2}<0$ for $K=-1$), so
\[
\Delta\Theta_{A_a}^{(\ell)} + \Delta\Theta_{w_3}^{(\ell)} + \Delta\Theta_{w_4}^{(\ell)} + \Delta\Theta_{p_{\ell+1}}^{(\ell)} \le X_\ell := A^{*,\mathrm{init}}_{p_\ell} + \Delta\Theta_{p_\ell}^{(\ell-1)}.
\]
Summing over $\ell=1,\dots,r$ telescopes $\sum_{\ell=1}^{r-1}\Delta\Theta_{p_{\ell+1}}^{(\ell)}$ and gives
\[
\sum_{\ell=1}^r\bigl(\Delta\Theta_{A_a}^{(\ell)}+\Delta\Theta_{w_3}^{(\ell)}+\Delta\Theta_{w_4}^{(\ell)}\bigr) + \Delta\Theta_{A_b}^{(r)} \le A^*_{\mathrm{edge},j}.
\]
Hence the total remaining excess $S_j$ on $\bigcup_{j'\ge j}\Int(e_{j'})$ satisfies $S_{j+1}=S_j-A^*_{\mathrm{edge},j}+\Delta\Theta_{\mathrm{later}}\le S_j$, so $A^*_{\mathrm{edge},j}\le S_j\le A^*_{\mathrm{edge}}$ for every $j$, and $\sum_{j=1}^E A^*_{\mathrm{edge},j}\le E A^*_{\mathrm{edge}}$. In particular, each change in edge length is at most $2t_*\le\frac{1}{2}s_K(2\Delta)(\Delta\Theta_{w_3}+\Delta\Theta_{w_4})$, summing over all steps to at most $\frac{1}{2}s_K(2\Delta)E A^*_{\mathrm{edge}}<0.05\Delta$ (keeping all $l_e\le\Delta$). Every edge carries excess at most $E A^*_{\mathrm{edge}}<1/(2\Delta)$, so Lemma~\ref{lem:cone-edge-max}(2) applies for $K=0$, and Lemmas~\ref{lem:cont} and~\ref{lem:perim} give~\eqref{eq:edge-clear-HK}.
\end{proof}

\subsection{Paths between nearby coarse metrics}\label{sec:surgery-coarse}

\begin{lemma}\label{lem:h2-shrink}
For any non-degenerate hyperbolic triangle with side lengths $a,b,c>0$ and opposite angles $A,B,C$, scaling $(a(\lambda),b(\lambda),c(\lambda))=(e^\lambda a,e^\lambda b,e^\lambda c)$ strictly decreases all three angles ($dA/d\lambda,dB/d\lambda,dC/d\lambda<0$ at $\lambda=0$). Equivalently, uniform shrinking $\ell_e\mapsto e^{-\lambda}\ell_e$ ($\lambda>0$) strictly increases every angle of every hyperbolic triangle.
\end{lemma}

\begin{proof}
We differentiate $\cosh a=\cosh b\cosh c-\sinh b\sinh c\cos A$ at $(\dot a,\dot b,\dot c)=(a,b,c)$ and substitute $\sinh b\cosh c-\cosh b\sinh c\cos A=\sinh a\cos C$ and $\cosh b\sinh c-\sinh b\cosh c\cos A=\sinh a\cos B$ to obtain $\sinh b\sinh c\sin A\,\dot A=\sinh a\,(a-b\cos C-c\cos B)$. Drop the hyperbolic altitude $h>0$ from $A$ to the geodesic $BC$, dividing $BC$ into signed arcs $x_B,x_C\in\R$ with $x_B+x_C=a>0$. Hyperbolic Napier's rules ($\cosh b=\cosh h\cosh x_C$, $\cos C=\tanh x_C/\tanh b$, and symmetrically for $c,B$) give $a-b\cos C-c\cos B=\Phi_h(x_C)+\Phi_h(x_B)$, where $\Phi_h(x):=x-(r(x)/\tanh r(x))\tanh x$ and $r(x):=\arccosh(\cosh h\cosh x)\ge h>0$. The function $\Phi_h$ is odd ($\Phi_h(0)=0$), and for $x>0$ (using $r'(x)=\tanh x/\tanh r$ and $\sech^2 x=1-\tanh^2 x$),
\[
\Phi_h'(x) = \left(1-\frac{r}{\tanh r}\right)\left(1-\frac{\tanh^2 x}{\tanh^2 r}\right) < 0,
\]
because $r>\tanh r>0$ and $r>x\ge 0$ implies $\tanh r>\tanh x$. Thus $\Phi_h$ is odd and strictly decreasing on $\R$. Since $x_B+x_C=a>0$, we obtain $\Phi_h(x_B)+\Phi_h(x_C)<0$, hence $\dot A<0$ (and symmetrically $\dot B,\dot C<0$).
\end{proof}

\begin{proposition}\label{prop:coarse}
Let $\mathcal{T}$ be a fixed coarse triangulation from Proposition~\ref{prop:triang} with limit coarse metric $\bar d\in D_c(V(\mathcal{T}),\mathcal{T})$, and fix $0<h_{\min,0}<H_{\max}$ ($H_{\max}<\pi/2$ for $K=-1$). Then there exist $\sigma_0>0$ and $C_{\mathrm{co}}>0$ depending only on $(\bar d,\mathcal{T},h_{\min,0},H_{\max})$ such that for any $\bar d_1,\bar d_2\in D_{sc}(V(\mathcal{T}),\mathcal{T})$ with $\sigma:=\|\vec l_{\mathcal{T}}(\bar d_1)-\vec l_{\mathcal{T}}(\bar d_2)\|_\infty$ and $\|\vec l_{\mathcal{T}}(\bar d_i)-\vec l_{\mathcal{T}}(\bar d)\|_\infty<\sigma_0$, and any $\bar h_2\in\mathcal{H}_K(\bar d_2,V(\mathcal{T}))\cap[h_{\min,0},H_{\max}]^{V(\mathcal{T})}$, there exists $\bar h_{12}\in\mathcal{H}_K(\bar d_1,V(\mathcal{T}))$ such that:
\begin{enumerate}[label=(\arabic*)]
\item $h_{\min,0}\le\bar h_{12,v}\le\bar h_{2,v}\le H_{\max}$ for all $v\in V(\mathcal{T})$;
\item $H_K(\bar d_1,\bar h_{12})\le H_K(\bar d_2,\bar h_2)+C_{\mathrm{co}}\sigma$.
\end{enumerate}
\end{proposition}

\begin{proof}
For $K=-1$, the argument mirrors~\cite[Proposition~7.7]{PaperF}, using uniform shrinking $\lambda*\tilde d:=(e^{-\lambda}l_e(\tilde d))$ ($\lambda\ge 0$) from Lemma~\ref{lem:h2-shrink}. On a small compact ball $U_0=\overline{B_{\ell_\infty}(\bar d,\sigma_1)}$, we have $(d/d\lambda)|_0\Theta_A(\lambda*\tilde d)\ge c_*>0$ and $\|\nabla_{\vec l}\Theta_A\|_1\le L_*$. We set $\Lambda:=(2L_*/c_*)\sigma$ and follow the three-segment path $\bar d_2\to\Lambda*\bar d_2\to\Lambda*\bar d_1\to\bar d_1$, which keeps $\Theta_A>2\pi$ along the entire path and has total $\ell_\infty$-length at most $C_1\sigma$. Over the compact set $\mathcal{K}=\{(\tilde d,h):\tilde d\in U_0\cap D_c,\ h\in[h_{\min,0},H_{\max}]^V\}$, let $D_{\max}:=\max_{\tilde d\in U_0\cap D_c}\diam(S_g,\tilde d)$. Every compatible edge has length at most $2\arccosh(e^{D_{\max}})$ by Lemma~\ref{lem:grad-harnack}(2), so only finitely many compatible triangulations arise; $\sum\psi_e$ is uniformly bounded by Lemma~\ref{lem:perim}(3), and by Lemma~\ref{lem:cont} we complete the transport with increase at most $C_1 C_2\sigma$.

For $K=0$, partition $V(\mathcal{T})$ into $S_0:=\{i\in V(\mathcal{T}):\Theta_i(\bar d)=2\pi\}$ and $S_+:=\{j\in V(\mathcal{T}):\Theta_j(\bar d)>2\pi\}$. If $S_0=\emptyset$, then $\bar d\in D_{sc}(V(\mathcal{T}),\mathcal{T})$ is strictly interior; for small $\sigma_0>0$, linear interpolation $\vec l_{\mathcal{T}}(d_s)=(1-s)\vec l_{\mathcal{T}}(\bar d_2)+s\vec l_{\mathcal{T}}(\bar d_1)$ stays in $D_{sc}(V(\mathcal{T}),\mathcal{T})$ of length $\sigma$, and Lemma~\ref{lem:cont} gives the claim.

Assume now that $S_0\neq\emptyset$. By Gauss--Bonnet, $\sum_{v\in V(\mathcal{T})}(\Theta_v(\bar d)-2\pi)=4\pi(g-1)>0$, so $S_+\neq\emptyset$ and $c_+:=\min_{j\in S_+}(\Theta_j(\bar d)-2\pi)>0$. We now construct a three-segment discrete Yamabe path.

\emph{Step A (Intrinsic Euclidean Delaunay refinement).} Let $\mathcal{C}_{\mathrm{Del}}(\bar d)$ be the unique intrinsic Euclidean Delaunay cellulation of $(S_g,\bar d)$ on $V(\mathcal{T})$~\cite{BPS15,GLSW18}, equivalently $\mathcal{R}(P(\bar d,V(\mathcal{T}),\mathbf{1}))$ obtained from Proposition~\ref{prop:convex-finite}(2) at constant heights $\tau\equiv 1$, where $\|w_i-\omega\|^2=t_0^2-1$ makes $\omega$ the Euclidean circumcenter. Its $2$-cells are compact Euclidean polygons that are cyclic and convex. Choose a fixed triangulation $\mathcal{T}'$ of $(S_g,\bar d)$ refining $\mathcal{C}_{\mathrm{Del}}(\bar d)$ without adding vertices. Every edge $e\in E(\mathcal{T}')$ satisfies $\cot\gamma_{k,e}+\cot\gamma_{l,e}\ge 0$, with strict positivity on every strict Delaunay edge $e\in E(\mathcal{C}_{\mathrm{Del}}(\bar d))$ and equality on added cocircular diagonals.

\emph{Step B (Local real-analytic transfer between $\mathcal{T}$ and $\mathcal{T}'$).} Every triangle of $\mathcal{T}'$ on $(S_g,\bar d)$ has strictly positive Euclidean area, and every open edge $\Int(e')$ ($e'\in E(\mathcal{T}')$) is a smooth geodesic segment disjoint from $V(\mathcal{T})$ (by the empty circumdisk property on $V(\mathcal{T})$) crossing a finite strip of triangles of $\mathcal{T}$ in $(\widetilde S_g,\tilde{\bar d})$. By developing each strip into $\R^2$, we express every $\ell_{e'}$ as a real-analytic function of $\vec l_{\mathcal{T}}$ on a small ball $U_0=\overline{B_{\ell_\infty}(\bar d,\sigma_1)}$ on which every triangle of $\mathcal{T}'$ stays non-degenerate with uniform Lipschitz transfer
\[
\bigl\|\vec\ell_{\mathcal{T}'}(\tilde d_1)-\vec\ell_{\mathcal{T}'}(\tilde d_2)\bigr\|_\infty \le C_{\mathrm{tr}}\,\bigl\|\vec l_{\mathcal{T}}(\tilde d_1)-\vec l_{\mathcal{T}}(\tilde d_2)\bigr\|_\infty \qquad (\forall\,\tilde d_1,\tilde d_2\in U_0).
\]

\emph{Step C (Rank of the cotangent Laplacian $L(\bar d)$).} Since $\mathcal{C}_{\mathrm{Del}}(\bar d)$ decomposes the connected surface $S_g$ into topological disks, its $1$-skeleton $G_+=(V(\mathcal{T}),E(\mathcal{C}_{\mathrm{Del}}(\bar d)))$ is a connected spanning subgraph on $V(\mathcal{T})$. Under discrete conformal scaling $\ell_{ij}(u):=e^{(u_i+u_j)/2}\ell_{ij}$ on $\mathcal{T}'$~\cite[Theorem~2.1]{Luo04}, the differential of the Euclidean cosine law on each triangle $\triangle(i,j,k)$ is $d\gamma_i=(\cot\gamma_j+\cot\gamma_k)(da/a)-\cot\gamma_k(db/b)-\cot\gamma_j(dc/c)$, so $\partial\gamma_i/\partial u_j=\frac{1}{2}\cot\gamma_k$ and $\partial\gamma_i/\partial u_i=-\frac{1}{2}(\cot\gamma_j+\cot\gamma_k)$. Summing over all triangles gives the symmetric Jacobian $L_{ij}:=\partial\Theta_i/\partial u_j$ with $L_{ij}=\frac{1}{2}\sum_{e=(ij)}(\cot\gamma_{k,e}+\cot\gamma_{l,e})\ge 0$ ($i\neq j$), $L_{ii}=-\sum_{j\neq i}L_{ij}$, and quadratic form
\[
x^T\bigl(-L(\bar d)\bigr)x = \frac{1}{2}\sum_{e=(ab)\in E(\mathcal{T}')}(\cot\gamma_{k,e}+\cot\gamma_{l,e})(x_a-x_b)^2 \ge 0,
\]
where loop edges contribute $0$. Since $\cot\gamma_{k,e}+\cot\gamma_{l,e}>0$ on every edge of the connected spanning graph $G_+$ and $0$ on cocircular diagonals, $\ker L(\bar d)=\R\cdot\mathbf{1}_{V(\mathcal{T})}$, so $L(\bar d)$ maps $\R^{V(\mathcal{T})}$ surjectively onto $\mathbf{1}_{V(\mathcal{T})}^\perp=\{y:\sum_v y_v=0\}$.

\emph{Step D (Three-segment discrete Yamabe path).} Define $y_*\in\mathbf{1}_{V(\mathcal{T})}^\perp$ by $y_{*,i}:=+1$ for $i\in S_0$ and $y_{*,j}:=-|S_0|/|S_+|$ for $j\in S_+$, and solve $L(\bar d)u_*=y_*$ with $u_*\in\mathbf{1}_{V(\mathcal{T})}^\perp$. Write $t*_{u_*}\tilde d$ for the $\mathcal{T}'$-metric with edge lengths $e^{t(u_{*,a}+u_{*,b})/2}\ell_{ab}(\tilde d)$. Choose a compact ball $U'_0=\overline{B_{\ell_\infty}(\vec\ell_{\mathcal{T}'}(\bar d),\sigma'_1)}\subset\R_{>0}^{E(\mathcal{T}')}$ so small that on $U'_0$: $(d/dt)|_0\Theta_i(t*_{u_*}\tilde d)\ge 1/2$ for all $i\in S_0$, $\Theta_j(\tilde d)\ge 2\pi+\frac{3}{4}c_+>2\pi$ for all $j\in S_+$, and $\|\nabla_{\vec\ell_{\mathcal{T}'}}\Theta_v(\tilde d)\|_1\le L'_*$ for all $v\in V(\mathcal{T})$. For $\bar d_1,\bar d_2\in D_{sc}(V(\mathcal{T}),\mathcal{T})$ with $\sigma':=\|\vec\ell_{\mathcal{T}'}(\bar d_1)-\vec\ell_{\mathcal{T}'}(\bar d_2)\|_\infty\le C_{\mathrm{tr}}\sigma$, set $t_*:=4L'_*\sigma'$ (with $\sigma_0$ small enough that $t_* *_{u_*}\bar d_i\in U'_0$ and $e^{t_*\|u_*\|_\infty}\le 5/4$). Define the piecewise-$C^\infty$ path $\gamma\colon[0,3]\to U'_0$ by $d_s:=(st_*)*_{u_*}\bar d_2$ for $s\in[0,1]$ (reaching $\bar d_2^+:=t_* *_{u_*}\bar d_2$), linear interpolation $\vec\ell_{\mathcal{T}'}(d_s):=(2-s)\vec\ell_{\mathcal{T}'}(\bar d_2^+)+(s-1)\vec\ell_{\mathcal{T}'}(\bar d_1^+)$ for $s\in[1,2]$ (to $\bar d_1^+:=t_* *_{u_*}\bar d_1$), and $d_s:=((3-s)t_*)*_{u_*}\bar d_1$ for $s\in[2,3]$.

For $j\in S_+$, $\Theta_j(d_s)\ge 2\pi+\frac{3}{4}c_+>2\pi$ everywhere on $U'_0$. For $i\in S_0$, $\Theta_i$ increases strictly on $[0,1]$ (so $\Theta_i(\bar d_2^+)>2\pi+2L'_*\sigma'$) and decreases strictly on $[2,3]$ (so $\Theta_i(d_s)\ge\Theta_i(\bar d_1)>2\pi$), while on $[1,2]$ we have $\|\vec\ell_{\mathcal{T}'}(d_s)-\vec\ell_{\mathcal{T}'}(\bar d_2^+)\|_\infty\le e^{t_*\|u_*\|_\infty}\sigma'\le\frac{5}{4}\sigma'$ and hence
\[
\Theta_i(d_s) \ge \Theta_i(\bar d_2^+) - \frac{5}{4}L'_*\sigma' > 2\pi + \frac{3}{4}L'_*\sigma' > 2\pi.
\]
Thus $\gamma([0,3])\subset U'_0\cap D_{sc}(V(\mathcal{T}),\mathcal{T}')$ has total $\ell_\infty$-length $O(\sigma')=O(\sigma)$. Over the compact set $\mathcal{K}=\{(\tilde d,h):\tilde d\in U'_0\cap D_c(V(\mathcal{T}),\mathcal{T}'),\ h\in\mathcal{H}_0(\tilde d)\cap[h_{\min,0},H_{\max}]^{V(\mathcal{T})}\}$, setting $D_{\max}:=\max_{\tilde d\in U'_0\cap D_c(V(\mathcal{T}),\mathcal{T}')}\diam(S_g,\tilde d)$, Lemma~\ref{lem:grad-harnack}(1) gives $M_\tau\le H_{\max}^2+D_{\max}^2$ uniformly and bounds all compatible edge lengths by $2\sqrt{H_{\max}^2+D_{\max}^2}$. Only finitely many combinatorial triangulations $\mathcal{T}_h$ occur on $\mathcal{K}$, $\|\nabla_{\vec\ell_{\mathcal{T}'}}\ell_e\|_1$ and $\sum\psi_e$ (Lemma~\ref{lem:perim}(3)) are uniformly bounded, so by Lemma~\ref{lem:cont} we can transport $\bar h_2$ to $\bar h_{12}$ with $H_0(\bar d_1,\bar h_{12})\le H_0(\bar d_2,\bar h_2)+C_{\mathrm{co}}\sigma$.
\end{proof}
\space
\section{Polyhedral approximation and proof of Theorems~\ref{thm:main-mink} and~\ref{thm:main-ads}}\label{sec:assembly}

We construct polyhedral approximations with fixed coarse cone points, show that congruence follows from equality of heights on the support of the curvature-excess measure, prove polar self-duality in $\AdS^3$, treat the totally geodesic case, and then complete the proofs of Theorems~\ref{thm:main-mink} and~\ref{thm:main-ads}.

\subsection{Polyhedral approximation with stationary cone points}\label{sec:assembly-push}
Let $\widetilde S=\partial^+G$ (as in Section~\ref{sec:intro-main}) be a $\Gamma$-invariant future-convex spacelike Fuchsian surface in $M_K$ ($K\in\{0,-1\}$) with uniform height bounds $0<\eps_0\le h_S\le H_0$ ($H_0<\pi/2$ for $K=-1$), induced metric $d$ on $S_g=\Hy^2/\Gamma$, and a fixed finite subset $V(\mathcal{T})=\{A_1,\dots,A_{N_{\mathcal{T}}}\}\subset S_g$ lifted to $q_1,\dots,q_{N_{\mathcal{T}}}\in\Hy^2$ in distinct $\Gamma$-orbits. Set $H_1:=H_0+1$ for $K=0$ and $H_1:=(H_0+\pi/2)/2<\pi/2$ for $K=-1$.

\begin{lemma}\label{lem:conv}
Let $\widetilde S_m=\partial^+\widetilde G_m$ be a sequence of $\Gamma$-invariant future-convex spacelike Fuchsian polyhedra in $M_K$ ($K\in\{0,-1\}$) with fixed cocompact Fuchsian group $\Gamma$ and uniform height bounds $0<\eps_1\le h_{\widetilde S_m}\le H_1$ ($H_1<\pi/2$ for $K=-1$) such that $h_{\widetilde S_m}\to h_S$ uniformly on $S_g=\Hy^2/\Gamma$. Let $\tilde d_m$ be the induced intrinsic metric of $\widetilde S_m$ pulled back to $S_g=\Hy^2/\Gamma$ by radial projection. Then:
\begin{enumerate}[label=(\arabic*)]
\item $\tilde d_m\to d$ uniformly on $S_g\times S_g$, and their lifts converge uniformly on compact subsets of $\Hy^2\times\Hy^2$;
\item the Hausdorff area measures $|\cdot|_{\tilde d_m}\rightharpoonup|\cdot|_d$, Alexandrov curvature measures $\omega_{\tilde d_m}\rightharpoonup\omega_d$, and curvature-excess measures $\mu_{\tilde d_m}\rightharpoonup\mu_d$ converge weakly on $S_g$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1) when $K=0$, by~\cite[Lemma~3.21]{FS19} each polyhedral Fuchsian $H$-convex function $(h_{\widetilde S_m},\Gamma)$ has complete induced metric $\tilde d_m$ with Lipschitz shortest paths and $L_{h_{\widetilde S_m}}=L_{\tilde d_m}$ on Lipschitz curves, satisfying the uniform bi-Lipschitz equivalence~\cite[Corollary~3.11]{FS19} with $d_{\Hy^2}$. We apply~\cite[Propositions~3.12, 3.19, and~3.22]{FS19} with fixed representation $\rho_m\equiv\rho$ (so the equivariant homeomorphisms $\tilde\phi_m$ of~\cite[Lemma~3.14]{FS19} are $\mathrm{id}_{\Hy^2}$) to deduce that every subsequence of $\tilde d_m$ has a further subsequence converging uniformly to $d$ on $S_g\times S_g$ and on compact subsets of $\Hy^2\times\Hy^2$. Hence $\tilde d_m\to d$ uniformly.

For~(1) when $K=-1$, pass to Labeni's height $t_m:=\pi/2-h_{\widetilde S_m}\in[\pi/2-H_1,\pi/2-\eps_1]\subset(0,\pi/2)$ and $t:=\pi/2-h_S$, so $t_m\to t$ uniformly on $S_g$. Each polyhedral surface $\widetilde S_m$ is a locally finite gluing of compact convex spacelike hyperbolic polygons; by the polygon decomposition of~\cite[Lemma~3.21]{FS19} (splitting Lipschitz curves into pieces inside compact convex polygons), $\tilde d_m$ is a complete metric with piecewise-geodesic shortest paths and $L_{t_m}=L_{\tilde d_m}$ on Lipschitz curves. The bi-Lipschitz lower constants $\alpha_m:=\inf\|v\|_{t_m}/\|v\|_{\Hy^2}$ of~\cite[Lemma~3.4]{Lab22} satisfy $\inf_m \alpha_m\ge \alpha_*>0$ uniformly: if $\alpha_m\to 0$ along a subsequence, translating points $x_m$ by $\Gamma$ into a compact fundamental domain $C\subset\Hy^2$ and passing to $x_m\to x_\infty\in C$ and $v_m\to v_\infty\in T^1_{x_\infty}\Hy^2$ would give a lightlike supporting plane to the limit surface $S_t$ at $(x_\infty,t(x_\infty))$, contradicting~\cite[Lemma~2.6]{Lab22}. Combining this with~\cite[Lemmas~2.8, 2.11, and~3.7, and Propositions~2.9, 3.6, and~3.9]{Lab22} for fixed $\Gamma_m\equiv\Gamma$ ($\tilde\varphi_m=\mathrm{id}_{\Hy^2}$), we conclude that every subsequence of $\tilde d_m$ has a further subsequence converging uniformly to $d$, so $\tilde d_m\to d$ uniformly on $S_g\times S_g$ and on compact subsets of $\Hy^2\times\Hy^2$.

For~(2), each $\tilde d_m$ is $\CAT(K)$ with $K\le 0$, so its Alexandrov curvature measure satisfies $\omega_{\tilde d_m}\le 0$; hence $\omega_{\tilde d_m}^+\equiv 0$ and $|\omega_{\tilde d_m}|(S_g)=-\omega_{\tilde d_m}(S_g)=-2\pi\chi(S_g)=4\pi(g-1)$ uniformly. By~\cite[Chapter~VII, Theorem~7]{AZ67} and~\cite[Chapter~VIII, Theorem~9]{AZ67}, we obtain $\omega_{\tilde d_m}\rightharpoonup\omega_d$ and $|\cdot|_{\tilde d_m}\rightharpoonup|\cdot|_d$ weakly on $S_g$, and hence $\mu_{\tilde d_m}=K|\cdot|_{\tilde d_m}-\omega_{\tilde d_m}\rightharpoonup K|\cdot|_d-\omega_d=\mu_d$ weakly on $S_g$.
\end{proof}

\begin{proposition}\label{prop:pushing}
There exists a sequence of $\Gamma$-invariant future-convex spacelike Fuchsian polyhedra $\widetilde P_m=\partial^+\widetilde G_m$ with uniform height bounds $\eps_0/2\le h_{\widetilde P_m}\le H_1$ ($H_1<\pi/2$ for $K=-1$) whose pulled-back induced metrics $\tilde d_m$ on $S_g=\Hy^2/\Gamma$ satisfy:
\begin{enumerate}[label=(\arabic*)]
\item $h_{\widetilde P_m}\to h_S$ uniformly on $S_g$, $\tilde d_m\to d$ uniformly on $S_g\times S_g$, and $|\cdot|_{\tilde d_m}\rightharpoonup|\cdot|_d$, $\omega_{\tilde d_m}\rightharpoonup\omega_d$, $\mu_{\tilde d_m}\rightharpoonup\mu_d$ weakly on $S_g$;
\item every $A_r\in V(\mathcal{T})$ is a stationary strict cone point of $\tilde d_m$ ($A^*_{A_r}(\tilde d_m)>0$ for all $m$);
\item for every $A_s\in V(\mathcal{T})$, $\liminf_{m\to\infty} A^*_{A_s}(\tilde d_m)\ge A^*_{A_s}(d)$.
\end{enumerate}
\end{proposition}

\begin{proof}
At any point $p\in\widetilde S=\partial^+G$, the tangent cone $C_p(G)\subset T_pM_K\cong\R^{2,1}$ is a future-convex spacelike cone whose polar dual is the compact convex normal cone $N_G(p)\subset\Hy^2_p$. By hyperbolic Gauss--Bonnet for compact convex sets in $\Hy^2$, the $\dS^2$-length of the dual link curve equals $2\pi+\Area_{\Hy^2}(N_G(p))$, so $A^*_p(d)=\Theta_p(d)-2\pi=\Area_{\Hy^2}(N_G(p))$.

Choose finite $\rho_m$-dense subsets $V_m\subset S_g$ ($\rho_m\to 0$) containing $V(\mathcal{T})$ with lifts $\widetilde V_m\subset\Hy^2$, and form the inscribed $\Gamma$-invariant polyhedra $G_m:=\overline{\conv}\{p(q,h_S(q)):q\in\widetilde V_m\}\subset G$ in $\R^{2,1}$ ($K=0$) or in Labeni's affine chart $\phi_0$ ($K=-1$). In the $\AdS^3$ case, the limit set $\partial\D^2$ of cocompact $\Gamma$ causes $\overline{\conv}$ to include the equatorial disk $\D^2\times\{0\}$, so we set $P_m:=\partial^+G_m:=\partial G_m\cap\{\bar x_1>0\}$ (and $P_m:=\partial G_m$ for $K=0$). Since $G_m\subset G$, we have $h_{P_m}\ge h_S\ge\eps_0$, and $h_{P_m}\to h_S$ uniformly on $S_g$ as $\rho_m\to 0$, so $h_{P_m}\le H_1$ for all large $m$. At every atom $A_s\in V(\mathcal{T})$ with $A^*_{A_s}(d)>0$, since $p_s=p(q_s,h_S(q_s))\in P_m\subset G$, every supporting plane of $G$ at $p_s$ supports $P_m$ at $p_s$; thus $N_{P_m}(p_s)\supseteq N_G(p_s)$ and hence $A^*_{A_s}(P_m)=\Area_{\Hy^2}(N_{P_m}(p_s))\ge\Area_{\Hy^2}(N_G(p_s))=A^*_{A_s}(d)>0$.

Set $\delta_m:=\min(1/(mN_{\mathcal{T}}),\eps_0/(2N_{\mathcal{T}}))$ and $G^{(0)}:=G_m$. Recursively for $r=1,\dots,N_{\mathcal{T}}$, let $\mathcal{A}_{r-1}\subseteq\{1,\dots,N_{\mathcal{T}}\}$ be the set of indices $s$ for which $p_s^{(r-1)}=p(q_s,h_{P^{(r-1)}}(q_s))$ is already a strictly conical vertex of $P^{(r-1)}$. If $r\in\mathcal{A}_{r-1}$, set $\eps_r:=0$ and $G^{(r)}:=G^{(r-1)}$. If $r\notin\mathcal{A}_{r-1}$, let $h_r:=h_{P^{(r-1)}}(q_r)\ge\eps_0-(r-1)\delta_m>\eps_0/2$. For $\eps\in(0,h_r-\eps_0/2)$, set $p_r(\eps):=p(q_r,h_r-\eps)$ and
\[
G^{(r)}_\eps := \overline{\conv}\bigl(G^{(r-1)}\cup\Gamma\cdot\{p_r(\eps)\}\bigr),
\qquad
P^{(r)}_\eps := \partial^+G^{(r)}_\eps,
\]
where $\partial^+G^{(r)}_\eps$ denotes $\partial G^{(r)}_\eps$ for $K=0$ and $\partial G^{(r)}_\eps\cap\{\bar x_1>0\}$ in $\phi_0$ for $K=-1$.

Since $G^{(r)}_\eps$ is a locally finite $\Gamma$-invariant polyhedron strictly containing $G^{(r-1)}$ (as $p_r(\eps)\notin G^{(r-1)}$), it has an extreme vertex outside $G^{(r-1)}$. The only added points outside $G^{(r-1)}$ are $\Gamma\cdot\{p_r(\eps)\}$, so by $\Gamma$-invariance $p_r(\eps)$ itself is an extreme vertex of $G^{(r)}_\eps$, with $2$-dimensional normal polygon $N_{G^{(r)}_\eps}(p_r(\eps))\subset\Hy^2$ of area $A^*_{A_r}(P^{(r)}_\eps)>0$.

To control the global height shift, for $K=0$ let $\lambda_\eps:=(h_r-\eps)/h_r\in(0,1)$; the closed convex $\Gamma$-invariant set $\lambda_\eps G^{(r-1)}$ contains both $G^{(r-1)}$ and $\Gamma\cdot\{p_r(\eps)\}$, so $G^{(r)}_\eps\subseteq\lambda_\eps G^{(r-1)}$ and $(1-\eps/h_r)h_{P^{(r-1)}}(q)\le h_{P^{(r)}_\eps}(q)\le h_{P^{(r-1)}}(q)$ everywhere on $S_g$. For $K=-1$, in Labeni's affine chart $\phi_0$ we have $G^{(r-1)}=\{0\le\bar x_1\le f_{r-1}(\bar q)\}$ where $f_{r-1}(\bar q)=\cot(h_{P^{(r-1)}}(q))\sqrt{1-\|\bar q\|^2}$ is concave. If we set $\nu_\eps:=\cot(h_r-\eps)/\cot h_r>1$, then the scaled $\Gamma$-invariant concave function $\nu_\eps f_{r-1}$ lies above both $f_{r-1}$ and $\Gamma\cdot\{p_r(\eps)\}$, so $\arccot(\nu_\eps\cot h_{P^{(r-1)}}(q))\le h_{P^{(r)}_\eps}(q)\le h_{P^{(r-1)}}(q)$ everywhere on $S_g$. We choose $\eps$ small enough that $h_{P^{(r-1)}}(q)-\delta_m\le h_{P^{(r)}_\eps}(q)\le h_{P^{(r-1)}}(q)$ on all of $S_g$.

Finally, fix $s\in\mathcal{A}_{r-1}$ (so $s\neq r$ and $q_s\notin\Gamma\cdot\{q_r\}$). For every $N\in\Int(N_{G^{(r-1)}}(p_s^{(r-1)}))$, the supporting plane $\Pi_N$ touches $G^{(r-1)}$ only at $p_s^{(r-1)}$, so every translate $\gamma\cdot p_r(0)$ lies strictly in the open future half-space of $\Pi_N$, with only finitely many $\gamma\in\Gamma$ within distance $1$ of $\Pi_N$. Hence $N\in N_{G^{(r)}_\eps}(p_s^{(r-1)})$ for all sufficiently small $\eps>0$. By dominated convergence on $N_{G^{(r-1)}}(p_s^{(r-1)})$, $A^*_{A_s}(P^{(r)}_\eps)\to A^*_{A_s}(P^{(r-1)})$ as $\eps\downarrow 0$. Choose $\eps_r>0$ small enough to satisfy the $\delta_m$ height bound and
\[
A^*_{A_s}\bigl(P^{(r)}_{\eps_r}\bigr) > \max\!\left(\frac{1}{2}A^*_{A_s}\bigl(P^{(r-1)}\bigr),\ A^*_{A_s}\bigl(P^{(r-1)}\bigr)-\frac{1}{mN_{\mathcal{T}}}\right) > 0 \qquad (\forall\,s\in\mathcal{A}_{r-1}),
\]
and set $G^{(r)}:=G^{(r)}_{\eps_r}$.

We set $\widetilde P_m:=P^{(N_{\mathcal{T}})}$, which satisfies $h_{P_m}-\min(1/m,\eps_0/2)\le h_{\widetilde P_m}\le h_{P_m}$, so $\eps_0/2\le h_{\widetilde P_m}\le H_1$ and $h_{\widetilde P_m}\to h_S$ uniformly; part~(1) then follows from Lemma~\ref{lem:conv}. Every $A_r\in V(\mathcal{T})$ is a stationary strict cone point ($A^*_{A_r}(\tilde d_m)>0$), and at every atom $A_s$ ($s\in\mathcal{A}_0$) we have $A^*_{A_s}(\tilde d_m)>A^*_{A_s}(P_m)-1/m\ge A^*_{A_s}(d)-1/m$. This proves~(2) and~(3).
\end{proof}

\begin{corollary}\label{cor:edge-excess}
Let $\mathcal{T}$ be a coarse triangulation of $(S_g,d)$ from Proposition~\ref{prop:triang} ($l_e(d)\le 0.9\Delta<\frac{1}{4}\sysess(d)$, $\mu_d(\Int(e))=0$, all corner angles in $[19.5^\circ,134.5^\circ]$), and let $\tilde d_m$ be the pulled-back polyhedral metrics of Proposition~\ref{prop:pushing} for $V(\mathcal{T})$. Then for all sufficiently large $m$, joining the endpoints of each $e\in E(\mathcal{T})$ by the unique $\tilde d_m$-shortest path $\psi_m(e)$ realizes $\mathcal{T}$ as a geodesic triangulation of $(S_g,\tilde d_m)$ with $l_e(\tilde d_m)\to l_e(d)$, $\liminf_m\angle_{\tilde d_m}(T,A)\ge\angle_d(T,A)\ge 19.5^\circ$ (hence at least $19^\circ$ for large $m$), $\limsup_m A^*(T,\tilde d_m)\le A^*(T,d)$, and
\[
A^*_{\mathrm{edge}}(m) := \sum_{e\in E(\mathcal{T})}\sum_{p\in\Int(\psi_m(e))} A^*_p(\tilde d_m) \to 0.
\]
\end{corollary}

\begin{proof}
As $\tilde d_m\to d$ uniformly on $S_g\times S_g$ and $l_e(d)<\frac{1}{4}\sysess(d)$, for all large $m$ each edge $e\in E(\mathcal{T})$ has a unique $\tilde d_m$-shortest path $\psi_m(e)$ with $l_e(\tilde d_m)\to l_e(d)$ and $\psi_m(e)\to e$ in Hausdorff distance.

Fix a triangle $T\in\mathcal{T}$ and corner $A\in V(T)$ with adjacent edges $e_1=[A,B]$, $e_2=[A,C]$ and angle $\alpha:=\angle_d(T,A)\in[19.5^\circ,134.5^\circ]$. Set $\eta:=\min(\alpha,\pi-\alpha)/4>0$. Since $|\cdot|_d$ is finite and atomless ($|\{A\}|_d=0$), we can choose $r\in(0,\frac{1}{4}\min_e l_e(d))$ small enough that simultaneously: $\mu_d(\overline{B_d(A,2r)}\setminus\{A\})<\eta/24$; $|\overline{B_d(A,2r)}|_d<\eta/24$; $\Area_{M_K}(\bar\triangle)<\eta/24$ for every $M_K$-triangle with two sides at most $2r$ ($0$ for $K=0$, less than $4r^2$ for $K=-1$ when $r\le 1/4$); and $\widetilde\angle^{(K)}_d(A;e_1(r),e_2(r))\in(\alpha-\eta/24,\alpha+\eta/24)$.

By the Portmanteau theorem on the closed ball $\overline{B_d(A,2r)}$ using $\mu_{\tilde d_m}\rightharpoonup\mu_d$ and $|\cdot|_{\tilde d_m}\rightharpoonup|\cdot|_d$ (Lemma~\ref{lem:conv}(2)) together with $\liminf_m A^*_A(\tilde d_m)\ge A^*_A(d)$ (Proposition~\ref{prop:pushing}(3)),
\begin{align*}
\limsup_{m\to\infty}\mu_{\tilde d_m}\bigl(\overline{B_d(A,2r)}\setminus\{A\}\bigr)
&= \limsup_{m\to\infty}\Bigl(\mu_{\tilde d_m}\bigl(\overline{B_d(A,2r)}\bigr)-A^*_A(\tilde d_m)\Bigr)\\
&\le \mu_d\bigl(\overline{B_d(A,2r)}\setminus\{A\}\bigr) < \frac{\eta}{24},\\
\limsup_{m\to\infty}\bigl|\overline{B_d(A,2r)}\bigr|_{\tilde d_m}
&\le \bigl|\overline{B_d(A,2r)}\bigr|_d < \frac{\eta}{24}.
\end{align*}
For all sufficiently large $m$, therefore, $\mu_{\tilde d_m}(\overline{B_d(A,2r)}\setminus\{A\})<\eta/20$ and $|\overline{B_d(A,2r)}|_{\tilde d_m}<\eta/20$.

Let $x_m\in\psi_m(e_1)$ and $y_m\in\psi_m(e_2)$ lie at $\tilde d_m$-distance $r$ from $A$ (so $x_m\to e_1(r)$ and $y_m\to e_2(r)$), and let $p_m$ be the last common point of $[A,x_m]$ and $[A,y_m]$. Since $\widetilde\angle^{(K)}_{\tilde d_m}(p_m;x_m,y_m)\to\widetilde\angle^{(K)}_d(A;e_1(r),e_2(r))<\pi$, we have $p_m\notin[x_m,y_m]$ for all large $m$. Let $x'_m\in(p_m,x_m]$ and $y'_m\in(p_m,y_m]$ be the points closest to $p_m$ on $[p_m,x_m]\cap[x_m,y_m]$ and $[p_m,y_m]\cap[x_m,y_m]$, respectively, forming an embedded geodesic triangle $D'_m=\triangle_{\tilde d_m}(p_m,x'_m,y'_m)\subset B_d(A,2r)$ with comparison triangle $\bar\triangle'_m\subset M_K$. Alexandrov Gauss--Bonnet on $D'_m$ reads
\[
\angle_{D'_m}(p_m) + \angle_{D'_m}(x'_m) + \angle_{D'_m}(y'_m) = \pi - |K|\,|\Int D'_m|_{\tilde d_m} - \mu_{\tilde d_m}(\Int D'_m) - \sum_{q\in\partial D'_m\setminus\{p_m,x'_m,y'_m\}}(\theta_q^{\mathrm{in}}-\pi),
\]
while $\bar\angle(p_m)+\bar\angle(x'_m)+\bar\angle(y'_m)=\pi-\Area_{M_K}(\bar\triangle'_m)$. By $\CAT(K)$ comparison, $\bar\angle(v)\ge\angle_{D'_m}(v)$ at every corner $v\in\{p_m,x'_m,y'_m\}$ and $\bar\angle(p_m)\le\bar\angle(p_m;x_m,y_m)\to\widetilde\angle^{(K)}_d(A;e_1(r),e_2(r))<\alpha+\eta/24$, so $\bar\angle(p_m)<\alpha+\eta/12\le\pi-3\eta$ for large $m$. Whenever $[x_m,y_m]$ branches off $[p_m,x_m]$ at $x'_m\neq x_m$, the link circle at $x'_m\in B_d(A,2r)\setminus\{A\}$ contains two sectors of angle at least $\pi$ (opposite $[p_m,x_m]$ and along $[x_m,x'_m]\cup[x'_m,y'_m]$), so $\angle_{D'_m}(x'_m)\le A^*_{x'_m}(\tilde d_m)$. Symmetrically, $y'_m\neq y_m$ implies $\angle_{D'_m}(y'_m)\le A^*_{y'_m}(\tilde d_m)$, and $p_m\neq A$ implies $\angle_{D'_m}(p_m)\le A^*_{p_m}(\tilde d_m)$.

We rule out all three degenerations. If both $x'_m\neq x_m$ and $y'_m\neq y_m$, then Gauss--Bonnet gives
\[
\pi \le \angle_{D'_m}(p_m) + \mu_{\tilde d_m}\bigl(\overline{B_d(A,2r)}\setminus\{A\}\bigr) + \bigl|\overline{B_d(A,2r)}\bigr|_{\tilde d_m} < \left(\alpha+\frac{\eta}{12}\right)+\frac{\eta}{20}+\frac{\eta}{20} < \alpha+\frac{\eta}{4} \le \pi-\frac{15}{4}\eta,
\]
a contradiction. If $x'_m\neq x_m$ and $y'_m=y_m$, then $a:=\tilde d_m(p_m,x'_m)<b:=\tilde d_m(p_m,y_m)$. By the $M_K$-sine law $\sin\bar\angle(x'_m)/s_K(b)=\sin\bar\angle(y'_m)/s_K(a)$, $a<b$ implies $\bar\angle(x'_m)>\bar\angle(y'_m)$, so $\bar\angle(x'_m)>\frac{1}{2}(\pi-\bar\angle(p_m)-\Area_{M_K}(\bar\triangle'_m))>\frac{1}{2}(4\eta-\eta/12-\eta/24)>\frac{3}{2}\eta$. We subtract Gauss--Bonnet from $\bar\angle(p_m)+\bar\angle(x'_m)+\bar\angle(y'_m)=\pi-\Area_{M_K}(\bar\triangle'_m)$ and use $\angle_{D'_m}(x'_m)\le A^*_{x'_m}(\tilde d_m)$ to obtain
\begin{align*}
\bar\angle(x'_m) &\le A^*_{x'_m}(\tilde d_m) + |\Int D'_m|_{\tilde d_m} + \mu_{\tilde d_m}(\Int D'_m) + \sum_q(\theta_q^{\mathrm{in}}-\pi) - \Area_{M_K}(\bar\triangle'_m) \\
&< \frac{\eta}{20}+\frac{\eta}{20} = \frac{\eta}{10} < \frac{3}{2}\eta,
\end{align*}
a contradiction. Finally, if $p_m\neq A$ (with $x'_m=x_m$ and $y'_m=y_m$), then $s_m:=\tilde d_m(A,p_m)\to 0$ (since $\angle_d(T,A)=\alpha>0$), so $\bar\angle(p_m)\to\widetilde\angle^{(K)}_d(A;e_1(r),e_2(r))>\alpha-\eta/24$. Yet Gauss--Bonnet and $\angle_{D'_m}(p_m)\le A^*_{p_m}(\tilde d_m)$ give $\bar\angle(p_m)\le\mu_{\tilde d_m}(\overline{B_d(A,2r)}\setminus\{A\})+|\overline{B_d(A,2r)}|_{\tilde d_m}<\eta/10<\alpha-\eta/24$, a contradiction.

Thus $p_m=A$, $x'_m=x_m$, and $y'_m=y_m$ for all large $m$, so $D_m:=D'_m=\triangle_{\tilde d_m}(A,x_m,y_m)$ is embedded and adjacent edges neither overlap initially nor cross near $A$. Moreover, because $\psi_m(e)\to e$ in Hausdorff distance and the edges of $\mathcal{T}$ meet only at shared endpoints, non-adjacent edges and the portions of adjacent edges outside $B_d(A,r/2)$ remain pairwise separated for all sufficiently large $m$; hence $\mathcal{T}$ is realized as an embedded geodesic triangulation of $(S_g,\tilde d_m)$. Subtracting Gauss--Bonnet on $D_m$ from $\bar\angle(A)+\bar\angle(x_m)+\bar\angle(y_m)=\pi-\Area_{M_K}(\bar\triangle_m)$ and dropping $\Area_{M_K}(\bar\triangle_m)\ge 0$, we obtain
\[
\angle_{\tilde d_m}(T,A) = \angle_{D_m}(A) \ge \widetilde\angle^{(K)}_{\tilde d_m}(A;x_m,y_m) - \mu_{\tilde d_m}\bigl(\overline{B_d(A,2r)}\setminus\{A\}\bigr) - \bigl|\overline{B_d(A,2r)}\bigr|_{\tilde d_m}.
\]
Taking $\liminf_{m\to\infty}$ by Portmanteau and Proposition~\ref{prop:pushing}(3) and then letting $r\downarrow 0$, we conclude that $\liminf_m\angle_{\tilde d_m}(T,A)\ge\angle_d(T,A)$.

Lastly, for any $\rho>0$, set $F_\rho:=\overline{N_\rho(e)}$ and $T_\rho:=\overline{N_\rho(T)}$. For large $m$, $\psi_m(e)\subset F_\rho$ and $T_m\subset T_\rho$. Portmanteau and Proposition~\ref{prop:pushing}(3) give
\[
\limsup_{m\to\infty}\sum_{p\in\Int(\psi_m(e))}A^*_p(\tilde d_m) \le \limsup_{m\to\infty}\bigl(\mu_{\tilde d_m}(F_\rho)-A^*_{A_a}(\tilde d_m)-A^*_{A_b}(\tilde d_m)\bigr) \le \mu_d\bigl(F_\rho\setminus\{A_a,A_b\}\bigr).
\]
Letting $\rho\downarrow 0$, we obtain $A^*_{\mathrm{edge}}(m)\to\sum_e\mu_d(\Int(e))=0$. In the same way, $\limsup_m A^*(T,\tilde d_m)\le\mu_d(T_\rho\setminus V(T))\to\mu_d(\Int(T))=A^*(T,d)$, since $\mu_d(\Int(e))=0$ on $\partial T$.
\end{proof}

\subsection{Height equality implies ambient isometry}\label{sec:assembly-height}

\begin{proposition}\label{prop:height-det}
Let $\widetilde S_1/\Gamma_1$ and $\widetilde S_2/\Gamma_2$ be two marked future-convex spacelike Fuchsian surfaces in $M_K$ ($K\in\{0,-1\}$) realizing the same $\CAT(K)$ metric $(S_g,d)$ via marking-preserving isometries, with induced height functions $h_1,h_2\colon S_g\to[\eps_0,H_0]$. If $h_1(x)=h_2(x)$ for all $x\in S_g$, then there exists an orientation-preserving isometry $F\in\SO^+(2,1)$ such that $F\Gamma_1 F^{-1}=\Gamma_2$ compatibly with the markings and $F(\widetilde S_1)=\widetilde S_2$. For $K=-1$, $F$ fixes $c_{-1}$ and preserves $H_0$.
\end{proposition}

\begin{proof}
Lift the marking-preserving isometry to $f\colon(\widetilde S_1,\tilde d_1)\to(\widetilde S_2,\tilde d_2)$, so $h_2(f(p))=h_1(p)$. By~\cite[Corollary~3.11 and Proposition~3.12]{FS19} for $K=0$, where the uniform bi-Lipschitz constants pass from inscribed polyhedra to general $\widetilde S_i$, and by~\cite[Lemmas~2.11 and~3.4]{Lab22} for $K=-1$, the radial projections $q_i\colon(\widetilde S_i,\tilde d_i)\to(\Hy^2,d_{\Hy^2})$ are $\Gamma_i$-equivariant bi-Lipschitz homeomorphisms satisfying $\alpha_i d_{\Hy^2}\le\tilde d_i\circ q_i^{-1}\le\beta_i d_{\Hy^2}$. The composition $f_\downarrow:=q_2\circ f\circ q_1^{-1}\colon\Hy^2\to\Hy^2$ is therefore a $(\Gamma_1,\Gamma_2)$-equivariant bi-Lipschitz homeomorphism with $h_2\circ f_\downarrow\equiv h_1$ on $\Hy^2$.

By Rademacher's theorem and the preservation of Lebesgue null sets under bi-Lipschitz maps, there is a full-measure subset $\Omega\subset\Hy^2$ ($|\Hy^2\setminus\Omega|_{\Hy^2}=0$) such that at every $q\in\Omega$, $h_1$ is differentiable at $q$, $h_2$ is differentiable at $f_\downarrow(q)$, and $f_\downarrow$ is differentiable at $q$ with invertible differential $Df_\downarrow(q)\colon T_q\Hy^2\to T_{f_\downarrow(q)}\Hy^2$.

We compute the directional metric derivative of $\tilde d_i$ at any $q$ where $h_i$ is differentiable. At $p=p_i(q)\in\widetilde S_i$, differentiability of $h_i$ means $\widetilde S_i$ has a unique supporting spacelike tangent plane $\Pi_q=T_p\widetilde S_i$ with future unit timelike normal $e_0:=N_q$ and orthonormal spacelike basis $e_1,e_2\in\Pi_q$. Introduce the projective (gnomonic) chart centered at $p$:
\[
\Psi_p(x,y,z) := \begin{cases}
p + xe_1 + ye_2 + ze_0 & (K=0), \\[6pt]
\dfrac{p + xe_1 + ye_2 + ze_0}{\sqrt{1-(x^2+y^2-z^2)}} & (K=-1),
\end{cases}
\]
which maps totally geodesic planes of $M_K$ near $p$ to affine planes in $(x,y,z)$ and satisfies $\Psi_p^*g_{M_K}=-dz^2+dx^2+dy^2+O(\|(x,y,z)\|^2)$. Because future-convexity is defined by supporting totally geodesic planes, in $(x,y,z)$ coordinates $\widetilde S_i$ is locally the graph of a convex function $z=\phi(x,y)\ge 0$ with $\phi(0,0)=0$ and unique subgradient $\partial\phi(0,0)=\{0\}$. By upper hemicontinuity of the convex subdifferential $\partial\phi$, the quantity $\eps(\rho):=\sup_{\|(x,y)\|\le\rho}\sup_{v\in\partial\phi(x,y)}\|v\|$ tends to $0$ as $\rho\downarrow 0$. Along any Lipschitz curve $(u(s),\phi(u(s)))$ on $\widetilde S_i$ remaining in $\|u\|\le\rho$, the ambient Lorentzian speed satisfies
\[
\bigl(1-\eps(\rho)^2-O(\rho^2)\bigr)^{1/2}\,\|\dot u\| \le \sqrt{\|\dot u\|^2-\bigl((\phi\circ u)'\bigr)^2+O(\rho^2)\|\dot u\|^2} \le \bigl(1+O(\rho^2)\bigr)^{1/2}\,\|\dot u\|.
\]
For any $\xi\in T_q\Hy^2$ and small $\delta>0$, set $p_\delta:=p_i(\exp_q(\delta\xi))$ and let $(u_\delta,\phi(u_\delta))$ be the chart coordinates of $p_\delta$, so $\|u_\delta\|=\delta\sqrt{s(h_i(q))^2\|\xi\|_{\Hy^2}^2-(dh_i(q)(\xi))^2}+o(\delta)$. For a lower bound on $d_{\widetilde S_i}(p,p_\delta)$, choose $(\delta/k)$-almost-minimizing Lipschitz curves $c_k$ on $\widetilde S_i$ from $p$ to $p_\delta$, so $L_{h_i}(c_k)\le d_{\widetilde S_i}(p,p_\delta)+\delta/k\le 2\beta_i\|\xi\|\delta$ for large $k$. By the bi-Lipschitz lower bound $\alpha_i d_{\Hy^2}(q,c_k(s))\le L_{h_i}(c_k)$, every $c_k$ stays in $\|u\|\le C\delta$, so $L_{h_i}(c_k)\ge(1-\eps(C\delta)^2-O(\delta^2))^{1/2}\|u_\delta\|$; letting $k\to\infty$ gives the lower bound. For the matching upper bound, lift the straight Euclidean segment $u(s)=(s/\delta)u_\delta$ ($s\in[0,\delta]$) to $(u(s),\phi(u(s)))$, which has $L_{h_i}\le(1+O(\delta^2))^{1/2}\|u_\delta\|$. Dividing by $\delta$ and letting $\delta\downarrow 0$, we obtain
\[
\lim_{\delta\downarrow 0}\frac{d_{\widetilde S_i}\bigl(p_i(q),p_i(\exp_q(\delta\xi))\bigr)}{\delta} = \sqrt{s(h_i(q))^2\|\xi\|_{\Hy^2}^2-\bigl(dh_i(q)(\xi)\bigr)^2}
\]
for every $\xi\in T_q\Hy^2$.

Since $f$ is an isometry $(\widetilde S_1,\tilde d_1)\to(\widetilde S_2,\tilde d_2)$ and $f_\downarrow(\exp_q(\delta\xi))=\exp_{f_\downarrow(q)}(\delta\,Df_\downarrow(q)(\xi)+o(\delta))$, comparing these directional limits at every $q\in\Omega$ gives
\[
s\bigl(h_2(f_\downarrow(q))\bigr)^2\bigl\|Df_\downarrow(q)(\xi)\bigr\|_{\Hy^2}^2 - \bigl(dh_2(f_\downarrow(q))(Df_\downarrow(q)\,\xi)\bigr)^2 = s(h_1(q))^2\|\xi\|_{\Hy^2}^2 - \bigl(dh_1(q)(\xi)\bigr)^2.
\]
At $q\in\Omega$, differentiating $h_2\circ f_\downarrow\equiv h_1$ shows that $dh_2(f_\downarrow(q))\circ Df_\downarrow(q)=dh_1(q)$, while $h_2(f_\downarrow(q))=h_1(q)$ implies $s(h_2(f_\downarrow(q)))=s(h_1(q))>0$. Canceling $(dh_1(q)(\xi))^2$ and dividing by $s(h_1(q))^2>0$, we obtain $\|Df_\downarrow(q)(\xi)\|_{\Hy^2}=\|\xi\|_{\Hy^2}$ for all $\xi\in T_q\Hy^2$ and all $q\in\Omega$.

Now take any $x,y\in\Hy^2$ ($L=d_{\Hy^2}(x,y)>0$), choose unit normals $\nu_0\in T_x\Hy^2$ and $\nu_L\in T_y\Hy^2$ perpendicular to $[x,y]$ pointing to the same side, and consider the smooth $1$-parameter family of unit-speed hyperbolic geodesics $\gamma_s=[x_s,y_s]$ joining $x_s:=\exp_x(s\nu_0)$ to $y_s:=\exp_y(s\nu_L)$ ($s\in(-\eta,\eta)$). Since $\Hy^2$ has no conjugate points, $(s,t)\mapsto\gamma_s(t)$ is a diffeomorphism onto a neighborhood of $[x,y]$. By Fubini's theorem, for almost every $s\in(-\eta,\eta)$ the geodesic $\gamma_s$ meets $\Hy^2\setminus\Omega$ in a set of $1$-dimensional measure $0$, so $\|(f_\downarrow\circ\gamma_s)'(t)\|_{\Hy^2}=1$ a.e.\ and $d_{\Hy^2}(f_\downarrow(x_s),f_\downarrow(y_s))\le d_{\Hy^2}(x_s,y_s)$. Letting $s\to 0$ by continuity gives $d_{\Hy^2}(f_\downarrow(x),f_\downarrow(y))\le d_{\Hy^2}(x,y)$. The same argument applied to $f_\downarrow^{-1}$ shows that $f_\downarrow\in\Isom^+(\Hy^2)=\SO^+(2,1)$ (orientation-preserving since it respects the markings of oriented $S_g$). Extending $f_\downarrow$ to $F\in\SO^+(2,1)$ preserving radial heights, we see that $F$ sends $p(q,h_1(q))$ to $p(f_\downarrow(q),h_1(q))=p(f_\downarrow(q),h_2(f_\downarrow(q)))$, so $F(\widetilde S_1)=\widetilde S_2$ and $F\Gamma_1 F^{-1}=\Gamma_2$.
\end{proof}

\subsection{Flat-point uniqueness and polar self-duality in \texorpdfstring{$\AdS^3$}{AdS\^3}}\label{sec:assembly-flat}

\begin{proposition}\label{prop:flat-uniq}
In the setting of Proposition~\ref{prop:height-det}, if $h_1(x)=h_2(x)$ for every $x\in\supp(\mu_d)$, then $h_1(x)=h_2(x)$ for all $x\in S_g$.
\end{proposition}

\begin{proof}
Fix any $x\in\widetilde S_g$, let $p=p_1(x)\in\widetilde S_1$, and let $\Pi_0=N_0^\perp$ be a supporting spacelike plane of $G_1$ at $p$, with exposed face $E_0:=\Pi_0\cap G_1$.

\emph{Step 1 (Compactness of $E_0$ and ambient compact convex body $B$).} For $K=0$, $\Pi_0=\{y\in\R^{2,1}:-\langle y,N_0\rangle=t_0\}$ with $N_0\in\Hy^2$ and $t_0>0$. Every $y\in E_0$ satisfies $t_0=h_1(y)\cosh d_{\Hy^2}(q(y),N_0)\ge\eps_0\cosh d_{\Hy^2}(q(y),N_0)$, so $E_0$ is compact in $\Pi_0\cong\E^2$, and $B:=G_1\cap\{-\langle y,N_0\rangle\le t_0+1\}$ is a compact convex body in $\R^{2,1}$ with $E_0=\Pi_0\cap B$ and $\partial B\cap\{-\langle y,N_0\rangle<t_0+1\}\subset\widetilde S_1$ open in $\partial B$. For $K=-1$, write $N_0=-\sin(t_0)\,c_{-1}+\cos(t_0)\,q_0$. Since $\tan t_0=\tan(h_1(x))\cosh d_{\Hy^2}(q(x),q_0)\ge\tan\eps_0$ and future-convexity gives $t_0=h_{\Pi_0}(q_0)\le h_1(q_0)\le H_0<\pi/2$, we have $t_0\in[\eps_0,H_0]\subset(0,\pi/2)$. Every $y=p(q,h)\in E_0$ satisfies $\cosh d_{\Hy^2}(q,q_0)=\tan(t_0)/\tan h\le\tan(H_0)/\tan\eps_0<\infty$, so $E_0$ is compact in $\Pi_0\cong\Hy^2$ and strictly separated from $\partial\D^2\times\{0\}$. Thus $B:=\overline{\phi_0(G_1)}\cap\{\bar x_1\ge 0\}$ is a compact convex body in $\R^3$ with $\phi_0(E_0)$ an exposed face in the open subset $\phi_0(\widetilde S_1)=\partial B\cap\{\bar x_1>0\}$ of $\partial B$.

\emph{Step 2 (Exposed points lie in $\supp(\mu_{\tilde d})$).} Let $p_0\in\Exp(B)\cap\widetilde S_1$ be exposed by a supporting hyperplane $\Pi_*$ of $B$. Since $p_0$ lies in the open subset $\widetilde S_1$ of $\partial B$ where $B$ agrees locally with the convex set $G_1$, the hyperplane $\Pi_*$ supports $G_1$ globally with $\Pi_*\cap G_1=\{p_0\}$ and is therefore spacelike, with future normal $N_*\in\Hy^2$. For any $r>0$, shifting $\Pi_*$ slightly futureward cuts an exposed cap $U_\eta\subset B_{\tilde d}(p_0,r/2)$ such that every normal $N\in B_{\Hy^2}(N_*,\delta)$ supports $G_1$ strictly inside $U_\eta$. We approximate $G_1$ by inscribed Fuchsian polyhedra $P_m\subset G_1$ (so $\tilde d_m\to\tilde d$ and $\mu_{\tilde d_m}\rightharpoonup\mu_{\tilde d}$ by Lemma~\ref{lem:conv}); by compactness, for all large $m$ and all $N\in B_{\Hy^2}(N_*,\delta/2)$, every contact point of $\Pi_N\cap P_m$ (hence every vertex of that contact face or edge) lies in $\overline{B_{\tilde d}(p_0,r/2)}$. Therefore $\bigcup_{v\in V(P_m)\cap\overline{B_{\tilde d}(p_0,r/2)}}N_{P_m}(v)\supseteq B_{\Hy^2}(N_*,\delta/2)$, which gives $\mu_{\tilde d_m}(\overline{B_{\tilde d}(p_0,r/2)})\ge\Area_{\Hy^2}(B_{\Hy^2}(N_*,\delta/2))>0$. Portmanteau then gives $\mu_{\tilde d}(B_{\tilde d}(p_0,r))\ge\Area_{\Hy^2}(B_{\Hy^2}(N_*,\delta/2))>0$, so $p_0\in\supp(\mu_{\tilde d})$. By Straszewicz's theorem~\cite[Theorem~18.6]{Roc70} on compact $B$, every extreme point of $E_0$ is a limit of exposed points of $B$ lying in the open set $\widetilde S_1\subset\partial B$; hence $\ext(E_0)\subset\supp(\mu_{\tilde d})$.

\emph{Step 3 ($E_0$ embeds isometrically into $(\widetilde S_g,\tilde d)$).} Construct circumscribed $\Gamma_1$-invariant Fuchsian polyhedra $P_m\supset G_1$ as follows. Choose a $\Gamma_1$-invariant $\rho_m$-dense net $\{q_a\}\subset\Hy^2$ (finite modulo $\Gamma_1$, $\rho_m\to 0$), select one supporting spacelike plane $\pi_a$ of $G_1$ touching $\widetilde S_1$ at $p_1(q_a)$ for each $a$, and adjoin $\Gamma_1\cdot\Pi_0$ to form a family $\widetilde{\mathcal{V}}_m$; set $G_m^{\mathrm{circ}}:=\bigcap_{\pi\in\widetilde{\mathcal{V}}_m}H^+_\pi\supset G_1$ and $P_m:=\partial^+G_m^{\mathrm{circ}}$. For any $q\in\Hy^2$ with nearest net point $q_a$ ($d_{\Hy^2}(q,q_a)\le\rho_m$), the triangle inequality $\cosh d_{\Hy^2}(q,q_{N_a})\le e^{\rho_m}\cosh d_{\Hy^2}(q_a,q_{N_a})$ gives
\begin{align*}
e^{-\rho_m}h_1(q_a) \le h_{\pi_a}(q) \le h_{P_m}(q) \le h_1(q) \qquad &(K=0),\\
e^{-\rho_m}\tan h_1(q_a) \le \tan h_{\pi_a}(q) \le \tan h_{P_m}(q) \le \tan h_1(q) \qquad &(K=-1).
\end{align*}
By uniform continuity of $h_1$ on compact $\Hy^2/\Gamma_1$, we have $h_{P_m}\ge\eps_0/2$ for all large $m$ and $h_{P_m}\to h_1$ uniformly. Moreover, over any compact set $C_0\subset\Hy^2$, planes $\pi\in\widetilde{\mathcal{V}}_m$ whose normal basepoints $q_{N_\pi}$ lie far from $C_0$ satisfy $h_\pi<\eps_0/4$ on $C_0$ and cannot touch $P_m$ over $C_0$, so $P_m$ is locally finite. Since $\Pi_0\in\widetilde{\mathcal{V}}_m$, $E_0\subseteq\Pi_0\cap P_m=:E_0(P_m)$ lies in a single flat polygonal face of $P_m$. For any $y,z\in E_0$, the geodesic segment $[y,z]\subset E_0(P_m)$ is a local geodesic in the globally $\CAT(K)$ space $(P_m,d_{P_m})$, hence minimizing ($d_{P_m}(y,z)=d_{\Pi_0}(y,z)$). Letting $m\to\infty$, we obtain $\tilde d(y,z)=d_{\Pi_0}(y,z)$ by Lemma~\ref{lem:conv}.

\emph{Step 4 (One-dimensional Q-convexity and hyperbolic concavity of $\widetilde S_2$).} Let $\gamma\colon[0,L]\to(\widetilde S_g,\tilde d)$ be any minimizing geodesic. Approximate $\widetilde S_2$ by embedded inscribed Fuchsian polyhedra $P_{2,m}\to\widetilde S_2$ ($\omega_v=2\pi$ at every vertex), so $\tilde d_{2,m}\to\tilde d$ uniformly on compact sets and $h_{2,m}\to h_2$ uniformly by Lemma~\ref{lem:conv}. Let $\gamma_m\colon[0,L_m]$ be the unique minimizing $\tilde d_{2,m}$-geodesic from $\gamma(0)$ to $\gamma(L)$. By Lemma~\ref{lem:cone-jump}(1) and~(3), $f_m(s):=\widetilde\tau_{2,m}(\gamma_m(s))$ satisfies $f_m''+2\ge 0$ ($K=0$) and $f_m(s):=u_{2,m}(\gamma_m(s))$ satisfies $f_m''-f_m\le 0$ ($K=-1$) distributionally on $(0,L_m)$ across both edge crossings and passages through cone points. We integrate against the non-negative Euclidean ($K=0$) or hyperbolic ($K=-1$) Green's function on $[0,L_m]$ to obtain
\begin{align*}
f_m(t) &\le \frac{L_m-t}{L_m}f_m(0) + \frac{t}{L_m}f_m(L_m) + t(L_m-t) \qquad (K=0),\\
f_m(t) &\ge \frac{\sinh(L_m-t)}{\sinh L_m}f_m(0) + \frac{\sinh t}{\sinh L_m}f_m(L_m) \qquad (K=-1).
\end{align*}
By Arzel\`a--Ascoli and uniqueness of geodesics in $\CAT(K)$, $\gamma_m\to\gamma$ uniformly; letting $m\to\infty$ transfers both inequalities to $\tau_2=h_2^2$ ($K=0$) and $u_2=\cos h_2$ ($K=-1$) along $\gamma$.

\emph{Step 5 (Carath\'eodory comparison on $E_0$).} By Carath\'eodory's theorem on the compact planar convex set $E_0\subset\Pi_0$, the point $x$ lies in a triangle (or segment or point) $\triangle(a,b,c)\subset E_0$ with $a,b,c\in\ext(E_0)\subset\supp(\mu_{\tilde d})$. Let $y\in[b,c]$ be the exit of the ray from $a$ through $x$. By Step~4 along the minimizing geodesics $[b,c]$ and $[a,y]$ and the equality $h_2=h_1$ at $a,b,c\in\supp(\mu_{\tilde d})$, we have $\tau_2(x)\le\tau_1(x)$ ($K=0$) and $u_2(x)\ge u_1(x)$ ($K=-1$), hence $h_2(x)\le h_1(x)$. Exchanging $\widetilde S_1$ and $\widetilde S_2$, we conclude that $h_1(x)=h_2(x)$ everywhere on $S_g$.
\end{proof}

\begin{proposition}\label{prop:ads-duality}
Let $J\colon(x_0,x_1,x_2,x_3)\mapsto(x_0,-x_1,x_2,x_3)$ be the reflection of $\AdS^3$ fixing $H_0=\{x_1=0\}$ pointwise ($J\in\Isom(\AdS^3)$). For any $\Gamma$-invariant future-convex spacelike Fuchsian surface $\widetilde S=\partial^+G\subset I^+(c_{-1})\cap\{x_0>0,\ x_1>0\}$ with uniform height bounds $0<\eps_0\le h_S\le H_0<\pi/2$ on $\Hy^2$, let $\Sigma(\widetilde S)\subset\widetilde{\AdS}^3$ be the set of all future unit timelike normals $N$ to supporting spacelike planes $\Pi=N^\perp$ of $G$ touching $\widetilde S$, and define the polar dual surface $\widetilde S^*:=J(\Sigma(\widetilde S))$. Then:
\begin{enumerate}[label=(\arabic*)]
\item Every supporting normal $N\in\Sigma(\widetilde S)$ has the form $N=-\sin(t_0)\,c_{-1}+\cos(t_0)\,q_0$ with $q_0\in H_0$ and $t_0\in[\eps_0,H_0]$. Conversely, for each $q_0\in H_0$ there is a unique $t_0(q_0)\in[\eps_0,H_0]$ with $N(t_0(q_0))\in\Sigma(\widetilde S)$, determined by
\[
\tan t_0(q_0) = \inf_{q\in\Hy^2}\tan\bigl(h_S(q)\bigr)\cosh d_{\Hy^2}(q,q_0).
\]
Hence $N^*:=J(N)=\cos(h^*)\,c_{-1}+\sin(h^*)\,q_0$ defines a single-valued graph over all of $H_0$ with height $h^*(q_0)=\pi/2-t_0(q_0)\in[\pi/2-H_0,\pi/2-\eps_0]\subset(0,\pi/2)$.
\item $\widetilde S^*$ is a $\Gamma$-invariant future-convex ($C$-convex) spacelike Fuchsian surface in $I^+(c_{-1})\cap\{x_0>0,\ x_1>0\}$, and $(\widetilde S^*)^*=\widetilde S$.
\item Because $J\in\Isom(\AdS^3)$ commutes with $\Gamma\subset\SO^+(2,1)$, the induced intrinsic metric $I_{\widetilde S^*}$ of $\widetilde S^*$ coincides identically with the dual metric $\III_{\widetilde S}$ of $\widetilde S$. Consequently, the uniqueness statements in parts~(1) and~(2) of Theorem~\ref{thm:main-ads} are equivalent.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), decompose any future unit timelike normal $N\in\Sigma(\widetilde S)$ to a supporting spacelike plane $\Pi=N^\perp$ of $G$ touching $\widetilde S$ at $p_*=p(q_*,h_S(q_*))$ as $N=\alpha c_{-1}+v$, where $\alpha\in\R$, $v\in c_{-1}^\perp\cong\R^{2,1}$, and $-\alpha^2+\langle v,v\rangle_{2,1}=-1$. The support condition $\langle p(q,h_S(q)),N\rangle_{2,2}\le 0$ for all $q\in H_0$ reads
\[
\langle q,v\rangle_{2,1} \le \alpha\cot h_S(q) \le |\alpha|\cot\eps_0 \qquad (\forall\,q\in H_0),
\]
so $v$ must be future causal or $0$ in $\R^{2,1}$. If $v=0$, then $\alpha=\pm 1$ and contact at $p_*$ gives $\cos h_S(q_*)=0$, contradicting $h_S\le H_0<\pi/2$. If $v$ is nonzero future lightlike ($\langle v,v\rangle_{2,1}=0$), then $\langle q,v\rangle_{2,1}<0$ on $H_0$; contact at $p_*$ gives $\alpha=-1$, and the support inequality becomes $\tan h_S(q)\ge -1/\langle q,v\rangle_{2,1}\to+\infty$ as $q\to[v]\in\partial_\infty H_0$, again contradicting $h_S\le H_0<\pi/2$. Therefore $v$ is future timelike with $|\alpha|<1$; contact at $p_*$ gives $\alpha\cot h_S(q_*)=\langle q_*,v\rangle_{2,1}<0$, hence $\alpha\in(-1,0)$, so $\alpha=-\sin t_0$ and $v=\cos(t_0)\,q_0$ for a unique $q_0\in H_0$ and $t_0\in(0,\pi/2)$.

Conversely, given $q_0\in H_0$ and $t\in(0,\pi/2)$, write $N(t)=-\sin(t)\,c_{-1}+\cos(t)\,q_0$. The support condition $\langle p(q,h_S(q)),N(t)\rangle_{2,2}\le 0$ for all $q\in\Hy^2$ reads
\[
\sin(t)\cos h_S(q) - \cos(t)\sin h_S(q)\cosh d_{\Hy^2}(q,q_0) \le 0,
\]
which holds for all $q\in\Hy^2$ if and only if
\[
\tan t \le \inf_{q\in\Hy^2}\tan\bigl(h_S(q)\bigr)\cosh d_{\Hy^2}(q,q_0).
\]
Since $h_S\ge\eps_0>0$ and $\cosh d_{\Hy^2}(q,q_0)\to+\infty$ as $d_{\Hy^2}(q,q_0)\to\infty$, the infimum is attained at some $q_*\in\Hy^2$ and lies in $[\tan\eps_0,\tan H_0]$, since evaluating at $q=q_0$ gives at most $\tan h_S(q_0)\le\tan H_0$. There is thus a unique $t_0(q_0)\in[\eps_0,H_0]$ for which $N(t_0(q_0))^\perp$ supports and touches $\widetilde S$ at $p(q_*,h_S(q_*))$, so $\widetilde S^*=J(\Sigma(\widetilde S))$ is a single-valued graph over all of $H_0$ with $h^*(q_0)=\pi/2-t_0(q_0)\in[\pi/2-H_0,\pi/2-\eps_0]$.

For~(2), take any $p=\cos(h)\,c_{-1}+\sin(h)\,q\in\widetilde S$ and $N=-\sin(t_0)\,c_{-1}+\cos(t_0)\,q_0\in\Sigma(\widetilde S)$ ($h^*=\pi/2-t_0$). Future-convexity $\langle p,N\rangle_{2,2}\le 0$ becomes
\[
\cos(h)\cos(h^*) - \sin(h)\sin(h^*)\cosh d_{\Hy^2}(q,q_0) \le 0,
\]
or equivalently
\[
\cot h^* \le \cot\!\left(\frac{\pi}{2}-h\right)\cosh d_{\Hy^2}(q,q_0).
\]
Let $\Pi_p^*:=(J(p))^\perp$ be the spacelike plane with maximal height $t_p^*=\pi/2-h$ above $q$, which satisfies $\cot h_{\Pi_p^*}(q_0)=\cot(\pi/2-h)\cosh d_{\Hy^2}(q,q_0)$. The inequality above reads $h^*(q_0)\ge h_{\Pi_p^*}(q_0)$ for all $q_0\in H_0$, so $\widetilde S^*$ lies on the future side of every supporting plane $\Pi_p^*$ ($p\in\widetilde S$). Moreover, in Labeni's projective chart $\phi_0$, substituting $\cosh d_{\Hy^2}(q,q_0)\sqrt{1-\|\bar q_0\|^2}=(1-\bar q\cdot\bar q_0)/\sqrt{1-\|\bar q\|^2}$ into~(1) expresses $\widetilde S^*$ as
\[
\bar x_1^*(\bar q_0) = \cot\bigl(h^*(q_0)\bigr)\sqrt{1-\|\bar q_0\|^2} = \inf_{q\in H_0}\left(\frac{\tan h_S(q)}{\sqrt{1-\|\bar q\|^2}}\,(1-\bar q\cdot\bar q_0)\right),
\]
a pointwise infimum of affine functions on $\D^2$ and hence concave. Since $h^*\in[\pi/2-H_0,\pi/2-\eps_0]\subset(0,\pi/2)$, we have $\bar x_1^*>0$ on $\D^2$ with $\bar x_1^*\to 0$ on $\partial\D^2$, and all supporting planes along $\widetilde S^*$ are spacelike by~\cite[Lemma~2.6]{Lab22}; thus $\widetilde S^*$ is a $\Gamma$-invariant future-convex ($C$-convex) spacelike Fuchsian surface. Conversely, every $p\in\widetilde S$ admits a supporting normal $N\in\Sigma(\widetilde S)$ with $\langle p,N\rangle_{2,2}=0$, so $\langle J(p),J(N)\rangle_{2,2}=0$; hence $\Pi_p^*$ supports and touches $\widetilde S^*$ at $J(N)\in\widetilde S^*$. This places $J(p)\in\Sigma(\widetilde S^*)$ and hence $p=J(J(p))\in J(\Sigma(\widetilde S^*))=(\widetilde S^*)^*$, showing $\widetilde S\subseteq(\widetilde S^*)^*$. Both $\widetilde S$ and $(\widetilde S^*)^*$ are single-valued graphs over all of $H_0$ by~(1), so $(\widetilde S^*)^*=\widetilde S$.

For~(3), $J$ is an ambient isometry of $\AdS^3$ commuting with $\Gamma\subset\SO^+(2,1)$ (which fixes $x_1$), so $I_{\widetilde S^*}=I_{J(\Sigma(\widetilde S))}=I_{\Sigma(\widetilde S)}=\III_{\widetilde S}$, and $F\in\SO^+(2,1)$ maps $\widetilde S_1$ to $\widetilde S_2$ if and only if $F$ maps $\widetilde S_1^*$ to $\widetilde S_2^*$.
\end{proof}

\begin{proposition}\label{prop:tot-geod}
Let $\Gamma\subset\SO^+(2,1)$ be a torsion-free cocompact Fuchsian group with $\Hy^2/\Gamma$ of genus $g\ge 2$, and let $h\colon\Hy^2\to(0,\pi/2]$ be a $\Gamma$-invariant function such that $f(\bar q):=\cot(h(q))\sqrt{1-\|\bar q\|^2}\ge 0$ is concave on $\D^2$. Set $\widetilde S:=\{p(q,h(q)):q\in\Hy^2\}$, where $p(q,\pi/2)=q$.
\begin{enumerate}[label=(\arabic*)]
\item Either $h\equiv\pi/2$ and $\widetilde S$ is the totally geodesic plane $\{x_1=0\}$, or $\sup h<\pi/2$ and $\widetilde S/\Gamma$ is a future-convex spacelike Fuchsian surface in the sense of Section~\ref{sec:intro-main}. In particular, $\widetilde S$ cannot meet $\{x_1=0\}$ in a proper nonempty subset of $\widetilde S$.
\item The induced metric of $\widetilde S/\Gamma$ is hyperbolic with area $4\pi(g-1)$ in the first case, and has area strictly less than $4\pi(g-1)$ in the second case.
\item Let $d$ be a closed $\CAT(-1)$ metric on $S_g$. If $d$ is not hyperbolic, then $d$ is the induced metric of a future-convex spacelike Fuchsian surface $\widetilde S/\Gamma$ and the dual metric of its polar dual $\widetilde S^*/\Gamma$. If $d$ is hyperbolic, then it is neither the induced metric nor the dual metric of a future-convex spacelike Fuchsian surface; every marked surface $\widetilde S/\Gamma$ as above with induced metric $d$ has $h\equiv\pi/2$, and any two of them are congruent by $\SO^+(2,1)$ compatibly with the markings.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), suppose $f(\bar p)=0$ for some $\bar p\in\D^2$. Given $\bar q\in\D^2\setminus\{\bar p\}$, choose $\bar q'\in\D^2$ on the line through $\bar q$ and $\bar p$ beyond $\bar p$, so $\bar p=\lambda\bar q+(1-\lambda)\bar q'$ with $\lambda\in(0,1)$. Concavity gives $0=f(\bar p)\ge\lambda f(\bar q)+(1-\lambda)f(\bar q')\ge\lambda f(\bar q)\ge 0$, so $f(\bar q)=0$. Thus $f\equiv 0$ and $h\equiv\pi/2$. Otherwise $f>0$ on $\D^2$. Since $f$ is concave and finite on the open disk, it is continuous, so $h$ is a continuous $\Gamma$-invariant function with values in $(0,\pi/2)$, and cocompactness gives constants with $0<\eps_0\le h\le H_0<\pi/2$. Hence $0<f\le\cot(\eps_0)\sqrt{1-\|\bar q\|^2}$, and $f$ extends by $0$ to $\partial\D^2$. The set $G=\{0\le\bar x_1\le f\}$ is convex and $\Gamma$-invariant. A supporting plane of $G$ at a point of $\widetilde S$ is not vertical, because $f$ is finite on a neighborhood of every point of $\D^2$. It is therefore the graph of an affine function $a+b\cdot\bar q\ge f\ge 0$ on $\D^2$, so $a\ge\|b\|$. This plane is $N^\perp$ for $N=(a,-1,-b)$, and $\langle N,N\rangle_{2,2}=-a^2-1+\|b\|^2\le -1<0$, so it is spacelike, with $G\subset\{\langle\cdot,N\rangle_{2,2}\le 0\}$ on its future side. Thus $\widetilde S/\Gamma$ is a future-convex spacelike Fuchsian surface.

For~(2), if $h\equiv\pi/2$, the induced metric is that of $\Hy^2/\Gamma$, which has area $4\pi(g-1)$ by Gauss--Bonnet. Otherwise $h\le H_0<\pi/2$ by~(1), and $h$ is locally Lipschitz because $f$ is concave. By~\eqref{eq:metric-ads}, a Lipschitz curve $c$ in $\Hy^2$ lifts to a curve on $\widetilde S$ of length
\[
\int\sqrt{\sin^2(h\circ c)\,\|c'\|_{\Hy^2}^2-\bigl((h\circ c)'\bigr)^2}\,ds\le\sin(H_0)\,L_{\Hy^2}(c).
\]
The bijection $\Hy^2/\Gamma\to\widetilde S/\Gamma$ is therefore $\sin(H_0)$-Lipschitz, and the $2$-dimensional Hausdorff measure of $\widetilde S/\Gamma$ is at most $\sin^2(H_0)\cdot 4\pi(g-1)<4\pi(g-1)$.

For~(3), \cite[Theorem~1.4 and its proof in \S4]{Lab22} gives a group $\Gamma$ and a function $t=\pi/2-h$ with $0\le t\le R<\pi/2$, $\Gamma$-invariant and $C$-convex in the sense of~\cite[Definition~2.4]{Lab22}, such that the induced metric of $\widetilde S/\Gamma$ is isometric to $d$. This $h$ satisfies the assumptions of the proposition. If $d$ is not hyperbolic, then $h\not\equiv\pi/2$ by~(2), so $\widetilde S/\Gamma$ is a future-convex spacelike Fuchsian surface by~(1). By Proposition~\ref{prop:ads-duality}(2)--(3), $\widetilde S^*/\Gamma$ is also such a surface, and its dual metric is $\III_{\widetilde S^*}=I_{(\widetilde S^*)^*}=I_{\widetilde S}$, which is isometric to $d$.

If $d$ is hyperbolic, its area is $4\pi(g-1)$, so by~(2) it is not the induced metric of a future-convex spacelike Fuchsian surface $S$. It is not a dual metric $\III_S$ either, because $\III_S=I_{S^*}$ and $S^*$ is again a future-convex spacelike Fuchsian surface. By~(2), every surface as in the proposition with induced metric $d$ has $h\equiv\pi/2$. Given two such marked surfaces $\{x_1=0\}/\Gamma_1$ and $\{x_1=0\}/\Gamma_2$, the marking-preserving isometry between them lifts to an orientation-preserving isometry of $\{x_1=0\}\cong\Hy^2$, that is, to an element $F\in\SO^+(2,1)$, which conjugates $\Gamma_1$ to $\Gamma_2$ compatibly with the markings and fixes $c_{-1}$.
\end{proof}

\begin{remark}\label{rem:dual-tot-geod}
The totally geodesic plane $\{x_1=0\}$ has only one supporting plane, namely itself, with future unit normal $-c_{-1}$. Its polar dual $J(\{-c_{-1}\})=\{c_{-1}\}$ is a single point, so hyperbolic metrics cannot be recovered as dual metrics by relaxing the height bound to $h_S\le\pi/2$.
\end{remark}

\subsection{Proof of Theorems~\ref{thm:main-mink} and~\ref{thm:main-ads}}\label{sec:assembly-proof}

\begin{proof}[Proof of Theorems~\ref{thm:main-mink} and~\ref{thm:main-ads}]
The realization statements in Theorem~\ref{thm:main-mink} and Theorem~\ref{thm:main-ads} follow from uniqueness together with~\cite[Theorem~1.3]{FS19} and Proposition~\ref{prop:tot-geod}, respectively, so it remains to prove uniqueness. By Proposition~\ref{prop:ads-duality}, uniqueness in part~(2) of Theorem~\ref{thm:main-ads} follows from uniqueness in part~(1), and the unmarked statements reduce to the marked statements as explained in Section~\ref{sec:intro-main}. Let $\widetilde S_1/\Gamma_1$ and $\widetilde S_2/\Gamma_2$ be two marked future-convex spacelike Fuchsian surfaces in $M_K$ ($K\in\{0,-1\}$) realizing the same $\CAT(K)$ metric $(S_g,d)$ via marking-preserving isometries $\varphi_i\colon(S_g,d)\to\widetilde S_i/\Gamma_i$ ($i=1,2$), with common height bounds $0<\eps_0\le h_1,h_2\le H_0$ ($H_0<\pi/2$ for $K=-1$). Suppose for contradiction that they are not congruent by $\SO^+(2,1)$. By Propositions~\ref{prop:height-det} and~\ref{prop:flat-uniq}, $h_1$ and $h_2$ cannot agree on $\supp(\mu_d)$. Swapping indices if needed, fix $x_0\in\supp(\mu_d)$ with $h_2(x_0)<h_1(x_0)$. Set $D_{\max}:=2\diam(S_g,d)+1$ and $h_{\min,0}:=\eps_0/2$. For $K=0$, set
\[
D_0 := h_1(x_0)^2-h_2(x_0)^2 > 0,
\qquad
H_{\max} := H_0+2,
\qquad
M_0 := 2\sqrt{2H_{\max}^2+2D_{\max}^2+2},
\]
and for $K=-1$, set
\[
D_0 := \cos h_2(x_0)-\cos h_1(x_0) > 0,
\qquad
H_{\max} := \frac{H_0+\pi/2}{2} < \frac{\pi}{2},
\qquad
M_0 := 1.
\]

\emph{Step 1 (Constants).} Set $A^*_{\mathrm{tot}}:=4\pi(g-1)$, define $R>0$ by $\cosh R:=\sqrt{H_{\max}^2+D_{\max}^2}/h_{\min,0}$ ($K=0$) or $\cosh R:=1/\sin h_{\min,0}$ ($K=-1$), and set $C_1:=2\cosh^{-3}(R)/s(H_{\max})^2$ and $\tilde C_2:=\max(1/s(h_{\min,0})^2,2C_1 A^*_{\mathrm{tot}}/\pi)$ as in Theorem~\ref{thm:stab}.

\emph{Step 2 (Ball $U$ and energy gap $\eps>0$).} Choose $r_U\in(0,\frac{1}{4}\sysess(d))$ so small that $2M_0 r_U<D_0/4$. Since $x_0\in\supp(\mu_d)$, the open ball $U:=B_d(x_0,r_U)$ satisfies $2\nu:=\mu_d(U)>0$. Define
\[
\tau_0 := \begin{cases}
\dfrac{1}{8}D_0 & (K=0), \\[8pt]
\ln\!\dfrac{\cos h_1(x_0)+\frac{5}{8}D_0}{\cos h_1(x_0)+\frac{3}{8}D_0} & (K=-1),
\end{cases}
\qquad
\eps := \frac{1}{5}\,m(H_{\max})\,\frac{C_1}{\tilde C_2}\,\nu\!\left(\tau_0-\frac{1-e^{-\tilde C_2\tau_0}}{\tilde C_2}\right) > 0.
\]
All constants in Steps~1 and~2 depend only on $(\widetilde S_1,\widetilde S_2,d,x_0)$.

\emph{Step 3 (Coarse mesh $\Delta$).} Choose $\Delta\in(0,\min(1/8,\frac{1}{4}\sysess(d)))$ small enough that the forward boomerang bound of Theorem~\ref{thm:boomerang}(3) satisfies
\[
C_{\mathrm{boom}}(h_{\min,0},H_{\max})\,s_K(2\Delta)\,A^*_{\mathrm{tot}} < \frac{\eps}{4}.
\]

\emph{Step 4 (Coarse triangulation $\mathcal{T}$).} Apply Proposition~\ref{prop:triang} to $(S_g,d)$ with basepoint $x_0$, mesh $0.9\Delta$, and $\delta:=10^{-3}$ to fix $\mathcal{T}$ with $x_0\in V(\mathcal{T})$, $l_e(d)\le 0.9\Delta$, $\mu_d(\Int(e))=0$, all corner angles in $[19.5^\circ,134.5^\circ]$, and $A^*(T,d)<10^{-3}$. This fixes $E=|E(\mathcal{T})|$, $V(\mathcal{T})$, the limit coarse metric $\bar d$, and the constants $(\sigma_0,C_{\mathrm{co}})$ of Proposition~\ref{prop:coarse}.

\emph{Step 5 (Polyhedral approximation and edge clearing).} Apply Proposition~\ref{prop:pushing} to $\widetilde S_1$ and $\widetilde S_2$ with $\varphi_i(V(\mathcal{T}))$ and pull back the resulting polyhedral metrics along the marking-preserving isometries $\varphi_i\colon(S_g,d)\to\widetilde S_i/\Gamma_i$ to obtain embedded Fuchsian polyhedra $P^i=P(\tilde d^i_m,V(\tilde d^i_m),h^i_m)$ ($i=1,2$) on the same marked surface $S_g$ with common coarse vertex set $V(\mathcal{T})\subset S_g$, satisfying $\tilde d^i_m\to d$ uniformly, $\mu_{\tilde d^i_m}\rightharpoonup\mu_d$ weakly, $h^i_m\to h_i$ uniformly, and every $A\in V(\mathcal{T})$ stationary strictly conical. Choose $m$ large enough that the following conditions hold simultaneously: first, $h_{\min,0}\le h^i_m\le H_{\max}$, $\diam(S_g,\tilde d^i_m)\le D_{\max}$, and $\tilde d^1_m(x_0,w)<2r_U$ for every $w\in U$; second, $|\tau^i_m-\tau_i|<D_0/16$ ($K=0$) or $|u^i_m-u_i|<D_0/16$ ($K=-1$) on $S_g$; third, by Portmanteau on the open ball $U$, the subset $W:=V(\tilde d^1_m)\cap U$ satisfies $A^*_W:=\mu_{\tilde d^1_m}(U)>\nu>0$; and fourth, by Corollary~\ref{cor:edge-excess}, both $\tilde d^1_m$ and $\tilde d^2_m$ realize $\mathcal{T}$ with edge lengths at most $0.95\Delta$, corner angles at least $19^\circ$, $A^*(T,\tilde d^i_m)+E A^*_{\mathrm{edge},i}(m)<1/4$, $E A^*_{\mathrm{edge},i}(m)<\min(1/16,1/(2\Delta))$, $\frac{1}{2}s_K(2\Delta)E A^*_{\mathrm{edge},i}(m)<0.05\Delta$, increase of $H_K$ during edge clearing less than $\eps/4$ (Proposition~\ref{prop:edge-clear}), and coarse metrics $\bar d_1,\bar d_2\in D_{sc}(V(\mathcal{T}),\mathcal{T})$ satisfying $\|\vec l_{\mathcal{T}}(\bar d_i)-\vec l_{\mathcal{T}}(\bar d)\|_\infty<\sigma_0$ and $C_{\mathrm{co}}\|\vec l_{\mathcal{T}}(\bar d_1)-\vec l_{\mathcal{T}}(\bar d_2)\|_\infty<\eps/2$ (Proposition~\ref{prop:coarse}).

\emph{Step 6 (Transport of $P^2$ and $P^1$).} We transport $P^2$ along the path of five segments $\tilde d^2_m\to(\tilde d^2_m)^{\mathrm{cl}}\to\bar d_2\to\bar d_1\to(\tilde d^1_m)^{\mathrm{cl}}\to\tilde d^1_m$ using Proposition~\ref{prop:edge-clear}, Theorem~\ref{thm:boomerang}, Proposition~\ref{prop:coarse}, and the reverse deformations of Theorem~\ref{thm:boomerang}(3) and Proposition~\ref{prop:edge-clear}, choosing the total error $\eps_{\mathrm{ins}}^{\mathrm{tot}}$ of the flat-vertex insertions smaller than $\eps/4$ by Lemma~\ref{lem:eta-chip}. Since flat-vertex deletion and insertion leave all other heights unchanged and Lemmas~\ref{lem:obs-rem} and~\ref{lem:cont} only lower heights while keeping $\min h\ge h_{\min,0}$, the resulting cone-manifold $P^{12}=P(\tilde d^1_m,V(\tilde d^1_m),h^{12})$ satisfies
\[
h_{\min,0} \le h^{12}_v \quad \bigl(\forall\,v\in V(\tilde d^1_m)\bigr),
\qquad
h^{12}_v \le h^2_{m,v} \le H_{\max} \quad \bigl(\forall\,v\in V(\mathcal{T})\bigr),
\]
with total increase in $H_K$ bounded by
\[
H_K(P^{12}) - H_K(P^2) < \frac{\eps}{4} + \frac{\eps}{4} + \frac{\eps}{2} + 0 + \frac{\eps}{4} + \eps_{\mathrm{ins}}^{\mathrm{tot}} < \frac{3}{2}\eps < 2\eps.
\]
The $\eps/4$ allowed for the fifth segment, which reverses the edge clearing, is more than needed, because along the reversed Phase~1 and Phase~2 deformations we have $d\ell_e/d(-\sigma)\le 0$, so the fifth segment increases $H_K$ only by the error of its flat-vertex insertions. Symmetrically, we transport $P^1$ to $\tilde d^2_m$ and obtain $P^{21}=P(\tilde d^2_m,V(\tilde d^2_m),h^{21})$ with $H_K(P^{21})-H_K(P^1)<2\eps$.

\emph{Step 7 (Conclusion).} Since $x_0\in V(\mathcal{T})$, we have $h^{12}(x_0)\le h^2_m(x_0)$. For $K=0$, since $h^{12}_v\le H_{\max}$ on $V(\mathcal{T})$ and $E A^*_{\mathrm{edge},1}(m)<1/(2\Delta)$, Lemma~\ref{lem:cone-edge-max}(2) implies that both $\tau^{12}$ and $\tau^1_m$ are $M_0$-Lipschitz on $(S_g,\tilde d^1_m)$; for $K=-1$, Lemma~\ref{lem:grad-harnack}(2) gives the same bound for $u^{12}$ and $u^1_m$. As $\tilde d^1_m(x_0,w)<2r_U$ and $2M_0 r_U<D_0/4$, every $w\in W=V(\tilde d^1_m)\cap U$ satisfies: for $K=0$, $\tau^{12}(w)<\tau_2(x_0)+\frac{5}{16}D_0<\tau_2(x_0)+\frac{3}{8}D_0$ while $\tau^1_m(w)>\tau_1(x_0)-\frac{5}{16}D_0>\tau_2(x_0)+\frac{5}{8}D_0$, so $\frac{1}{2}((h^1_{m,w})^2-(h^{12}_w)^2)>\frac{1}{8}D_0=\tau_0>0$; for $K=-1$, $u^{12}(w)>u_2(x_0)-\frac{5}{16}D_0>u_1(x_0)+\frac{5}{8}D_0$ while $u^1_m(w)<u_1(x_0)+\frac{5}{16}D_0<u_1(x_0)+\frac{3}{8}D_0$, so $\ln(u^{12}(w)/u^1_m(w))>\tau_0>0$.

Hence $h_{\min,0}\le h^{12}_w<h^1_{m,w}\le H_{\max}$ for every $w\in W$, with $\tau>\tau_0$, $A^*_W>\nu$, and $\cosh R\ge\sqrt{H_{\max}^2+\diam(S_g,\tilde d^1_m)^2}/h_{\min,0}$ ($K=0$) or $1/\sin h_{\min,0}$ ($K=-1$). Theorem~\ref{thm:stab} therefore gives $H_K(P^{12})-H_K(P^1)>5\eps$. Meanwhile, global minimality of $P^2$ on $\mathcal{H}_K(\tilde d^2_m)$ (Corollary~\ref{cor:k0-min} for $K=0$, Theorem~\ref{thm:var-ads} for $K=-1$) gives $H_K(P^{21})-H_K(P^2)\ge 0$. Adding the two transport inequalities gives
\begin{align*}
4\eps &> \bigl(H_K(P^{12})-H_K(P^2)\bigr) + \bigl(H_K(P^{21})-H_K(P^1)\bigr) \\
&= \bigl(H_K(P^{12})-H_K(P^1)\bigr) + \bigl(H_K(P^{21})-H_K(P^2)\bigr) > 5\eps + 0,
\end{align*}
a contradiction. Thus $h_1=h_2$ on $\supp(\mu_d)$, hence $h_1\equiv h_2$ on $S_g$ by Proposition~\ref{prop:flat-uniq}, and hence $\widetilde S_1/\Gamma_1$ and $\widetilde S_2/\Gamma_2$ are congruent by $\SO^+(2,1)$ by Proposition~\ref{prop:height-det}.
\end{proof}
\space

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}